\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Convex co-compact hyperbolic manifolds with particles},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\T}{\mathcal{T}}

\newcommand{\CC}{\mathcal{CC}}

\newcommand{\cR}{\mathcal{R}}

\newcommand{\Ow}{O_{\mathrm w}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\dvg}{div}

\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\area}{area}

\newcommand{\Met}{\mathcal{M}_\theta}

\newcommand{\so}{\mathfrak{so}}

\newcommand{\III}{\mathrm{I\!I\!I}}
\newcommand{\nn}{\mathsf n}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\Nb}{\bar N}
\newcommand{\Sb}{\bar S}
\newcommand{\Ct}{\tilde C}
\title[Manifolds with particles]{Convex co-compact hyperbolic manifolds with particles}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 57K32; Secondary 30F60, 53C24, 53C45, 20E08}
\keywords{hyperbolic cone-manifolds, particles, convex co-compact manifolds, convex core, Weyl problem, third fundamental form}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
We study convex co-compact hyperbolic cone-manifolds whose singular locus consists of lines that end on the boundary at infinity, with cone angles smaller than $\pi$. The boundary satisfies only a mild condition, and a line may join two boundary components or a component to itself. We determine for which topological types and which angles such metrics exist. The condition on the angles is that three of them have a sum smaller than $2\pi$ whenever a sphere meets the singular locus in exactly three points, on the corresponding lines. For given angles the space of these metrics is homeomorphic to a Euclidean space. Each metric is determined by the metric on the boundary of its convex core and, for given angles, also by the conformal structure at infinity, and each of the two can be prescribed. We also solve the Weyl problem for strictly convex domains with smooth boundary orthogonal to the lines, for the induced metric and the third fundamental form, and prove existence for boundary metrics that are not smooth. For products of a surface and a line most of these results were known.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The question}\label{sec:question}
Let $N$ be a compact connected oriented $3$-manifold with non-empty boundary, and let $\Gamma=\gamma_1\cup\dots\cup\gamma_n$ be the union of $n\ge1$ disjoint properly embedded arcs in $N$. We consider complete hyperbolic cone-metrics $g$ on the interior $M$ of $N$ whose singular locus consists of the open arcs $\Sigma_i=\gamma_i\cap M$, with cone angles $\theta_i\in(0,\pi)$. The metric $g$ is called \emph{convex co-compact} if $(M,g)$ contains a non-empty compact subset that is convex in the sense that it contains every geodesic segment with endpoints in it. These manifolds were introduced by Moroianu and Schlenker~\cite{MS09} under the name of convex co-compact manifolds with particles; in~\cite{MS09} also singular graphs are admitted. For $\theta=(\theta_1,\dots,\theta_n)$ let $\CC_\theta(N,\Gamma)$ be the space of these metrics up to isotopies of the pair $(N,\Gamma)$.

If $N=S\times[-1,1]$ for a closed surface $S$ and the arcs are of the form $\{x_i\}\times[-1,1]$, then the manifolds are called quasi-Fuchsian manifolds with particles. For them the following is known. Lecuire and Schlenker~\cite{LS14} proved that for given angles the metric is determined by the conformal structures at infinity, which can be prescribed, and that every pair of hyperbolic metrics with the cone angles $\theta_i$ occurs on the boundary of the convex core. The author proved that the metric on the boundary of the convex core determines $g$~\cite{TomU}, and solved the corresponding problem for convex domains with smooth boundary in~\cite{TomW}. For general $N$ the results in~\cite{MS09} are local: near a given metric the space of all these metrics is parametrized by the angles and the conformal structure at infinity~\cite[Thm.~1.5]{MS09}. Moroianu and Schlenker expect that global results in the general case are more difficult~\cite[after Definition~1.3]{MS09}, and Lecuire and Schlenker express the hope that their results extend to this setting after some technical difficulties have been overcome~\cite[after Definition~1.4]{LS14}.

In this paper we give global results for all pairs $(N,\Gamma)$ that satisfy a mild condition on the boundary, \ref{T4} below. We determine for which pairs and angles the space $\CC_\theta(N,\Gamma)$ is not empty, show that it is homeomorphic to a Euclidean space, and prove that $g$ is determined by the metric on the boundary of the convex core and, for given angles, also by the conformal structure at infinity. We also treat convex domains with smooth boundary and general convex sets.

\subsection{Results}\label{sec:results}
We use the following conditions on the pair $(N,\Gamma)$.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item\label{T1} Every embedded sphere in $N\setminus\Gamma$ bounds a ball in $N\setminus\Gamma$.
\item\label{T2} No embedded sphere crosses $\Gamma$ in exactly one point. Every embedded sphere that crosses $\Gamma$ in exactly two points bounds a ball $\mathcal B$ such that $\mathcal B\cap\Gamma$ is one unknotted arc in $\mathcal B$.
\item\label{T3} Every embedded torus in $N\setminus\Gamma$ is compressible in $N\setminus\Gamma$.
\item\label{T4} Every sphere in $\partial N$ contains at least three endpoints of $\Gamma$, and every torus in $\partial N$ contains at least one.
\end{enumerate}
Spheres and tori are assumed to be transversal to $\Gamma$ and contained in the interior of $N$. The boundary of $N\setminus\Gamma$ may be compressible, a component of $\partial N$ may contain no endpoint of $\Gamma$, and both ends of an arc may lie on the same component. Condition~\ref{T4} is needed for the statements about boundary metrics: a sphere with at most two cone points of angles smaller than $\pi$ and a torus without cone points carry no hyperbolic metric. For the angles we consider the condition
\begin{equation}\label{eq:turnover}
\theta_a+\theta_b+\theta_c<2\pi
\end{equation}
for every embedded sphere in the interior of $N$ that crosses $\Gamma$ in exactly three points, where these points lie on $\gamma_a$, $\gamma_b$ and $\gamma_c$ and repetitions are allowed. Let $\Theta(N,\Gamma)\subset(0,\pi)^n$ be the set of all $\theta$ that satisfy~\eqref{eq:turnover}. This set is open and convex and contains all points close to $0$ in $(0,\pi)^n$. It is equal to $(0,\pi)^n$ if there are no such spheres, for example if $N=S\times[-1,1]$ and $\Gamma=x\times[-1,1]$, unless $S$ is a sphere and $x$ has three elements.

Let $S_1,\dots,S_b$ be the components of $\partial N$, let $g_l$ be the genus of $S_l$ and $n_l$ the number of points of $S_l\cap\Gamma$, and let
\[
D=\sum_{l=1}^b(6g_l-6+2n_l).
\]
We denote by $\T_\theta(\partial N)$ the space of hyperbolic metrics on $\partial N$ with a cone point of angle $\theta_i$ at each endpoint of $\gamma_i$, up to isotopies that fix the points of $\partial\Gamma$. If~\ref{T4} and~\eqref{eq:turnover} hold, it is homeomorphic to $\R^D$.

\begin{theorem}\label{thm:deformation}
Suppose that $(N,\Gamma)$ satisfies~\ref{T4}, and let $\theta\in(0,\pi)^n$. The space $\CC_\theta(N,\Gamma)$ is not empty if and only if~\ref{T1}, \ref{T2}, \ref{T3} and~\eqref{eq:turnover} hold. In this case it is homeomorphic to $\R^D$.
\end{theorem}

If~\ref{T4} holds, every $(M,g)$ with $g\in\CC_\theta(N,\Gamma)$ has a smallest non-empty compact convex subset, the convex core $C(g)$. Its boundary carries a hyperbolic metric with the cone angles $\theta_i$, and we denote its class by $m(g)\in\T_\theta(\partial N)$. If $C(g)$ has no interior points, it is a totally geodesic surface, and the boundary is understood as its two-sided boundary, see Section~\ref{sec:flat}.

\begin{theorem}\label{thm:core}
Let $(N,\Gamma)$ satisfy~\ref{T1} to~\ref{T4} and let $\theta\in\Theta(N,\Gamma)$. The map $m\colon\CC_\theta(N,\Gamma)\to\T_\theta(\partial N)$ is a homeomorphism. In particular every $g\in\CC_\theta(N,\Gamma)$ is determined up to isotopy by the metric on the boundary of its convex core.
\end{theorem}

Next we consider domains with smooth boundary. A compact domain $K\subset M$ is called \emph{regular} if the closure of $M\setminus K$ is a product $\partial N\times[0,\infty)$ in which $\Sigma$ is vertical, if $\partial K$ is smooth outside $\Sigma$ and orthogonal to $\Sigma$, and if near each point of $\Sigma\cap\partial K$ the shape operator $B$ with respect to the exterior unit normal vector has the form $s\id+\Ow(r^\alpha)$ with a number $s>0$, where $r$ is the distance to $\Sigma$; the notation $\Ow$ and the exponent $\alpha$ are explained in Section~\ref{sec:conventions}. It is \emph{strictly convex} if $B>0$ outside $\Sigma$. Let $\Met(S_l)$ be the set of metrics $h$ on $S_l$ that are smooth outside $\partial\Gamma$ and for which every endpoint of $\gamma_i$ in $S_l$ has a neighbourhood with coordinates $r>0$ and $\phi\in\R/\theta_i\Z$ such that
\begin{equation}\label{eq:met}
h=dr^2+r^2d\phi^2+\Ow(r^\alpha),\qquad K_h=\kappa+\Ow(r^\alpha)
\end{equation}
for the curvature $K_h$, with a constant $\kappa$ that depends on the point. The first and the third fundamental form of the boundary of a strictly convex regular domain are of this kind~\cite[Lemma~2.3]{TomW}. We say that a metric in $\Met(S_l)$ has curvature larger than $-1$, or smaller than $1$, if this holds also for the constants $\kappa$. Metrics on $\partial N$ and on $\partial K$ are compared by isometries that are compatible with the markings defined in Section~\ref{sec:ends}.

\begin{theorem}\label{thm:weyl}
Let $(N,\Gamma)$ satisfy~\ref{T1} to~\ref{T4} and let $\theta\in\Theta(N,\Gamma)$. Let $h$ be a metric on $\partial N$ whose restriction to $S_l$ belongs to $\Met(S_l)$ for all $l$ and has curvature larger than $-1$. There is exactly one pair $(g,K)$, up to isotopies of $(N,\Gamma)$, of a metric $g\in\CC_\theta(N,\Gamma)$ and a strictly convex regular domain $K$ in $(M,g)$ whose boundary metric is isometric to $h$, compatibly with the markings.
\end{theorem}

\begin{theorem}\label{thm:third}
Let $(N,\Gamma)$ and $\theta$ be as in Theorem~\ref{thm:weyl}. Let $h^*$ be a metric on $\partial N$ whose restriction to $S_l$ belongs to $\Met(S_l)$ for all $l$ and has curvature smaller than $1$, and suppose that the following conditions are satisfied.
\begin{enumerate}[label=\textup{(G\arabic*)},start=0]
\item\label{G0} Every closed geodesic in $\partial N\setminus\Gamma$ that is contractible in $N\setminus\Gamma$ is longer than $2\pi$.
\item\label{G1} Every closed geodesic in $\partial N\setminus\Gamma$ that is freely homotopic in $N\setminus\Gamma$ to a meridian of $\gamma_i$ is longer than $\theta_i$, for all $i$.
\end{enumerate}
There is exactly one pair $(g,K)$, up to isotopies of $(N,\Gamma)$, of a metric $g\in\CC_\theta(N,\Gamma)$ and a strictly convex regular domain $K$ in $(M,g)$ whose boundary has the third fundamental form $h^*$, compatibly with the markings. Conversely, the third fundamental form of every strictly convex regular domain satisfies these conditions.
\end{theorem}

\begin{theorem}\label{thm:general}
Let $(N,\Gamma)$ and $\theta$ be as in Theorem~\ref{thm:weyl}. Let $d$ be a metric on $\partial N$ that induces the topology of each component, has curvature at least $-1$ in the sense of Alexandrov, and has total angle at most $\theta_i$ at the endpoints of $\gamma_i$, for all $i$. There are $g\in\CC_\theta(N,\Gamma)$ and a compact convex set $K$ in $(M,g)$ whose boundary with its path metric is isometric to $(\partial N,d)$, compatibly with the markings. Conversely, the boundary metrics of non-empty compact convex sets in $(M,g)$ have these properties.
\end{theorem}
If the set $K$ in Theorem~\ref{thm:general} has no interior points, then it is a compact convex subset of a totally geodesic surface, and its boundary is again understood as the two-sided boundary, see Section~\ref{sec:flat}.

The last result concerns the boundary at infinity. Let $\T(\partial N,\partial\Gamma)$ be the space of conformal structures on $\partial N$ up to isotopies that fix the points of $\partial\Gamma$. By~\cite{MS09} every $g\in\CC_\theta(N,\Gamma)$ defines a conformal structure at infinity, marked by the endpoints of the singular lines. We denote its class by $c(g)\in\T(\partial N,\partial\Gamma)$; see Section~\ref{sec:cdefinition}.

\begin{theorem}\label{thm:infinity}
Let $(N,\Gamma)$ satisfy~\ref{T1} to~\ref{T4}. For every $\theta\in\Theta(N,\Gamma)$ the map $c\colon\CC_\theta(N,\Gamma)\to\T(\partial N,\partial\Gamma)$ is a homeomorphism. In particular every conformal structure on $\partial N$ with the marked points $\partial\Gamma$ is the conformal structure at infinity of a metric $g\in\CC_\theta(N,\Gamma)$, which is unique up to isotopy. Moreover, the map $g\mapsto(c(g),\theta(g))$, where $\theta(g)$ are the cone angles of $g$, is a homeomorphism from the union of the spaces $\CC_\theta(N,\Gamma)$ over all $\theta\in\Theta(N,\Gamma)$ to $\T(\partial N,\partial\Gamma)\times\Theta(N,\Gamma)$.
\end{theorem}
The topology of the union is defined in Section~\ref{sec:conventions}.

\subsection{Scope}\label{sec:scope}
The uniqueness in Theorems~\ref{thm:weyl} and~\ref{thm:third} concerns regular domains, whose boundary is orthogonal to the given lines. In Theorem~\ref{thm:general} we prove only existence. The singular locus consists of arcs; we do not consider vertices or closed singular curves, and all angles are smaller than $\pi$. For general $(N,\Gamma)$ we do not treat the bending lamination on the boundary of the convex core as a global parameter. For $N=S\times[-1,1]$ and vertical arcs, at least one of them if $S$ has positive genus and at least four if $S$ is a sphere, Theorems~\ref{thm:core} to~\ref{thm:general} are the results of the two preprints~\cite{TomU,TomW} mentioned above, and Theorem~\ref{thm:infinity} is due to Lecuire and Schlenker, see~\cite[Thm.~1.7]{LS14} for fixed angles and~\cite[Sec.~6.3]{LS14} for all angles together. So Theorems~\ref{thm:core} to~\ref{thm:general} for products are special cases, but their proofs here are not independent: the local parts of~\cite{TomU,TomW}, that is, the analysis at the singular lines, the rigidity results and the statements on one end of the manifold, are used throughout.

\subsection{Idea of the proofs}\label{sec:idea}
As in~\cite[Sec.~6.3]{LS14}, where the conformal structures at infinity are treated for $S\times\R$, we consider all angles in $\Theta(N,\Gamma)$ together. For $\kappa\in(-1,0)$ every end of $(M,g)$ contains a unique surface of constant curvature $\kappa$ by a theorem of Chen and Schlenker~\cite{CS19}; for flat cores with boundary we give a direct argument in Section~\ref{sec:ksurfaces}. We study the map that associates the metrics of these surfaces and the angles with $g$. It is a local homeomorphism by a rigidity result from~\cite{TomU}. If it is proper, then it is a covering of a contractible space, and the number of preimages can be determined for angles of the form $2\pi/k_i$, for which the metrics lift to a finite covering of $N$ without singularities. There the uniqueness follows from a theorem of Schlenker~\cite{Sch06}. This scheme, with other data, is that of the proof of~\cite[Thm.~1.7]{LS14}; a similar programme is outlined in the introduction of~\cite{MS09}.

The new part is the compactness result that is needed for the properness (Theorem~\ref{thm:compactness}): if the metrics $m(g_j)$ stay in a compact set and the angles converge in $\Theta(N,\Gamma)$, then a subsequence of the $g_j$ converges. In the case $S\times\R$ the proofs in~\cite{LS14,TomU} use that the manifold is a product. For general $N$ the interior of the convex core has to be controlled by data on its boundary. We consider the action of the fundamental group of a finite branched covering of $N$ on the universal covering, which is a $\mathrm{CAT}(-1)$ space. If the displacement of a finite set of generators is not bounded, then the actions converge after rescaling to an action on an $\R$-tree with trivial or cyclic stabilizers of arcs. Since the boundary metrics are bounded, the groups of all boundary components have fixed points in this tree. By a theorem of Guirardel~\cite{Gui08} on relative splittings, which goes back to ideas of Rips, the group then splits over a trivial or cyclic group relative to the boundary groups, and a dual surface in the $3$-manifold is a closed incompressible surface with cyclic fundamental group. There is no such surface. So the displacements are bounded, and this bounds the diameter of the convex core.

The condition~\eqref{eq:turnover} enters in the proof that the singular lines cannot come close to each other. That it is necessary is shown in Section~\ref{sec:angles} by an elementary estimate of angles in a $\mathrm{CAT}(-1)$ space. The existence of metrics for angles $2\pi/k_i$ is proved in Section~\ref{sec:topology}. We provide $\partial N$ with a pattern of mirrors that meet at right angles and apply the geometrization theorem and the results of Meeks and Scott~\cite{MSc86} and of Dinkelbach and Leeb~\cite{DL09} on finite group actions to a closed manifold.

Theorem~\ref{thm:core} is then proved with the second variation of the dual volume, as for manifolds without singularities by Dular and Schlenker~\cite{DS26}. For Theorems~\ref{thm:weyl} and~\ref{thm:third} we follow~\cite{TomW}. New arguments are needed because the fundamental group of a boundary component does not inject in that of $N\setminus\Gamma$ in general. In particular the metrics of constant negative curvature that occur as third fundamental forms are then restricted by~\ref{G0} and~\ref{G1}, and the solutions are counted in a different way.

For Theorem~\ref{thm:infinity} we use that $c$ is a local homeomorphism by~\cite[Thm.~1.5]{MS09}, and we show that it is proper. As in~\cite[Sec.~6.2]{LS14} it is sufficient to prove that the metrics $m(g_j)$ stay in a compact set if the conformal structures $c(g_j)$ do so. In~\cite{LS14} this follows from estimates of the bending and of earthquakes for quasi-Fuchsian manifolds. Here we compare the metric at infinity that goes back to Thurston, which is at least as large as the metric on the boundary of the core, with a fixed metric in the conformal class. If the quotient of the two metrics is not bounded, then we rescale at its maximum. In the rescaled metric the distance of this point from the marked points tends to infinity, because the metric at infinity is hyperbolic near them. We find that the boundary of the core winds around a geodesic or a singular line by an arbitrarily large angle. This contradicts the convexity of the core. The argument does not use the injectivity of the fundamental groups of the boundary components.

\subsection{Related results}\label{sec:related}
For manifolds without singularities Theorem~\ref{thm:core} is due to Dular and Schlenker~\cite{DS26}. Theorems~\ref{thm:weyl} and~\ref{thm:third} are due to Schlenker~\cite{Sch06}; for the metric, existence and uniqueness were proved before by Alexandrov and Pogorelov if $N$ is a ball (see the introduction of~\cite{Sch06}), and existence by Labourie~\cite{Lab92} if $N$ is neither a ball nor a solid torus. For metrics that are not smooth, existence was proved by Slutskiy~\cite{Slutskiy18} for $S\times[-1,1]$ and, with a few exceptions, by Prosanov~\cite{Pro22} for hyperbolic metrics with cone points of angles smaller than $2\pi$; for general convex co-compact manifolds see~\cite[Thm.~8]{TomQ}. Prosanov~\cite{Pro23} proved uniqueness for general metrics on one boundary component of $S\times[0,1]$ if the other component is totally geodesic, and conjectured it for all compact hyperbolic manifolds with convex boundary~\cite[Conj.~1.2.4]{Pro23}. The conjecture is proved in~\cite[Thm.~1.1]{TomZ} for orientable manifolds and for solid Klein bottles; for the other non-orientable manifolds it is proved there that the given homeomorphism is homotopic to an isometry. The doubling of a convex core in connection with the orbifold theorem is used in~\cite{LS14} to construct quasi-Fuchsian manifolds with particles with prescribed rational bending laminations.

Hyperbolic cone-manifolds of finite volume were studied by Zhou~\cite{Zho99}, Kojima~\cite{Koj98} and Weiss~\cite{Wei07}. For hyperbolic links in closed manifolds Zhou proved that the hyperbolic cone-structures with angles smaller than $2\pi/3$ are parametrized by the angles~\cite[Thm.~A]{Zho99}, and that this holds for angles smaller than $\pi$ if the manifold is not spherical and no embedded sphere meets the link in exactly three points~\cite[Thm.~7.5]{Zho99}. So a condition on spheres that meet the singular locus in three points, like~\eqref{eq:turnover}, occurs already there. Kojima and Weiss proved global rigidity for angles at most $\pi$, for links and for graphs, by decreasing the angles to zero. For infinite volume and closed singular curves local rigidity was proved by Bromberg~\cite{Bro04}. Elzenaar~\cite{Elz24} constructs hyperbolic cone-structures with singular arcs on compression bodies, with prescribed angles, by combination theorems. The compactness theorem for cone-manifolds of Boileau, Leeb and Porti~\cite{BLP05} is used in this paper at several places. The infinitesimal and the local deformation theory of the manifolds considered here is due to Moroianu and Schlenker~\cite{MS09}.

For manifolds without singularities the parametrization by the conformal structure at infinity goes back to Ahlfors and Bers; for general $N$, also with compressible boundary, it is due to them and to Kra, Marden, Maskit, Sullivan and Thurston, see the survey~\cite[Thm.~11.1]{Can10}. There the hyperbolic structures are considered up to homotopy, and the Teichm\"uller space of $\partial N$ is divided by the group of isotopy classes of homeomorphisms of $N$ that are homotopic to the identity. For quasi-Fuchsian manifolds with particles it is the theorem of Lecuire and Schlenker~\cite[Thm.~1.7]{LS14}. Moroianu and Schlenker outline in the introduction of~\cite{MS09} how such a result can be obtained from the local one and a compactness statement. For general convex co-compact manifolds with particles Krasnov and Schlenker state that the corresponding result ``remains however elusive''~\cite[Sec.~8]{KS12}. The metric at infinity that we use was introduced by Thurston and studied by Kulkarni and Pinkall~\cite{KP94}. Without cone points its comparison with the hyperbolic metric in terms of the injectivity radius is known, also for compressible boundary, by results of Bridgeman and Canary~\cite{BC17} and of Bridgeman, Brock and Bromberg~\cite{BBB19}; for the retraction to the convex core see also~\cite{BC10}. With cone points this metric occurs in~\cite[Sec.~5.2]{LS14}. New in Section~\ref{sec:infinity} are the upper bound for this metric in the presence of cone points (Proposition~\ref{prop:comparison}) and Theorem~\ref{thm:infinity} for general $(N,\Gamma)$. A related question is a conjecture of Elzenaar~\cite[Conj.~1.7]{Elz24} on deformations of the cone angle of one singular arc from $0$ to $2\pi$ for which the conformal structure on an end of genus two is constant. There the manifold has in addition an end of genus one, a cusp of rank two, and the angles are not restricted to $(0,\pi)$, so that Theorem~\ref{thm:infinity} does not apply.
\space
\section{Convex sets, ends and coverings}\label{sec:setting}

\subsection{Conventions}\label{sec:conventions}
We keep the notation $N$, $\Gamma$, $M$, $\Sigma=\bigcup\Sigma_i$, $S_1,\dots,S_b$ and $D$ of the introduction. We write $M_r=M\setminus\Sigma$ and $S_l^\circ=S_l\setminus\Gamma$. Let $Y$ be the complement in $N$ of small open tubes around the arcs $\gamma_i$, and let $A_i\subset\partial Y$ be the annulus that is the boundary of the tube around $\gamma_i$. A loop in $A_i$ that generates $\pi_1(A_i)$ is a \emph{meridian} of $\gamma_i$. The distance to $\Sigma$ is denoted by $r$. The hyperbolic space with a singular line of angle $\vartheta$ has the metric
\begin{equation}\label{eq:fermi}
dr^2+\sinh^2r\,d\phi^2+\cosh^2r\,dz^2,\qquad\phi\in\R/\vartheta\Z .
\end{equation}
We fix $\alpha\in(0,1)$ with $\alpha<2\pi/\theta_i-2$ for all $i$; if the angles vary in a compact subset of $(0,\pi)^n$, the same $\alpha$ is used for all of them. For a tensor $T$ that is smooth outside a cone point or a singular line we write $T=\Ow(r^a)$ if $|\nabla^jT|\le C_jr^{a-j}$ for all $j\ge0$. In the space $\CC_\theta(N,\Gamma)$ and in the union
\[
\cQ=\bigcup_{\theta\in\Theta(N,\Gamma)}\CC_\theta(N,\Gamma)
\]
we use the topology in which $g_j\to g$ if there are representatives $\mathbf m_j$ of $g_j$ and $\mathbf m$ of $g$ on $M$ such that $\mathbf m_j\to\mathbf m$ on compact sets, uniformly in the bilipschitz sense and smoothly outside $\Sigma$, where $\mathbf m_j$ near $\Sigma_i$ is of the form
\begin{equation}\label{eq:normalform}
dr^2+\lambda_{i,j}^2\sinh^2r\,d\phi^2+\cosh^2r\,dz^2,\qquad\lambda_{i,j}=\theta_{i,j}/\theta_i,
\end{equation}
in the coordinates~\eqref{eq:fermi} of $\mathbf m$. By~\cite[Thm.~1.5]{MS09} and the relative theorem of Ehresmann and Thurston, see~\cite[Lemma~2.3]{TomU}, where the proof is given for one compact subset of a cone-manifold and does not use its topology, $\cQ$ is locally homeomorphic to $\R^{D+n}$: near $g$ the conformal structure at infinity, with the endpoints of $\Sigma$ as marked points, and the angles are local coordinates, and representatives as above can be chosen that depend smoothly on these coordinates on every compact subset of $M$. For fixed angles $\CC_\theta(N,\Gamma)$ is a manifold of dimension $D$. In~\cite{MS09} the existence of the convex core is proved if $\pi_1(M)$ is not trivial, and the results are applied to all ends of $M$. If $M$ is simply connected they hold as well, by the argument in~\cite[Sec.~2.2]{TomU}, which is applied to each end, and by the construction of the core in Section~\ref{sec:coverings}. That $\cQ$ is a Hausdorff space is proved in Lemma~\ref{lem:hausdorff}.

\subsection{Convex sets}\label{sec:convex}
Let $g\in\CC_\theta(N,\Gamma)$, and let $K\subset M$ be non-empty, compact and convex. Let $N^1K$ be its unit normal bundle, the set of pairs of a point of $\partial K$ and an exterior normal vector. By~\cite[Lemma~A.11]{MS09} the normal rays define a homeomorphism
\begin{equation}\label{eq:rays}
N^1K\times(0,\infty)\to M\setminus K,
\end{equation}
and a ray that meets $\Sigma$ at a point different from its starting point is contained in $\Sigma$. The nearest point retraction $M\to K$ does not increase lengths and maps $\Sigma_i$ to $\Sigma_i$. The function $u=\sinh d(\cdot,K)$ satisfies $\Hess u\ge ug$ on $M\setminus K$ in the sense of barriers~\cite[Sec.~A]{MS09}. For $t>0$ the closed $t$-neighbourhood $K(t)$ of $K$ is convex, and its boundary is orthogonal to $\Sigma$~\cite[proof of Lemma~A.10]{MS09}. By~\eqref{eq:rays} $\partial K(t)$ is homeomorphic to $N^1K$, and $M\setminus K$ is a neighbourhood of the ends of $M$ that is a product, so that $N^1K$ is homeomorphic to $\partial N$.

\subsection{Coverings}\label{sec:coverings}
We use branched coverings of $N$ whose cone angles are at least $2\pi$, as in~\cite[Sec.~3.2]{LS14}. Let $\theta\in(0,\pi)^n$ and $g\in\CC_\theta(N,\Gamma)$, and let $k=(k_1,\dots,k_n)$ be integers with $k_i\theta_i\ge2\pi$. Then $k_i\ge3$. The metric $g$ defines a metric of curvature at most $-1$ on the orbifold with the underlying space $M$ and the singular locus $\Sigma$ of order $k_i$ along $\Sigma_i$. An orbifold with a complete metric of this kind is developable~\cite[Thm.~III.$\mathcal G$.2.15]{BH99}. So there is a simply connected $3$-manifold $X$ with a complete metric that is hyperbolic with cone angles $k_i\theta_i\ge2\pi$ along lines, and a group $\Gamma_k$ of isometries of $X$ with quotient $M$ that acts properly discontinuously and is the orbifold fundamental group. By the theorem of Cartan and Hadamard $X$ is a $\mathrm{CAT}(-1)$ space. A \emph{singular line} of $X$ is a component of the preimage of $\Sigma$, also if its cone angle is $2\pi$. The stabilizer of a singular line over $\Sigma_i$ is generated by the rotation about this line by the angle $\theta_i$, which has the order $k_i$, because the line is mapped to a properly embedded line in $M$ by a homeomorphism.

Let $K$ be as in Section~\ref{sec:convex}. By~\eqref{eq:rays} the space $X$ retracts to the preimage $\tilde K$ of $K$ by a deformation, and so $\tilde K$ is connected and contractible. It is locally convex; at the singular lines this follows for the sets $K(t)$ as in~\cite[Lemma~5.2]{TomU} from the orthogonality, and for $K$ by the limit $t\to0$. A closed connected locally convex subset of $X$ is convex. So $\tilde K$ is convex, and $\Gamma_k$ acts cocompactly on it.

Suppose that~\ref{T4} holds and that $k_i\ge4$ for all $i$. Then $\Gamma_k$ is not elementary, that is, it does not contain a subgroup $H$ of finite index that is trivial or infinite cyclic. Suppose that there is such a subgroup. It is torsion-free, and so it acts freely on $X$. For $t>0$ the preimage $\tilde K(t)$ of $K(t)$ is a contractible manifold with boundary, and $W=\tilde K(t)/H$ is a compact $3$-manifold with $\chi(\partial W)=2\chi(W)\in\{0,2\}$. But $\partial W$ is a covering of finite degree of the orbifold $\partial K(t)$, which is homeomorphic to $\partial N$ with the endpoints of $\gamma_i$ as points of order $k_i$. All components of this orbifold have negative Euler characteristic by~\ref{T4}, because $k_i\ge4$, a contradiction. So $\Gamma_k$ contains an element with an axis, and the axis is contained in $\tilde K$ for every $K$. Since the intersection of two convex sets is convex if it is not empty, there is a smallest non-empty compact convex subset $C(g)$ of $M$, the \emph{convex core}. We denote its preimage by $\Ct$.

\begin{lemma}\label{lem:group}
Suppose that~\ref{T2} and~\ref{T4} hold, let $\Theta_0\subset(0,\pi)^n$ be compact and let $k_i\theta_i\ge2\pi$ for $\theta\in\Theta_0$. There is a finite Galois covering $\Nb\to N$, branched over $\Gamma$ with the order $k_i$ along $\gamma_i$, by a compact manifold $\Nb$. Suppose that $k_i\ge4$ for all $i$. If $\CC_\theta(N,\Gamma)$ is not empty for some $\theta\in\Theta_0$, the group $\Pi=\pi_1(\Nb)$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The group $\Pi$ is torsion-free, hyperbolic and not elementary. A subgroup of $\Pi$ that contains no free group of rank two is trivial or infinite cyclic. Ascending chains of cyclic subgroups are finite, and a cyclic subgroup is not conjugate to a proper subgroup of itself.
\item The universal covering of $\Nb$ is contractible. Every embedded sphere in $\Nb$ bounds a ball, and $\Nb$ contains no closed two-sided incompressible surface with a cyclic fundamental group.
\item If $\Sb$ is a component of $\partial\Nb$ and $P\subset\Pi$ is the image of $\pi_1(\Sb)$, then $P$ contains a free group of rank two.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider the compact orbifold with the underlying space $N$ and the order $k_i$ along $\gamma_i$. By~\ref{T2} it contains no bad $2$-suborbifold, that is, no sphere with one singular point or with two singular points of different orders. By~\cite[Cor.~1.3]{BLP05} it is the quotient of a compact manifold by a finite group. We may pass to a normal covering and call it $\Nb$. The group $\Pi$ is then a normal subgroup of finite index in the orbifold fundamental group $\Gamma_k$.

Let $g\in\CC_\theta(N,\Gamma)$. The group $\Pi$ acts freely on $X$ and cocompactly on $\Ct$, which is a $\mathrm{CAT}(-1)$ space. So $\Pi$ is a torsion-free hyperbolic group, and it is not elementary. The statements in~(a) are standard properties of such groups.

The interior of $\Nb$ is $X/\Pi$, and $X$ is contractible. A sphere in $\Nb$ is therefore contractible, and it bounds a compact contractible manifold, which is a ball by the theorem of Perelman~\cite{Per03}. A closed orientable incompressible surface is not a sphere and has a fundamental group that injects. If the latter is cyclic, then the surface is a sphere, a contradiction. This proves~(b).

We compress $\Sb$ in $\Nb$ as long as possible and obtain a closed surface. If one of its components has positive genus, then this component is incompressible, its fundamental group is not $\Z^2$ by~(a), and so it contains a free group of rank two and injects in $P$. Otherwise all components are spheres. Each of them bounds a ball, which lies on the side that does not contain $\Sb$, and so $\Nb$ is a handlebody and $P=\Pi$.
\end{proof}

We always choose $k_i\ge7$, which is possible, since the numbers may be large.

\subsection{Ends and markings}\label{sec:ends}
Let $K\subset M$ be non-empty, compact and convex. For each $l$ the set $M\setminus K$ has one component $\mathcal E_l(K)$ that is a neighbourhood of the end of $M$ at $S_l$. We call $\mathcal E_l^\circ(K)=\mathcal E_l(K)\setminus\Sigma$ the regular part of this end. If $K$ is orthogonal to $\Sigma$, then by~\eqref{eq:rays} the pair $(\mathcal E_l(K),\Sigma\cap\mathcal E_l(K))$ is homeomorphic to $(S_l,S_l\cap\Gamma)\times(0,\infty)$.

\begin{lemma}\label{lem:nested}
Let $K\subset K'$ be compact convex sets or regular domains, orthogonal to $\Sigma$. The inclusions $\mathcal E_l^\circ(K')\to\mathcal E_l^\circ(K)$, and the inclusion of the regular part of a surface $S_l\times\{t\}$ in the product structure of $\mathcal E_l(K')$ into $\mathcal E_l^\circ(K)$, are homotopy equivalences.
\end{lemma}
\begin{proof}
Choose neighbourhoods $\mathcal E_l(K)\supset\mathcal E_l(K')\supset\mathcal E\supset\mathcal E'$ of the end such that $\mathcal E$ is of the form $S_l\times(t,\infty)$ in the product structure of $\mathcal E_l(K)$ and $\mathcal E'$ is of this form in that of $\mathcal E_l(K')$. The compositions of two consecutive inclusions of the regular parts are homotopy equivalences. So all inclusions are.
\end{proof}

A map between two of the following spaces is called \emph{compatible with the markings} if it is so up to homotopy in the regular part of an end $\mathcal E_l^\circ$: the surface $S_l^\circ$, which is identified with $S_l^\circ\times\{t\}$ in $N$ near $S_l$, the spaces $\mathcal E_l^\circ(K)$, and the regular parts of the boundary components of convex sets and regular domains at the end $S_l$. More precisely, all these spaces map to $\mathcal E_l^\circ(K)$ for a suitable $K$ by homotopy equivalences, and the map has to commute with these homotopy equivalences up to homotopy. By Lemma~\ref{lem:nested} the choice of $K$ is not important. If $\partial K$ is not orthogonal to $\Sigma$ or $K$ has no interior points, we use $\partial K(t)$ for small $t$ and the retraction $\partial K(t)\to K$, which is a map with contractible fibres to the boundary, or to the two-sided boundary defined in Section~\ref{sec:flat}. A homeomorphism between surfaces that maps endpoints of lines to endpoints of lines is compatible with the markings if its restriction to the regular part is. We do not use homotopies in $M_r$, because $\pi_1(S_l^\circ)\to\pi_1(M_r)$ need not be injective: homotopies in $M_r$ do not detect a Dehn twist about a curve in $S_l^\circ$ that bounds a disc in $N\setminus\Gamma$.

The group of isotopy classes of homeomorphisms of $S_l$ relative to $S_l\cap\Gamma$ that preserve the orientation and fix every point of $S_l\cap\Gamma$ is the pure mapping class group. It acts properly discontinuously on the space of metrics $\T_\theta(S_l)$. Homotopic homeomorphisms of $S_l^\circ$ are isotopic.

\subsection{Convex sets without interior points}\label{sec:flat}
Let $K$ be a non-empty compact convex set without interior points, and suppose that~\ref{T4} holds. Since $\Gamma_k$ is not elementary, $K$ is not contained in a geodesic. So $K$ is a compact convex subset $F$ of a totally geodesic surface, possibly with boundary. It meets every line $\Sigma_i$, because the retraction maps $\Sigma_i$ to itself. Near a point of $F\cap\Sigma_i$ the preimage of $F$ in $X$ is invariant under the rotation by $\theta_i<\pi$. If it contained a segment of the singular line or if it were not orthogonal to it, then the convex hull of the orbit of a point outside the line would have interior points. So $F$ is orthogonal to $\Sigma$ and meets every line in one point, and this point is not on $\partial F$, since the orbit of a point close to the line spans a disc.

We define the \emph{two-sided boundary} $\mathcal DF$. Let $\hat F$ be the space of pairs of a point $p\in F$ and a unit normal vector of the surface $F$ at $p$, and let $\iota$ be the involution of $\hat F$ that changes the sign of the normal vector. Then
\begin{equation}\label{eq:twosided}
\mathcal DF=\hat F/(q\sim\iota(q)\text{ for all }q\text{ over }\partial F),
\end{equation}
and $\mathcal DF=\hat F$ if $\partial F=\emptyset$. If $F$ is two-sided in $M$, then $\hat F$ consists of two copies of $F$, and $\mathcal DF$ is the double of $F$. If $F$ is one-sided, then $\hat F$ is the orientation covering of $F$. The space $\mathcal DF$ is a closed surface. There is a continuous map from $N^1F$ onto $\mathcal DF$ that is injective over the interior of $F$ and maps all exterior normal vectors at a point of $\partial F$ to this point. These vectors form a half-circle, or a spherical lune if $\partial F$ has a corner at the point. So the fibres of the map are points, arcs and closed discs. By the theorem of Moore for the sphere, extended to closed surfaces of any genus by Roberts and Steenrod~\cite{RS38}, the quotient of a closed surface by an upper semicontinuous decomposition into such sets is homeomorphic to the surface. So $\mathcal DF$ is homeomorphic to $N^1F$ and to $\partial N$. It carries the path metric that is induced by that of $F$. The involution $\iota$ induces an involution of $\mathcal DF$ with the quotient $F$, whose fixed points are the points of $\partial F$. If $F=C(g)$, then $\partial F$ is a union of closed geodesics, by the minimality of $C(g)$, and the metric of $\mathcal DF$ is hyperbolic with a cone point of angle $\theta_i$ at each of the two points over $F\cap\Sigma_i$. We call $C(g)$ \emph{flat} if it has no interior points.

\begin{lemma}\label{lem:folding}
Every path in $\mathcal DF$ can be replaced by a path of the same length and with the same endpoints that crosses the image of $\partial F$ at most once.
\end{lemma}
\begin{proof}
Let $c$ be a path from $q$ to $q'$. We project it to $F$ and lift this path to the covering $\hat F\to F$ with the initial point $q$. The lift ends at $q'$ or at $\iota(q')$. In the first case the lift is the required path. In the second case $c$ has met $\partial F$, and we apply $\iota$ to the part of the lift behind a point of $\partial F$.
\end{proof}

If $C(g)$ has interior points, then its boundary is a surface that is orthogonal to $\Sigma$, meets each end of each line once, and is pleated along geodesic laminations that do not meet $\Sigma$. This is proved in~\cite[Prop.~3.1]{TomU} for $S\times\R$, and the proof of this part is local near $\partial C(g)$: it uses the orthogonality~\cite[Lemma~A.14]{MS09}, the fact in the next paragraph and the minimality of $C(g)$. In both cases we denote by $m(g)\in\T_\theta(\partial N)$ the class of the metric of $\partial C(g)$, or of $\mathcal DC(g)$, with the marking of Section~\ref{sec:ends}.

We shall use the following fact~\cite[proof of Lemma~3.6]{TomU}. If a convex set contains a point $q$ of the disc orthogonal to $\Sigma_i$ at $p\in\Sigma_i$, at a small distance $t>0$ from $p$, then it contains the disc of radius $t'$ around $p$ in this orthogonal disc, where $\tanh t'=\tanh t\cos(\theta_i/2)$. Indeed, it contains the geodesic loop based at $q$ around $\Sigma_i$ and the disc bounded by this loop.

\begin{lemma}\label{lem:discs}
Suppose that~\ref{T4} holds, and let $\Theta_0\subset\Theta(N,\Gamma)$ be compact. There is $\rho_0>0$ such that for all $\theta\in\Theta_0$ and $g\in\CC_\theta(N,\Gamma)$ the surface $\partial C(g)$, or $\mathcal DC(g)$, is totally geodesic on the discs of radius $\rho_0$ around the points of $\Sigma$, and these discs are embedded and disjoint.
\end{lemma}
\begin{proof}
A leaf of a geodesic lamination with compact support in the complement of the cone points of a hyperbolic surface is simple. If the points of $S_l\cap\Gamma$ have disjoint embedded discs of radius $\rho$, then such a leaf does not enter the disc of radius $\rho_0$ around the centre with $\tanh\rho_0<\tanh\rho\cos(\theta_i/2)$, since a geodesic that comes closer to the cone point intersects itself. So it is sufficient to find $\rho$. For all components that are not spheres with three cone points this is the collar theorem of Dryden and Parlier~\cite{DP07}, see~\cite[Lemma~2.1(a)]{TomU}. A sphere with three cone points of angles $\theta_a,\theta_b,\theta_c$ is the double of a hyperbolic triangle with the angles $\theta_a/2$, $\theta_b/2$, $\theta_c/2$. A sphere parallel to it is embedded in the interior of $N$ and crosses $\Gamma$ in three points, so that the sum of the three angles of the triangle is smaller than $\pi$ by~\eqref{eq:turnover}. These triangles form a compact family for $\theta\in\Theta_0$, and a number $\rho$ exists by continuity.
\end{proof}

\subsection{Facts on one surface and on limits of convex sets}\label{sec:facts}
We collect results of~\cite{TomU,TomW} that are used several times. In these papers $M$ is homeomorphic to $S\times\R$, every surface has at least one cone point, and a sphere has at least four. Here a component $S_l$ may also be a sphere with three cone points or a surface of genus at least two without cone points. Statements on one surface or on a neighbourhood of one cone point do not refer to $M$. Apart from the collar theorem in the proof of~\ref{F1}, their proofs use only that $\sum(2\pi-\theta_i)>2\pi\chi(S_l)$ for the sum over the cone points of $S_l$, so that every conformal class on $S_l$ contains exactly one hyperbolic metric with these angles~\cite{McO88,Tro91}, and local arguments near a cone point, which are empty if there is none. So these statements hold for all components $S_l$ if~\ref{T4} and~\eqref{eq:turnover} hold. This applies to~\ref{F1}, \ref{F2} and~\ref{F3} below, to~\cite[Lemma~5.1]{TomU}, to the analysis on the surface in the proofs of~\cite[Lemmas~5.3 and~5.5]{TomU}, and to~\cite[Lemmas~2.2, 2.3, 3.1 and~3.3, Remark~3.2 and Sec.~9.2]{TomW}. The case of~\cite[Lemma~2.1(a)]{TomU} is treated in Lemma~\ref{lem:discs}, and that of~\cite[Prop.~3.5]{TomW} after~\ref{W1}. For a sphere with three cone points $\T_\theta(S_l)$ is a point. A simple closed curve in $S_l^\circ$ is called \emph{essential} if it is neither contractible in $S_l^\circ$ nor homotopic to a loop around a point of $S_l\cap\Gamma$.
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item\label{F1} Consider hyperbolic metrics on $S_l$ whose cone angles stay in a compact subset of $(0,\pi)^n$. If for every essential simple closed curve the lengths of the geodesics in its class are bounded, then the Fenchel--Nielsen coordinates of the metrics are bounded~\cite[Lemma~2.1(b)]{TomU}. For surfaces without cone points this is classical, and for spheres with three cone points there is nothing to prove.
\item\label{F2} Let $h$ and $h'$ be hyperbolic metrics on $S_l$ with the same cone angles, and let $f\colon(S_l,h)\to(S_l,h')$ have degree one, not increase distances and map every cone point to itself. Then $f$ is an isometry, and it maps no other point to a cone point~\cite[Lemma~3.2(a)]{TomU}. The proof compares areas by the formula of Gauss and Bonnet.
\item\label{F3} Let $\hat h_t$ be a smooth path of hyperbolic metrics on $S_l$ with cone angles $\theta_i$ that does not depend on $t$ near the cone points. There are homeomorphisms $\psi_t$ of $S_l$ that fix the cone points and are smooth outside them, with $\psi_0=\id$, such that $h_t=\psi_t^*\hat h_t$ satisfies $\partial_th_t=h_t(\sigma_t\cdot,\cdot)$, where $\sigma_t$ is self-adjoint, traceless and divergence-free for $h_t$. The fields $\sigma_t$ and $\dot\sigma_t=\partial_t\sigma_t$ are bounded, uniformly for paths that depend smoothly on parameters in a compact set~\cite[Lemma~4.4]{TomU}. In the proof the velocity field $\xi$ of $\psi_t$ is the solution of an elliptic equation whose quadratic form is $\int(|\nabla\xi|^2+|\xi|^2)\,da$ up to a factor, and it is positive on every hyperbolic surface.
\end{enumerate}

The next statement concerns convex sets in general cone-manifolds. Let $(Y_j,o_j)$ be pointed hyperbolic cone-manifolds with singular lines that converge to $(Y_\infty,o)$ on compact sets, in the bilipschitz sense and smoothly outside the singular lines, with metrics of the form~\eqref{eq:normalform} near these lines. Let $K_j\subset Y_j$ be closed convex sets whose boundary is smooth with shape operator $B_j>0$ outside the singular lines and has the form that is required for regular domains at these lines. Suppose that $o_j\in\partial K_j$, that $K_j\to K_\infty$ on compact sets in the Hausdorff topology, and that $\lambda\le\det B_j\le\Lambda$ with constants $0<\lambda\le\Lambda$. The angles are smaller than $\pi$, or $K_j$ is invariant near each singular line under a rotation about this line by an angle smaller than $\pi$. We suppose that $\alpha<2\pi/\vartheta-2$ for these angles $\vartheta$.
\begin{enumerate}[label=\textup{(F\arabic*)},start=4]
\item\label{F4} No point of $K_\infty$ outside the singular lines has a neighbourhood in which $K_\infty$ is a disc in a totally geodesic surface that contains the point in its interior~\cite[Lemma~6.1]{TomW}. Suppose in addition that $K_\infty$ has interior points and that the functions $\det B_j$ satisfy a H\"older condition with the exponent $\alpha$ and uniform constants for the path metrics of the induced metrics of $\partial K_j$, or for those of the third fundamental forms. If $o$ does not lie on a singular line, then $\partial K_j$ is near $o_j$, in projective coordinates, the graph of a function that is bounded in $C^{2,\delta}$ for some $\delta>0$, and $B_j$ is bounded near $o_j$~\cite[Lemma~6.2]{TomW}. If $o$ lies on a singular line and is the limit of points $P_j$ of this line in $\partial K_j$, then for every $b\in(0,\alpha)$ there are a radius $\rho>0$ and a constant $C$ with $|B_j|\le C$, $|B_j^{-1}|\le C$ and $|B_j-s_j\id|\le Cr^b$ on the part of $\partial K_j$ near $P_j$ with $r\le\rho$, where $s_j^2$ is the value of $\det B_j$ at $P_j$~\cite[Lemma~6.3]{TomW}.
\end{enumerate}
\space
\section{The topological conditions}\label{sec:topology}

\subsection{Necessity}\label{sec:necessity}
\begin{proposition}\label{prop:necessary}
Suppose that $(N,\Gamma)$ satisfies~\ref{T4} and that $\CC_\theta(N,\Gamma)$ is not empty for some $\theta\in(0,\pi)^n$. Then $(N,\Gamma)$ satisfies~\ref{T1}, \ref{T2} and~\ref{T3}.
\end{proposition}
\begin{proof}
Let $g\in\CC_\theta(N,\Gamma)$. For all integers $k_i$ with $k_i\theta_i\ge2\pi$ we have the space $X$ and the group $\Gamma_k$ of Section~\ref{sec:coverings}. A singular line of $X$ is a closed subset that is not compact, and a meridian of $\gamma_i$ has the order $k_i$ in $\Gamma_k$.

\emph{\ref{T1}.} Let $E\subset M\setminus\Sigma$ be an embedded sphere. It lifts to embedded spheres in $X$, which are pairwise disjoint and do not meet the singular lines. Let $\tilde E$ be one of them. Since $X$ is contractible, $\tilde E$ bounds a compact set $\mathcal B$, which is a ball~\cite{Per03}. A singular line that meets $\mathcal B$ would be contained in it, which is impossible. Let $\gamma\in\Gamma_k$ and $\gamma\tilde E\ne\tilde E$. Then $\mathcal B$ and $\gamma\mathcal B$ are disjoint, or one of them is contained in the interior of the other. The second case does not occur, because both have the same finite volume. As $\tilde E\to E$ is injective, $\gamma\tilde E=\tilde E$ only for $\gamma=1$. So $\mathcal B$ is mapped injectively to $M$, and $E$ bounds a ball in $M\setminus\Sigma$.

\emph{\ref{T2}.} Suppose that $E$ crosses $\Sigma$ in one point, on $\Sigma_i$. The meridian at this point is contractible in $E$ without this point, and so it is trivial in $\Gamma_k$. This is a contradiction. Suppose that $E$ crosses $\Sigma$ in two points, on $\Sigma_i$ and $\Sigma_j$. The meridians at the two points are conjugate in $\Gamma_k$ up to the orientation, and so $k_i=k_j$. Since we may choose $k_i\ne k_j$ if $i\ne j$, both points lie on the same line. A component $\tilde E$ of the preimage of $E$ is a sphere, a cyclic covering of $E$ of order $k_i$ branched over the two points, and it is invariant under a group $Z$ of rotations of order $k_i$ about a singular line. It bounds a ball $\mathcal B$, and as before the images of $\mathcal B$ under elements of $\Gamma_k$ that do not belong to $Z$ are disjoint from $\mathcal B$. A singular line that meets $\mathcal B$, but not $\tilde E$, would be contained in $\mathcal B$. So the intersection of $\mathcal B$ with the singular lines is an arc that is fixed by $Z$. A smooth action of a finite cyclic group on a ball that preserves the orientation is conjugate to an action by rotations; see~\cite[p.~288]{MSc86} and~\cite[Cor.~1.1]{BLP05}. So $\mathcal B/Z$ is a ball that meets $\Sigma$ in an unknotted arc.

\emph{\ref{T3}.} Let $T\subset M\setminus\Sigma$ be an embedded torus that is incompressible in $M\setminus\Sigma$. By the parts that are already proved we can use Lemma~\ref{lem:group}. The preimage of $T$ in $\Nb$ consists of tori, and none of them is incompressible, because $\Pi$ is a torsion-free hyperbolic group and does not contain $\Z^2$. We cut $\Nb$ along the preimage of $T$ and apply the equivariant loop theorem of Meeks and Yau~\cite[Thm.~7]{MY81} to a component of the resulting manifold in which a component of the preimage of $T$ is compressible, and to its stabilizer in the covering group, which preserves the orientation. So there is a compressing disc for the preimage of $T$ whose images under the covering group are equal or disjoint. The elements of the covering group that map this disc to itself preserve its sides, and they act on it as rotations: otherwise an element would have a fixed point on the boundary of the disc, but the preimage of $T$ does not meet the singular lines. So the image of the disc in $M$ is an embedded disc $\Delta$ with $\Delta\cap T=\partial\Delta$ that crosses $\Sigma$ in at most one point, and $\partial\Delta$ is not contractible in $T$. Since $T$ is incompressible in $M\setminus\Sigma$, the disc crosses $\Sigma$ in exactly one point. Let $\Delta\times[0,1]$ be a thin neighbourhood of $\Delta$ on the side of $T$ on which $\Delta$ lies, such that $c=\Sigma\cap(\Delta\times[0,1])$ is a small arc. The sphere
\[
E=\bigl(T\setminus(\partial\Delta\times[0,1])\bigr)\cup(\Delta\times\{0,1\})
\]
crosses $\Sigma$ in the two endpoints of $c$. By~\ref{T2} it bounds a ball $\mathcal B$ such that $\mathcal B\cap\Sigma$ is an unknotted arc with the same endpoints. If $\Delta\times[0,1]$ were not contained in $\mathcal B$, then $c$ and $\mathcal B\cap\Sigma$ would form a closed curve in $\Sigma$, which does not exist. So $c=\mathcal B\cap\Sigma$, and $T$ is the boundary of the complement in $\mathcal B$ of a tube around an unknotted arc. This is a solid torus in $M\setminus\Sigma$, and $T$ is compressible in $M\setminus\Sigma$, a contradiction.
\end{proof}

\subsection{A pattern on the boundary}\label{sec:pattern}
We now construct metrics for the angles $2\pi/k_i$.

\begin{lemma}\label{lem:triangulation}
Every component $S_l$ of $\partial N$ has a triangulation as a simplicial complex and a set of $n_l$ vertices, called marked vertices, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every vertex has degree at least five. The distance of two marked vertices in the $1$-skeleton is at least five.
\item Every closed path in the $1$-skeleton of length at most four is contractible in $S_l$. An embedded cycle of length three is the boundary of a triangle, and an embedded cycle of length four is the boundary of the union of two triangles with a common edge.
\end{enumerate}
\end{lemma}
\begin{proof}
If the genus $g_l$ is positive, we start with a triangulation of $S_l$ with one vertex in the sense of a cell complex; the degree of the vertex is $12g_l-6\ge6$. If $S_l$ is a sphere we start with the icosahedron. We divide every triangle into $m^2$ triangles by lines parallel to the sides. The new vertices have degree six. For large $m$ we obtain a simplicial complex, essential closed paths have length at least five, and there are vertices with large mutual distances. This proves~(a) and the first statement of~(b).

Let $m$ be large and let $\sigma$ be an embedded cycle of length $j\in\{3,4\}$. It bounds a disc of small diameter, and the disc contains no vertex of degree larger than six, if the genus is positive, except possibly one, and at most one vertex of degree five, if $S_l$ is a sphere. For a vertex $v$ of $\sigma$ let $d(v)$ be the number of edges in the closed disc that contain $v$. Then $d(v)\ge2$, and Euler's formula gives
\begin{equation}\label{eq:combgb}
\sum_{v\in\sigma}(4-d(v))+\sum_v(6-\deg v)=6,
\end{equation}
where the second sum is over the vertices in the interior of the disc. In the second sum all terms are at most zero except possibly one, which is one. So the first sum is at least five. If $j=4$, then there is a vertex $v$ of $\sigma$ with $d(v)=2$, because otherwise the first sum is at most four. Its two neighbours on $\sigma$ are joined by an edge that together with the two edges at $v$ bounds a triangle, and the remaining part of the disc is bounded by a cycle of length three. If $j=3$, then again $d(v)=2$ for some $v$, and the edge that joins the two neighbours of $v$ belongs to $\sigma$, since the complex is simplicial. So the disc is a triangle.
\end{proof}

Let $\mathcal P$ be the cell decomposition of $\partial N$ that is dual to these triangulations. Its faces correspond to the vertices of the triangulations, they have at least five edges, and three edges meet at every vertex of $\mathcal P$. By an isotopy we may assume that the points of $\partial\Gamma$ lie in the interior of the faces that correspond to the marked vertices, one in each of these faces.

\begin{lemma}\label{lem:pattern}
Let $c\subset\partial N$ be a simple closed curve that is transversal to $\mathcal P$, does not meet its vertices and crosses its edges in $j\le4$ points. Then $c$ bounds a disc $E'\subset\partial N$ that contains at most one point of $\partial\Gamma$. If $j=0$, the disc is contained in a face. Otherwise $\mathcal P\cap E'$ is a forest with $j$ ends: an arc if $j=2$, a tripod if $j=3$, and either two arcs or a tree with two vertices of degree three if $j=4$. The case $j=1$ does not occur.
\end{lemma}
\begin{proof}
If $j=0$, then $c$ lies in the interior of a face, and we take for $E'$ the disc in this face. Let $j\ge1$. The faces that $c$ passes through define a closed path $\sigma$ of length $j$ in the $1$-skeleton of the triangulation, and $c$ is homotopic to $\sigma$ in the complement of all vertices of the triangulation that do not lie on $\sigma$. By Lemma~\ref{lem:triangulation} $\sigma$ is contractible in the union of its edges and of at most two triangles. So $c$ is contractible in $\partial N$ and bounds a disc $E'$, and we can choose $E'$ such that it contains no vertex of the triangulation outside $\sigma$; if $c$ bounds two discs, one of them has this property. No face of $\mathcal P$ is contained in $E'$, because the faces of the vertices on $\sigma$ meet $c$. The graph $\mathcal P\cap E'$ has therefore no cycles. It is a forest whose ends are the $j$ points of $c$, and its inner vertices have degree three. No component is a single vertex, and every component has at least two ends. This gives the list. The points of $\partial\Gamma$ in $E'$ lie in faces that correspond to marked vertices on $\sigma$. Since $\sigma$ has length at most four, there is at most one of them.
\end{proof}

\subsection{Metrics with angles \texorpdfstring{$2\pi/k$}{2pi/k}}\label{sec:orbifolds}
\begin{proposition}\label{prop:orbifold}
Suppose that $(N,\Gamma)$ satisfies~\ref{T1} to~\ref{T4}. For all integers $k_1,\dots,k_n\ge7$ the space $\CC_\theta(N,\Gamma)$ with $\theta_i=2\pi/k_i$ is not empty.
\end{proposition}
\begin{proof}
Let $\hat{\mathcal O}$ be the $3$-orbifold with the underlying space $N$ in which the faces of $\mathcal P$ are mirrors, two mirrors meet at the angle $\pi/2$ along an edge, three mirrors meet orthogonally at a vertex, and $\gamma_i$ is a singular curve of order $k_i$, which is orthogonal to the mirrors at its endpoints. It is a closed orbifold. Its orientation double covering $\mathcal O$ has the double of $N$ as its underlying space, and its singular locus consists of the edges of $\mathcal P$ with the order two and of the doubles of the arcs $\gamma_i$ with the orders $k_i$. We denote by $\partial N$ also the common boundary of the two copies of $N$ in $\mathcal O$.

\emph{Step 1. A manifold covering.} We show that $\mathcal O$ contains no embedded sphere $E_0$ with one singular point or with two singular points of different orders. Suppose that there are such spheres. We choose one that is transversal to $\partial N$ and to $\mathcal P$ such that the number of circles in $E_0\cap\partial N$ is minimal. The points of $E_0$ on edges of $\mathcal P$ lie on these circles. If a circle crosses edges, then by Lemma~\ref{lem:pattern} it crosses them in at least two points, and $E_0$ has two singular points of order two, which was excluded. So every circle lies in the interior of a face. Suppose that there is a circle. In its face we choose a circle $c$ that is innermost, so that the disc $E'$ in the face with $\partial E'=c$ does not meet $E_0$ in its interior. It contains at most one point of $\partial\Gamma$. The curve $c$ divides $E_0$ into two discs $E_1$ and $E_2$. The spheres $E_1\cup E'$ and $E_2\cup E'$ can be moved such that they are embedded and have fewer circles in common with $\partial N$ than $E_0$. If $E'$ contains no point of $\partial\Gamma$, then the singular points of $E_0$ are distributed to the two spheres, and at least one of them has exactly one singular point or the same two singular points as $E_0$. If $E'$ contains a point of $\partial\Gamma$ of order $k$, then either one of the discs $E_1,E_2$ contains no singular point, and the corresponding sphere has exactly one singular point, or both contain one, of the orders $k'\ne k''$, and one of the pairs $(k',k)$ and $(k'',k)$ consists of different numbers. In all cases we have a contradiction to the minimality. So $E_0$ does not meet $\partial N$, and it is contained in one of the copies of $N$. But then it crosses $\Gamma$ in one point, or in two points on different arcs, which is excluded by~\ref{T2}.

By~\cite[Cor.~1.3]{BLP05} the orbifold $\mathcal O$ is the quotient of a manifold by a finite group. So the orbifold fundamental group of $\hat{\mathcal O}$ has a torsion-free normal subgroup of finite index that is contained in that of $\mathcal O$, and there are a closed connected orientable $3$-manifold $W$ and a finite group $G$ of diffeomorphisms of $W$ with $W/G=\hat{\mathcal O}$.

\emph{Step 2. Spheres.} We show that every embedded sphere in $W$ bounds a ball. Let $G_0\subset G$ be the subgroup of index two of the elements that preserve the orientation, so that $W/G_0=\mathcal O$, and let $\tilde W$ be the universal covering of $W$. It is also a covering of the orbifold $\mathcal O$. Let $E$ be an embedded sphere in $\mathcal O$ that is transversal to the singular locus and has a positive orbifold Euler characteristic. Then $E$ has at most three singular points. By Step~1 it has not exactly one, and if it has two, then their orders are equal. So the universal covering of the orbifold $E$ is a sphere, and the components of the preimage of $E$ in $\tilde W$ are spheres, because $\tilde W$ is a manifold.

\emph{Claim. These components are homologous to zero in $\tilde W$.} By a small isotopy that preserves the singular locus we may assume that $E$ is transversal to $\partial N$ and to $\mathcal P$, does not meet the vertices of $\mathcal P$ and has no point of $\Gamma$ in common with $\partial N$. We use induction on the number of circles in $E\cap\partial N$. If there are no circles, then $E$ lies in the interior of one of the copies of $N$. Its singular points have orders at least seven, and there are at most two of them, since $2-3(1-\frac17)<0$. By~\ref{T1} and~\ref{T2} $E$ bounds a ball that contains no point of $\Gamma$ or one unknotted arc. The components of the preimage of this ball in $\tilde W$ are balls, and each component of the preimage of $E$ bounds one of them.

Suppose that there are circles. Each of them crosses edges of $\mathcal P$ in at most three points, and the disc in Lemma~\ref{lem:pattern} is defined for it. In this disc for one circle we choose a circle $c$ that is innermost. It bounds a disc $E'\subset\partial N$ that contains at most one point of $\partial\Gamma$ and does not meet $E$ in its interior, and $\mathcal P\cap E'$ is a part of a forest. Let $j\le3$ be the number of points in which $c$ crosses $\mathcal P$, and let $p'\in\{0,1\}$ be the number of points of $\partial\Gamma$ in $E'$. As in Lemma~\ref{lem:pattern} $\mathcal P\cap E'$ is empty, an arc or a tripod for $j=0,2,3$, and $j\ne1$. Let $U=E'\times[-1,1]$ be a thin neighbourhood of $E'=E'\times\{0\}$ in $\mathcal O$ with $E\cap U=c\times[-1,1]$. The curve $c$ divides $E$ into two discs. Let $a_1$ and $a_2$ be the numbers of their singular points, so that $a_1+a_2+j\le3$. We remove $c\times(-1,1)$ from $E$ and add the discs $E'\times\{\pm1\}$. This gives two embedded spheres $E_1$ and $E_2$ that have fewer circles in common with $\partial N$ than $E$. The discs $E'\times\{\pm1\}$ do not meet $\mathcal P$, which is contained in $\partial N$. So $E_i$ has $a_i+p'$ singular points, and by Step~1 this number is not one.

If $j\ge2$, then $a_1+a_2\le1$. So one of the numbers $a_i$ is zero, hence $p'=0$, and then $a_1=a_2=0$. In this case $E_1$ and $E_2$ have no singular points, and $U$ is the quotient of a ball by a group $(\Z/2)^{j-1}$ of rotations. If $j=0$ and $p'=0$, then neither $a_1$ nor $a_2$ is equal to one, and since their sum is at most three, one of the spheres $E_i$ has no singular point and the other one has the same singular points as $E$. Here $U$ is a ball without singular points. If $j=0$ and $p'=1$, then $a_1,a_2\ge1$, and we may assume that $a_1=1$ and $a_2\le2$. Then $E_1$ has two singular points, one of them on the arc of $\Gamma$ that crosses $E'$, and by Step~1 both have the same order. So $E_2$ has as many singular points as $E$, with the same orders. Here $U$ is the quotient of a ball by a cyclic group of rotations. In all cases $E_1$ and $E_2$ have positive orbifold Euler characteristic, and by induction the claim holds for them. The components $\tilde U$ of the preimage of $U$ in $\tilde W$ are balls.

Let $\tilde E$ be a component of the preimage of $E$. The preimage of $E'\times\{\pm1\}$ in the sphere $\partial\tilde U$ is a union of disjoint discs. So the preimage of $c\times[-1,1]$ in $\partial\tilde U$ is connected, and it is contained in $\tilde E$ or disjoint from $\tilde E$. We replace the intersection of $\tilde E$ with each of the finitely many balls $\tilde U$ that it meets by the discs of $\partial\tilde U$ just described. The result is a union of components of the preimages of $E_1$ and $E_2$. With suitable orientations $\tilde E$ is the sum of these spheres and of spheres $\partial\tilde U$ as a cycle. So it is homologous to zero, and the claim is proved.

Suppose that $\pi_2(W)\ne0$. By the equivariant sphere theorem of Meeks and Yau~\cite{MY80}, see~\cite[Thm.~3.21]{BMP03}, applied to the group $G_0$, which preserves the orientation, there is an embedded sphere $T\subset W$ that is not homotopic to zero and for which $\gamma T=T$ or $\gamma T\cap T=\emptyset$ for all $\gamma\in G_0$. If an element of $G_0$ maps $T$ to itself and exchanges its sides, we replace $T$ by a component of the boundary of a small invariant neighbourhood. Then the stabilizer of $T$ preserves the orientation of $T$, and the image of $T$ in $\mathcal O$ is an embedded sphere that is transversal to the singular locus and has a positive orbifold Euler characteristic. By the claim a lift of $T$ to $\tilde W$ is homologous to zero, and by the theorem of Hurewicz $T$ is homotopic to zero, a contradiction. So $\pi_2(W)=0$. Then every embedded sphere in $W$ bounds a compact contractible manifold, which is a ball by the theorem of Perelman~\cite{Per03}.

\emph{Step 3. Tori.} Let $T\subset W$ be an embedded torus such that $\gamma T=T$ or $\gamma T\cap T=\emptyset$ for all $\gamma\in G$. We show that $T$ is compressible in $W$. If an element of $G$ maps $T$ to itself and exchanges its sides, we replace $T$ by a component of the boundary of a small invariant neighbourhood. So we may assume that $T$ is two-sided in this equivariant sense. The image $E$ of $T$ in $\hat{\mathcal O}$ is then a surface in $N$ that is orientable, transversal to $\Gamma$ and to the mirrors, with $E\cap\partial N=\partial E$. Its orbifold Euler characteristic is that of $T$ divided by a positive integer. If $E$ is a disc that crosses $\Gamma$ in $p$ points with the orders $k'_1,\dots,k'_p$ and whose boundary crosses $\mathcal P$ in $j$ points, then
\begin{equation}\label{eq:orbeuler}
\chi^{\mathrm{orb}}(E)=1-\frac j4-\sum_{q=1}^p\Bigl(1-\frac1{k'_q}\Bigr).
\end{equation}
In general the last two terms are subtracted from the Euler characteristic of the underlying surface.

Here $\chi^{\mathrm{orb}}(E)=0$, and since $k_i\ge7$, $E$ is a torus in $N\setminus\Gamma$, a disc with $p=0$ and $j=4$, or an annulus with $p=0$ and $j=0$. In the first case $E$ is compressible in $N\setminus\Gamma$ by~\ref{T3}, and a compressing disc lifts to $W$. In the second case let $E'\subset\partial N$ be the disc of Lemma~\ref{lem:pattern} with $\partial E'=\partial E$. The sphere $E\cup E'$, moved into the interior of $N$, crosses $\Gamma$ in at most one point near $E'$. By~\ref{T2} there is no such point, and by~\ref{T1} $E\cup E'$ bounds a ball that does not meet $\Gamma$. The graph $\mathcal P\cap E'$ consists of two arcs or is a tree with four ends. The orbifold fundamental group of this ball is generated by one reflection for each of the three or four components of $E'\setminus\mathcal P$; two of them commute if the components have a common edge. So it is the product of an infinite dihedral group with $\Z/2$ or with $(\Z/2)^2$. The component of the preimage of the ball in $W$ with the boundary $T$ has a fundamental group that contains $\Z$ with finite index, and so $T$ is compressible. In the third case each of the two boundary curves of $E$ lies in a face and bounds there a disc with at most one point of $\partial\Gamma$. So a power of this curve is trivial in the orbifold fundamental group of $\hat{\mathcal O}$. But it has infinite order in that of $E$. So $\pi_1(T)\to\pi_1(W)$ is not injective.

\emph{Step 4. Geometrization.} By Step~2 $W$ is irreducible. Suppose that $W$ contains an incompressible torus. By the first part of the proof of~\cite[Thm.~8.6]{MSc86} the frontier of the characteristic submanifold of $W$ can be chosen such that its components are mapped by the elements of $G$ to themselves or to disjoint components. If it is not empty, then its components are incompressible tori, in contradiction to Step~3. So $W$ is a Seifert manifold in this case. If $W$ contains no incompressible torus, then $W$ is a geometric manifold by the geometrization theorem of Perelman~\cite{Per03}. In both cases $W$ is an irreducible closed manifold that has one of the geometries $\HH^3$, $S^3$, $\mathbb E^3$, $\mathrm{Nil}$, $\HH^2\times\R$ and $\widetilde{\mathrm{SL}}_2(\R)$. By the theorems of Dinkelbach and Leeb~\cite[Thms.~E and~H]{DL09} for $S^3$ and $\HH^3$ and of Meeks and Scott~\cite[Thm.~2.1]{MSc86} for the other four geometries the metric can be chosen such that $G$ acts by isometries.

Let $f$ be a face of $\mathcal P$. In $W$ there is a reflection in $G$ whose fixed point set contains a lift of $f$, and the component $F_f$ of the fixed point set that contains this lift is a closed totally geodesic surface that is tiled by copies of $f$. Since $f$ has at least five edges, \eqref{eq:orbeuler} shows that the orbifold Euler characteristic of $f$ is at most $1-\frac54<0$. So $\chi(F_f)<0$. If two faces have a common edge, then the corresponding surfaces intersect orthogonally. This excludes all geometries except $\HH^3$. Totally geodesic surfaces in $S^3$ and in $\mathbb E^3$ have curvature $1$ and $0$. Manifolds with the geometry $\mathrm{Nil}$ or $\widetilde{\mathrm{SL}}_2(\R)$ have no isometries that reverse the orientation. In $\HH^2\times\R$ totally geodesic surfaces are horizontal or flat. So the surfaces $F_f$ would be horizontal, but two horizontal surfaces do not intersect orthogonally. Hence $W$ is hyperbolic, and $\hat{\mathcal O}=\HH^3/\Delta$ for a discrete cocompact group $\Delta$ of isometries.

\emph{Step 5. The convex set.} The preimage in $\HH^3$ of the mirrors of $\hat{\mathcal O}$ is a union of planes, the fixed point sets of the reflections in $\Delta$ that are conjugate to the reflections in the faces. Let $\mathcal K$ be the closure of a component of the complement of these planes. It is an intersection of half-spaces, hence convex. Its stabilizer $\Delta_0$ in $\Delta$ acts cocompactly on $\mathcal K$, and $\mathcal K/\Delta_0$ is the orbifold with the underlying space $N$ and the order $k_i$ along $\gamma_i$, because it is a component of the complement of the mirrors in $\hat{\mathcal O}$, together with its boundary. So $\mathcal K/\Delta_0$ is a compact convex subset of the complete hyperbolic cone-manifold $\HH^3/\Delta_0$, whose singular locus consists of lines with the angles $2\pi/k_i$. By~\eqref{eq:rays} the complement of $\mathcal K/\Delta_0$ is a product, and $\HH^3/\Delta_0$ with its singular locus is homeomorphic to the interior of $(N,\Gamma)$. This defines an element of $\CC_\theta(N,\Gamma)$ with $\theta_i=2\pi/k_i$.
\end{proof}
\space
\section{Spheres that cross the singular locus in three points}\label{sec:angles}

\subsection{Necessity of the condition on the angles}\label{sec:turnover}
\begin{proposition}\label{prop:turnover}
Let $(N,\Gamma)$ satisfy~\ref{T4} and let $\theta\in(0,\pi)^n$. If $\CC_\theta(N,\Gamma)$ is not empty, then $\theta$ satisfies~\eqref{eq:turnover}.
\end{proposition}
\begin{proof}
Let $E$ be a sphere in $M$ that crosses $\Sigma$ in three points, on $\Sigma_a$, $\Sigma_b$ and $\Sigma_c$. We choose integers $k_i\ge4$ with $k_i\theta_i\ge2\pi$ and use the space $X$ and the group $\Gamma_k$ of Section~\ref{sec:coverings}. The meridians at the three points, joined to a base point in $E$, define elements $R_a,R_b,R_c\in\Gamma_k$ with
\[
R_aR_bR_c=1
\]
that are rotations by the angles $\theta_a$, $\theta_b$ and $\theta_c$, each in one of the two directions, about singular lines $l_a$, $l_b$ and $l_c$ of $X$.

\emph{The three lines are different.} The set of fixed points of a non-trivial rotation about $l_c$ is convex, and near $l_c$ it is equal to $l_c$. So it is $l_c$. If $l_a=l_b$, then $R_c=(R_aR_b)^{-1}$ fixes the points of $l_a$, and $l_c=l_a$. The same holds for the other pairs. So if two of the lines are equal, then all three are, and $R_a,R_b,R_c$ are equal to $\varrho^{\pm1}$ for one rotation $\varrho$ of order $k_a$. Then one of the numbers $\pm1$, $\pm3$ is divisible by $k_a\ge4$, a contradiction.

\emph{A minimum.} For $p\in l_c$ let $f(p)=d(p,l_a)+d(p,l_b)$. Different singular lines of $X$ have different ends: a line outside $\Ct$ consists of normal rays of $\Ct$ by~\eqref{eq:rays}, and these diverge. So $f$ is a convex function on $l_c$ that tends to infinity at both ends. Let $p$ be a point where it attains its minimum, let $x_a$ and $x_b$ be the nearest points to $p$ on $l_a$ and $l_b$, and let $q=R_b p$. Since $R_aR_b=R_c^{-1}$ fixes $p$, we have $R_a q=p$. As $R_a$ fixes the points of $l_a$ and $R_b$ those of $l_b$, the points $x_a$ and $x_b$ are also the nearest points to $q$. The directions at $x_a$ of the geodesics to $p$ and to $q$ are orthogonal to $l_a$, and the rotation $R_a$ maps one of them to the other. Since $\theta_a<\pi$ and the total angle at $l_a$ is at least $2\pi$, the angle between them is $\theta_a$. In the same way the angle at $x_b$ between the geodesics to $p$ and to $q$ is $\theta_b$.

\emph{The angles at $p$ and $q$.} The space of directions of $X$ at $p$ is the suspension of a circle of length $k_c\theta_c$, whose poles are the two directions of $l_c$. Let $v_a$ and $v_b$ be the directions at $p$ of the geodesics to $x_a$ and $x_b$, and let $\varphi_a,\varphi_b$ be their angles with one of the poles. By the first variation formula, applied in both directions of $l_c$, the minimality of $f$ gives $\cos\varphi_a+\cos\varphi_b=0$. So $\varphi_b=\pi-\varphi_a$, and $v_a$ and $v_b$ have opposite latitudes. If $v_a$ is a pole, then $v_b$ is the other pole, both angles in~\eqref{eq:anglesum} below are equal to $\pi$, and~\eqref{eq:anglesum} holds. We suppose now that $v_a$ and $v_b$ are not poles. The isometry $R_a$ maps $q$ to $p$ and $x_a$ to $x_a$, and it maps $x_b=R_b x_b$ to $R_aR_b x_b=R_c^{-1}x_b$. So the angle at $q$ between the geodesics to $x_a$ and to $x_b$ is equal to the distance of $v_a$ and $R_c^{-1}v_b$ in the space of directions at $p$. Two points of opposite latitudes $\pm\lambda$ whose longitudes differ by $\delta\le\pi$ have a distance $d_0$ with
\[
\cos d_0=-\sin^2\lambda+\cos^2\lambda\cos\delta\le\cos\delta,
\]
and hence $d_0\ge\delta$; if the longitudes differ by more than $\pi$, the distance is $\pi$. The rotation $R_c^{-1}$ changes the longitude by $\theta_c$. So the differences of the longitudes of $v_b$ and $v_a$ and of $v_a$ and $R_c^{-1}v_b$ have at least the sum $\theta_c$, and
\begin{equation}\label{eq:anglesum}
\angle_p(x_a,x_b)+\angle_q(x_a,x_b)\ge\theta_c .
\end{equation}

\emph{Conclusion.} The triangles with the vertices $x_a,p,q$ and $x_b,p,q$ are isosceles with the angles $\theta_a,\theta_b\in(0,\pi)$ at $x_a$ and $x_b$ and sides of positive length. So they are not degenerate, and in a $\mathrm{CAT}(-1)$ space the sum of the angles of each of them is smaller than $\pi$. By the triangle inequality for the angles at $p$ and at $q$ the sum of the angles of the two triangles is at least $\theta_a+\theta_b$ plus the left side of~\eqref{eq:anglesum}. So $\theta_a+\theta_b+\theta_c<2\pi$.
\end{proof}

Theorem~\ref{thm:deformation} says that~\eqref{eq:turnover} is also sufficient. Propositions~\ref{prop:necessary} and~\ref{prop:turnover} prove one direction of the first statement of this theorem.

\subsection{Uniform tubes around the singular lines}\label{sec:tubes}
\begin{lemma}\label{lem:tubes}
Let $(N,\Gamma)$ satisfy~\ref{T4} and let $\Theta_0\subset\Theta(N,\Gamma)$ be compact. There is $\eps_1>0$ such that for all $\theta\in\Theta_0$ and $g\in\CC_\theta(N,\Gamma)$ every geodesic segment in $M$ of positive length with endpoints in $\Sigma$ that is orthogonal to $\Sigma$ at its endpoints has at least the length $2\eps_1$. So the tubes of radius $\eps_1$ around the lines $\Sigma_i$ are embedded and disjoint, and different singular lines of the spaces $X$ in Section~\ref{sec:coverings} have at least the distance $2\eps_1$.
\end{lemma}
For $S\times\R$ this is~\cite[Lemma~2.8]{LS14} for different lines and~\cite[Lemma~3.5]{TomU}. We give the proof, because the product structure is used there in the last step. Here it is replaced by the condition~\eqref{eq:turnover}.
\begin{proof}
Let $2\delta(g)$ be the infimum of the lengths of these segments. The retraction to $C(g)$ maps a path between points of $\Sigma$ to a path between points of $\Sigma$, does not increase its length and preserves its homotopy class relative to $\Sigma$. So it is sufficient to consider segments in $C(g)$, and the infimum is attained and positive. Suppose that there are $g_j\in\CC_{\theta_j}(N,\Gamma)$ with $\theta_j\in\Theta_0$ and $\delta_j=\delta(g_j)\to0$. We may assume that $\theta_j\to\theta\in\Theta_0$. Let $y_j\in\Sigma$ be an endpoint of a segment of length $2\delta_j$. We multiply the metric $g_j$ by $(2\delta_j)^{-1}$. Then the ball of radius $\frac12$ around $y_j$ is isometric to a ball around a point of a singular line in a model space, and it contains a smooth ball whose radius is bounded from below and whose centre has a bounded distance from $y_j$. We apply the following theorem with these centres as base points. By the compactness theorem of Boileau, Leeb and Porti~\cite[Cor.~3.22]{BLP05} a subsequence converges geometrically to a complete Euclidean cone-manifold $\mathcal E$: for every $R$ and large $j$ there are embeddings of the ball of radius $R$ in $\mathcal E$ in $M$ that preserve the singular loci, are bilipschitz for the rescaled metrics with constants that tend to $1$, and whose images contain the balls of radius $R-1$ around $y_j$.

The space $\mathcal E$ is not compact, since $M$ is connected and not compact. Its cone angles are the numbers $\theta_i$ and smaller than $\pi$, its singular locus has no vertices, because different singular segments have at least the distance one, and it contains no closed curves, because $\Sigma$ does not. It contains a segment of length one that is orthogonal to the singular locus at its endpoints. We use the classification of non-compact Euclidean cone-manifolds~\cite[Thm.~4.1]{BLP05}. The list contains bundles over a circle, a ray or a compact interval whose fibres are smooth planes or planes with one cone point, and whose fibres over the endpoints are singular of index two. If the fibre is a smooth plane, the singular locus of such a bundle is empty or consists of edges of angle $\pi$ in the fibres over the endpoints. If the fibre has a cone point, the cone points form a closed curve, or there are fibres over endpoints, and these contain a vertex or an edge of angle $\pi$. So these bundles do not occur here. By the classification $\mathcal E$ is the product of $\R$ and a cone, which does not contain such a segment, or the product of $\R$ and a closed flat surface $\mathcal E_0$ with cone points, or the quotient of such a product by a map $(y,t)\mapsto(\tau(y),-t)$ with an isometric involution $\tau$ of $\mathcal E_0$ without fixed points that reverses the orientation. The curvature of every cone point of $\mathcal E_0$ is between $\pi$ and $2\pi$. So $\mathcal E_0$ is a sphere with three cone points, whose curvatures have the sum $4\pi$, that is, the sum of the three angles is $2\pi$. An involution without fixed points would permute the three cone points without fixing one. So $\mathcal E=\mathcal E_0\times\R$. For large $j$ the image of $\mathcal E_0\times\{0\}$ in $M$ is an embedded sphere that crosses $\Sigma$ in exactly three points, and the sum of the numbers $\theta_i$ for the corresponding lines is $2\pi$. This contradicts~\eqref{eq:turnover} for $\theta$.
\end{proof}
\space
\section{Compactness}\label{sec:compact}

In this section $(N,\Gamma)$ satisfies~\ref{T1} to~\ref{T4}. The spaces $\T_\theta(\partial N)$ for different angles are identified with $\R^D$ by Fenchel--Nielsen coordinates; for spheres with three cone points there are no coordinates. We prove the following theorem.

\begin{theorem}\label{thm:compactness}
Let $\theta_j\to\theta$ in $\Theta(N,\Gamma)$ and let $g_j\in\CC_{\theta_j}(N,\Gamma)$. If the Fenchel--Nielsen coordinates of the metrics $m(g_j)$ are bounded, then a subsequence of $(g_j)$ converges in $\cQ$ to an element of $\CC_\theta(N,\Gamma)$.
\end{theorem}

We fix a compact set $\Theta_0\subset\Theta(N,\Gamma)$ that contains all $\theta_j$ and integers $k_i\ge7$ with $k_i\theta_i\ge2\pi$ for all $\theta\in\Theta_0$. Let $\Nb$ and $\Pi=\pi_1(\Nb)$ be as in Lemma~\ref{lem:group}, and let $X_j$ be the $\mathrm{CAT}(-1)$ space for $g_j$ in Section~\ref{sec:coverings}, on which $\Pi$ acts freely and properly discontinuously. The preimage of $C(g_j)$ in $X_j$ is denoted by $\Ct_j$, and $\bar C_j=\Ct_j/\Pi$.

\subsection{Almost invariant geodesics}\label{sec:geodesics}
\begin{lemma}\label{lem:displacement}
Let $\mathcal F_0\subset\Pi$ be a finite set that generates a group containing a free group of rank two. Let $x_j,y_j\in X_j$ be points with $L_j=d(x_j,y_j)\to\infty$, and let $\eps_j\to0$. It is not possible that
\[
d(ux_j,x_j)\le\eps_jL_j\quad\text{and}\quad d(uy_j,y_j)\le\eps_jL_j\qquad\text{for all }u\in\mathcal F_0
\]
for infinitely many $j$.
\end{lemma}
For $S\times\R$ and bounded displacements this is a part of the proof of~\cite[Prop.~3.10]{TomU}.
\begin{proof}
Suppose that the inequalities hold for a subsequence. Let $\varsigma\colon[0,L_j]\to X_j$ be the geodesic from $x_j$ to $y_j$. For $u\in\mathcal F_0$ the geodesic $u\varsigma$ has endpoints at the distance at most $\eps_jL_j$ from those of $\varsigma$. The comparison with hyperbolic triangles shows that there is a number $s_u$ with $|s_u|\le\eps_jL_j+1$ and
\begin{equation}\label{eq:fellow}
d(u\varsigma(t),\varsigma(t+s_u))\le C\exp\bigl(-\min(t,L_j-t)+3\eps_jL_j\bigr)
\end{equation}
for $\frac14L_j\le t\le\frac34L_j$. We apply~\eqref{eq:fellow} to products of a fixed number of elements of $\mathcal F_0$ and their inverses. If $t$ is in the middle third $[\frac13L_j,\frac23L_j]$, all parameters stay in $[\frac14L_j,\frac34L_j]$ for large $j$, the errors add up to at most $C'e^{-L_j/5}$, and the parameter is shifted by the sum of the numbers $\pm s_u$. For commutators of such products these shifts cancel. The commutator subgroup of a free group of rank two contains elements $w_1,\dots,w_4$ that generate a free group of rank four, and we fix such elements in the group generated by $\mathcal F_0$; they are products of a fixed number of commutators. Then
\begin{equation}\label{eq:smallmove}
d(w_i\varsigma(t),\varsigma(t))\le C\rho_j^2,\qquad\rho_j=e^{-L_j/10},\qquad\tfrac13L_j\le t\le\tfrac23L_j .
\end{equation}

Suppose that all points of the middle third of $\varsigma$ have a distance of at most $\rho_j$ from the union of the singular lines. By Lemma~\ref{lem:tubes} the neighbourhoods of radius $\rho_j$ of different singular lines are disjoint for large $j$. So the middle third is contained in the neighbourhood of one singular line $l$. By~\eqref{eq:smallmove} the line $w_1l$ comes closer to $l$ than $3\rho_j$, and $w_1l=l$ by Lemma~\ref{lem:tubes}. The stabilizer of $l$ is finite and $\Pi$ is torsion-free. So $w_1=1$, a contradiction.

Hence there is a point $z$ in the middle third whose distance from the singular lines is larger than $\rho_j$. The ball of radius $\rho_j$ around $z$ is isometric to a ball in $\HH^3$, and by~\eqref{eq:smallmove} near $z$ the isometry $w_i$ is the restriction of an isometry $\phi_i$ of $\HH^3$. For an isometry $\phi$ of $\HH^3$ let $|\phi|$ be the maximal displacement of the points of the ball of radius $\rho_j/2$ around $z$, divided by $\rho_j$. If the metric is multiplied by $1/\rho_j$, the curvature tends to zero. So there are constants $\eps_2>0$ and $C_0$, which do not depend on $j$, such that
\begin{equation}\label{eq:zassenhaus}
|\phi\phi'\phi^{-1}\phi'^{-1}|\le C_0|\phi||\phi'|\qquad\text{if }|\phi|,|\phi'|\le\eps_2 .
\end{equation}
The isometry $\phi_i$ preserves the orientation and moves the points of the segment of $\varsigma$ in this ball by at most $C\rho_j^2$. So there is a rotation $\phi_i'$ about the geodesic containing this segment with $|\phi_i\phi_i'^{-1}|\le C\rho_j$. Rotations about the same geodesic commute. Therefore the isometries that correspond to $v_1=w_1w_2w_1^{-1}w_2^{-1}$ and $v_2=w_3w_4w_3^{-1}w_4^{-1}$ have the size at most $C\rho_j$. For large $j$ this is smaller than $\min(\eps_2,1/(2C_0))$. We fix such a $j$ and define $z_1=v_1$ and $z_{i+1}=z_iv_2z_i^{-1}v_2^{-1}$. By~\eqref{eq:zassenhaus} the sizes of the corresponding isometries tend to zero for $i\to\infty$. The elements $v_1$ and $v_2$ generate a free group of rank two, and by induction $z_i$ is not trivial and does not commute with $v_2$. Since $\Pi$ acts freely, $0<d(z_iz,z)\to0$ for $i\to\infty$. This contradicts the proper discontinuity of the action.
\end{proof}

\subsection{Bounded displacement}\label{sec:trees}
\begin{proposition}\label{prop:displacement}
Suppose that the Fenchel--Nielsen coordinates of $m(g_j)$ are bounded, and let $\mathcal F$ be a finite set of generators of $\Pi$. There are a constant $C$ and points $x_j\in\Ct_j$ with $d(ux_j,x_j)\le C$ for all $u\in\mathcal F$ and all $j$.
\end{proposition}
\begin{proof}
For $x\in\Ct_j$ let $\mathsf d_j(x)=\max_{u\in\mathcal F}d(ux,x)$, and let $\delta_j=\inf_x\mathsf d_j(x)$. Suppose that the assertion is false. After passing to a subsequence we have $\delta_j\to\infty$. We choose $x_j\in\Ct_j$ with $\mathsf d_j(x_j)\le\delta_j+1$ and a non-principal ultrafilter on the set of the indices $j$. The ultralimit $\mathcal T'$ of the pointed spaces $(\Ct_j,\delta_j^{-1}d,x_j)$ is an $\R$-tree, since these are $\mathrm{CAT}(-\delta_j^2)$ spaces, and $\Pi$ acts on it by isometries. There is no point that is fixed by $\Pi$: such a point would be represented by points $z_j\in\Ct_j$ with $\mathsf d_j(z_j)/\delta_j\to0$ along the ultrafilter.

\emph{Stabilizers of arcs.} Suppose that a subgroup of $\Pi$ that contains a free group of rank two fixes the endpoints of a non-trivial arc in $\mathcal T'$. The endpoints are represented by points whose distance is at least $c\,\delta_j$ with $c>0$ and which are moved by two generators of the free group by distances $o(\delta_j)$. This contradicts Lemma~\ref{lem:displacement}. By Lemma~\ref{lem:group}(a) the stabilizers of non-trivial arcs are trivial or infinite cyclic.

\emph{Boundary groups.} Let $\Sb$ be a component of $\partial\Nb$ and let $P$ be the image of $\pi_1(\Sb)$ in $\Pi$. We show that $P$ has a fixed point in $\mathcal T'$. The metrics $m(g_j)$ are metrics on $\partial N$ up to isotopies relative to $\partial\Gamma$, with bounded Fenchel--Nielsen coordinates. So there are homeomorphisms from $\partial N$, with a fixed metric with cone points, to the boundary surfaces of $C(g_j)$, or to $\mathcal DC(g_j)$, that are compatible with the markings and have Lipschitz constants that do not depend on $j$. We lift them to $\partial\Nb$. It follows that the elements of a finite set of generators of $\pi_1(\Sb)$ are represented by loops of bounded length on the corresponding component of the boundary of $\bar C_j$, or of its two-sided boundary. Hence there are points $p_j\in\Ct_j$ on the preimage of this component and a finite set $\mathcal F_P$ of generators of $P$ with
\[
d(up_j,p_j)\le C\qquad(u\in\mathcal F_P).
\]
Here all closed curves on $\Sb$ are controlled, also those that are contractible in $\Nb$. Suppose that $d(x_j,p_j)/\delta_j$ is not bounded along the ultrafilter. The elements of $\mathcal F_P$ move $x_j$ by at most $C'\delta_j$. Let $q_j$ be the point at the distance $(C'+1)\delta_j$ from $x_j$ on the geodesic $\varsigma$ from $x_j$ to $p_j$. Let $D_j=d(x_j,p_j)$ and $T_j=(D_j/\delta_j)^{1/2}$, so that $T_j\to\infty$ and $T_j/D_j\to0$ along the ultrafilter. As in~\eqref{eq:fellow} $u\varsigma(t)$ is close to $\varsigma(t+s_u)$ for $(C'+1)\delta_j\le t\le D_j-T_j$, with an error that tends to zero, where $s_u$ does not depend on $t$. The function $t\mapsto d(u\varsigma(t),\varsigma(t))$ is convex, at most $C'\delta_j$ for $t=0$ and at most $C$ for $t=D_j$. So for $t=D_j-T_j$ it is at most $C+C'\delta_jT_j/D_j=C+C'/T_j$, and $|s_u|\le C+o(1)$. So $q_j$ is moved by the elements of $\mathcal F_P$ by at most $C+1$, and $d(q_j,p_j)/\delta_j$ is not bounded. This contradicts Lemma~\ref{lem:displacement}, since $P$ contains a free group of rank two by Lemma~\ref{lem:group}(c). So $d(x_j,p_j)/\delta_j$ is bounded along the ultrafilter, and the sequence $(p_j)$ defines a fixed point of $P$ in $\mathcal T'$.

\emph{Splitting.} Since $\Pi$ is finitely generated and has no fixed point, there is a minimal invariant subtree $\mathcal T\subset\mathcal T'$. The groups $P$ have fixed points in $\mathcal T$, namely the projections of those in $\mathcal T'$. The tree $\mathcal T$ is not a line, because otherwise $\Pi$ would be virtually solvable. We apply~\cite[Cor.~5.2]{Gui08} to the group $\Pi$ and the finite family of the subgroups $P$, one for each component of $\partial\Nb$. The hypotheses are the ascending chain condition for the stabilizers of arcs and that the stabilizers of unstable arcs are finitely generated and not conjugate to proper subgroups of themselves. They are satisfied by Lemma~\ref{lem:group}(a). The conclusion is that $\Pi$ splits as an amalgamated product or an HNN extension, such that every group $P$ is conjugate into a vertex group, over a group that is an extension of a cyclic group by the stabilizer of an arc. This edge group is solvable. So it is trivial or infinite cyclic by Lemma~\ref{lem:group}(a). Let $\mathcal T_1$ be the corresponding simplicial tree, on which $\Pi$ acts without a fixed point and without inversions, such that every $P$ fixes a vertex.

\emph{A dual surface.} Let $\tilde N$ be the universal covering of $\Nb$. We choose a $\Pi$-equivariant map $f\colon\tilde N\to\mathcal T_1$ that maps each component of the preimage of $\partial\Nb$ to a vertex that is fixed by its stabilizer, and that is transversal to the midpoints of the edges. The preimage of the midpoints is mapped to a compact two-sided surface $\mathcal S\subset\Nb$ that does not meet $\partial\Nb$. So $\mathcal S$ is closed. By a standard argument, see~\cite[Prop.~2.3.1 and its proof]{CS83}, we can change $f$ in the interior such that all components of $\mathcal S$ are incompressible and no component is a sphere: if the fundamental group of a component does not inject, the loop theorem gives a compressing disc, along which $\mathcal S$ is compressed by a change of $f$, and spheres bound balls by Lemma~\ref{lem:group}(b). The fundamental group of a component of $\mathcal S$ is then mapped injectively to the stabilizer of an edge, and it is cyclic. By Lemma~\ref{lem:group}(b) there is no such surface, and $\mathcal S=\emptyset$. So the image of $f$ does not contain midpoints of edges and is contained in the open star of one vertex of radius $\frac12$. This vertex is fixed by $\Pi$, a contradiction.
\end{proof}

\subsection{The diameter of the convex core}\label{sec:diameter}
\begin{proposition}\label{prop:diameter}
If the Fenchel--Nielsen coordinates of $m(g_j)$ are bounded, then the diameters of the sets $C(g_j)$ are bounded.
\end{proposition}
\begin{proof}
Let $x_j$ be the points of Proposition~\ref{prop:displacement}. For every component $\Sb$ of $\partial\Nb$ and a fixed component of its preimage in $\tilde N$ let $p_j\in\Ct_j$ be as in the proof of this proposition. The points $x_j$ and $p_j$ are moved by the generators of $P$ by bounded distances. By Lemma~\ref{lem:displacement} $d(x_j,p_j)$ is bounded.

We choose a triangulation of $\Nb$ such that $\partial\Nb$ is a subcomplex and define $\Pi$-equivariant maps $f_j\colon\tilde N\to\Ct_j$. On the preimage of $\partial\Nb$ let $f_j$ be the lift of the homeomorphisms with bounded Lipschitz constants from $\partial\Nb$ to the boundary of $\bar C_j$, or to its two-sided boundary followed by the map to $\bar C_j$. The vertices in the interior of $\Nb$ are represented by finitely many vertices of $\tilde N$, which we map to $x_j$. Then we extend $f_j$ to the simplices that are not contained in the preimage of $\partial\Nb$ by increasing dimension: we choose one simplex in every orbit of $\Pi$, which acts freely on the simplices; $f_j$ is given on its boundary, and we extend it by the geodesic cone from one point of the image of the boundary, which is contained in the convex set $\Ct_j$. The extension to the other simplices is determined by the equivariance. Finitely many simplices represent all orbits, and the images of their vertices and of the simplices in the boundary have a bounded distance from $x_j$. So the images of all simplices have bounded diameters.

If $C(g_j)$ has interior points, the induced map $\Nb\to\bar C_j$ maps the boundary to the boundary by a homeomorphism that preserves the orientation. So it has degree one and is onto, and $\bar C_j$ is a connected union of a fixed number of sets with bounded diameters. Hence its diameter is bounded. If $C(g_j)$ is flat, its diameter is not larger than that of the metric $m(g_j)$.
\end{proof}

\subsection{Homeomorphisms that are the identity on the boundary}\label{sec:homeos}
\begin{lemma}\label{lem:homeo}
Let $\psi$ be a homeomorphism of $N$ that maps every arc $\gamma_i$ to itself and preserves its orientation, and suppose that the restriction of $\psi$ to $\partial N$ is isotopic to the identity relative to $\partial\Gamma$. Then $\psi$ is isotopic to the identity by homeomorphisms of the pair $(N,\Gamma)$.
\end{lemma}
\begin{proof}
After an isotopy of the pair we may assume that $\psi$ is the identity on $\partial N$ and near $\partial N$, that it preserves the tubes around $\Gamma$, and that on the tube around $\gamma_i$ it is the rotation by the angle $2\pi t_i\beta_i$, where $t_i\in\Z$ and where $\beta_i$ is a function of the coordinate along the tube that increases from $0$ to $1$ and is constant near the ends. Here rotations of the discs at the ends of the tube have been moved into the tube.

\emph{Step 1. The lift for the angles $2\pi/k_i$.} Let $k_1,\dots,k_n\ge7$ be integers. By Proposition~\ref{prop:orbifold} there is a metric $g\in\CC_{\theta'}(N,\Gamma)$ with the angles $\theta'_i=2\pi/k_i$. The space $X$ of Section~\ref{sec:coverings} is $\HH^3$ in this case, and $M=\HH^3/\Gamma_k$, where $\Gamma_k$ is a discrete group with a compact convex core. Let $\Omega$ be its domain of discontinuity. We regard $\psi$ as a homeomorphism of $M$ that is the identity outside a compact set. It has a lift $\tilde\psi$ to $\HH^3$, which is equivariant with respect to an automorphism of $\Gamma_k$. The maps $\tilde\psi$ and $\tilde\psi^{-1}$ are uniformly continuous, because outside the preimage of a compact set they are locally equal to elements of $\Gamma_k$. So $\tilde\psi$ is a quasi-isometry and extends to a quasiconformal homeomorphism of the sphere at infinity.

The complement of a compact set in $M$ on which $\psi$ is the identity contains neighbourhoods of the components of $\Omega/\Gamma_k$. So near each component of $\Omega$ the map $\tilde\psi$ is equal to an element of $\Gamma_k$, and we choose the lift such that it is the identity near one component $\Omega_0$. In particular the extension of $\tilde\psi$ is conformal on $\Omega$. The limit set of $\Gamma_k$ has measure zero by a theorem of Ahlfors~\cite{Ahl66}, applied to the torsion-free subgroup $\Pi$ of finite index in Lemma~\ref{lem:group}, which has the same limit set; it is geometrically finite, and $\Omega\ne\emptyset$. So the extension is a M\"obius transformation. It is the identity on $\Omega_0$, and hence it is the identity. It follows that $\tilde\psi$ is the identity near every component of $\Omega$, that is, on the preimage of a neighbourhood of the ends of $M$.

\emph{Step 2. The lift to the universal covering of $Y$.} Let $e$ be a path in $Y$ with endpoints in $\partial N$. We show that $\psi(e)$ is homotopic to $e$ in $Y$ relative to the endpoints. Let $w\in\pi_1(Y)$ be the class of the closed path that consists of $\psi(e)$ and of the inverse of $e$. By Step~1 $\psi(e)$ and $e$ have lifts to $\HH^3$, extended to the ends, with the same endpoints, for every choice of the numbers $k_i\ge7$. The group $\Gamma_k$ is the quotient of $\pi_1(Y)$ by the normal subgroup that is generated by the powers $\mu_i^{k_i}$ of the meridians $\mu_i$ of the arcs $\gamma_i$, and so the image of $w$ in $\Gamma_k$ is trivial. Suppose that $w\ne1$. The fundamental group of the compact $3$-manifold $Y$ is residually finite by a theorem of Hempel~\cite{Hem87} and the geometrization theorem~\cite{Per03}. So there is a homomorphism $q$ from $\pi_1(Y)$ to a finite group with $q(w)\ne1$. We choose $k_i\ge7$ as a multiple of the order of $q(\mu_i)$, for all $i$. Then $q$ factors through $\Gamma_k$, and $q(w)=1$, a contradiction.

So there is a lift of $\psi|_Y$ to the universal covering of $Y$ that is the identity on the whole preimage of $\partial N\cap Y$. We apply the same statement to an arc $e$ in $A_i$ that joins the two boundary curves of $A_i$. It shows that $\mu_i^{t_i}=1$ in $\pi_1(Y)$. Since $\mu_i$ has the order $k_i$ in $\Gamma_k$ for all $k_i\ge7$, it has infinite order in $\pi_1(Y)$, and $t_i=0$. So $\psi$ is the identity on $\partial Y$ and on the tubes, and the lift of $\psi|_Y$ is the identity on the whole preimage of $\partial Y$.

\emph{Step 3. Cutting.} By~\ref{T1} $Y$ is irreducible. A component of $\partial Y$ is formed by some of the surfaces $S_l$ without discs around the points of $\Gamma$ and by annuli $A_i$. Its Euler characteristic is the sum of the corresponding numbers $\chi(S_l)-n_l$, which are negative by~\ref{T4}. Suppose that $\partial Y$ is compressible, and let $\Delta$ be a compressing disc. The discs $\Delta$ and $\psi(\Delta)$ have the same boundary. Since $Y$ is irreducible, $\psi$ can be changed by an isotopy relative to $\partial Y$ such that it maps $\Delta$ to itself, by the usual argument with innermost circles, and then such that it is the identity on $\Delta$. The lift is the identity on the preimage of $\partial Y\cup\Delta$. We cut $Y$ along $\Delta$. The fundamental groups of the pieces inject in $\pi_1(Y)$, and the restriction of $\psi$ to the pieces has the same property as before. After finitely many steps every piece is a ball, on which $\psi$ is isotopic to the identity relative to the boundary, or it is a Haken manifold with non-empty incompressible boundary.

Let $Z$ be a piece of the second kind. Its boundary contains no sphere, since $Z$ is irreducible and not a ball. It contains no torus, because a torus in $Z$ parallel to it would be incompressible in $N\setminus\Gamma$, in contradiction to~\ref{T3}. So all components of $\partial Z$ have genus at least two. The map $\psi$ is the identity on $\partial Z$, and its lift is the identity on the preimage of $\partial Z$. The universal covering of $Z$ is contractible, and so $\psi|_Z$ is homotopic to the identity relative to $\partial Z$. A homeomorphism of $Z$ that is the identity on $\partial Z$ and homotopic to the identity relative to $\partial Z$ is isotopic to the identity relative to $\partial Z$. This goes back to Waldhausen~\cite{Wal68}; in this form, relative to the boundary, it is contained in a theorem of Hatcher~\cite{Hat76} and Ivanov, see~\cite[Thm.~6.6]{Sur26}. The theorem in~\cite{Sur26} is stated for diffeomorphisms. It holds for homeomorphisms, since the inclusions of the groups of diffeomorphisms of $Z$ and of $\partial Z$ in the groups of homeomorphisms are weak homotopy equivalences, see~\cite[Sec.~1.1]{Sur26} for $Z$, and the restriction maps to $\partial Z$ are fibrations over unions of components. By the five lemma, applied to the exact sequences of these fibrations, the inclusion for the subgroups of the maps that are the identity on $\partial Z$ is a weak homotopy equivalence, too. In particular $\psi|_Z$ is isotopic relative to $\partial Z$ to a diffeomorphism, and the theorem applies to it. So $\psi|_Z$ is isotopic to the identity by an isotopy that is constant on $\partial Z$. Therefore $\psi$ is isotopic to the identity by homeomorphisms of the pair $(N,\Gamma)$.
\end{proof}

A twist along a disc in $N\setminus\Gamma$ acts trivially on $\pi_1(N\setminus\Gamma)$, but its restriction to $\partial N$ is a Dehn twist about the boundary of the disc. By the lemma the restriction to the boundary is sufficient to distinguish isotopy classes of homeomorphisms of the pair $(N,\Gamma)$.

\subsection{Proof of Theorem~\ref{thm:compactness}}\label{sec:proofcompactness}
\emph{Step 1. Geometric convergence.} Let $y_j\in\Sigma_1\cap C(g_j)$. By Lemma~\ref{lem:tubes} the ball of radius $\eps_1$ around $y_j$ is isometric to a ball in a model space with a singular line, and it contains a smooth ball whose radius is bounded from below and whose centre has a bounded distance from $y_j$. We use these centres as base points. By~\cite[Cor.~3.22]{BLP05} a subsequence of the pointed cone-manifolds $(M,g_j)$ converges geometrically to a complete hyperbolic cone-manifold $(M_\infty,g_\infty)$ with a base point $y_\infty$. So there are numbers $R_j\to\infty$ and embeddings $\psi_j$ of the balls $B_{R_j}(y_\infty)$ in $(M,g_j)$ that preserve the singular loci and are bilipschitz with constants that tend to $1$. Since the curvature is constant, they can be chosen such that $\psi_j^*g_j$ converges to $g_\infty$ smoothly outside the singular locus and has the form~\eqref{eq:normalform} near the singular locus; see the proof of~\cite[Prop.~3.10]{TomU}. By Proposition~\ref{prop:diameter} there is a number $R$ with $C(g_j)\subset\psi_j(B_R(y_\infty))$ for all large $j$. After passing to a subsequence the sets $\psi_j^{-1}(C(g_j))$ converge in the Hausdorff topology to a compact set $C_\infty\subset M_\infty$. We show that $C_\infty$ is convex. Let $\sigma$ be a geodesic segment in $M_\infty$ with endpoints $p,q\in C_\infty$, and let $p_j\to p$ and $q_j\to q$ with $\psi_j(p_j),\psi_j(q_j)\in C(g_j)$. We divide $\sigma$ into finitely many segments of the same length $\eta$, such that the balls of radius $2\eta$ around the points of division are contained in balls that are smooth or have only one singular segment through the centre. Let $\tilde\sigma_j$ be a lift of $\psi_j(\sigma)$ to $X_j$, and let $\sigma_j$ be the broken geodesic in $X_j$ whose vertices are the corresponding points of $\tilde\sigma_j$. The maps $\psi_j$ lift to branched coverings of these small balls and are bilipschitz with constants that tend to $1$. So the distance of consecutive vertices of $\sigma_j$ tends to $\eta$, that of a vertex and the next but one tends to $2\eta$, and $\tilde\sigma_j$ and $\sigma_j$ have a distance that tends to zero. We pass to an ultralimit of the spaces $X_j$ with a vertex of $\sigma_j$ as base point, which is a complete $\mathrm{CAT}(-1)$ space. The number of vertices is fixed, and the limit of $\sigma_j$ is a broken geodesic in which any two consecutive segments form a geodesic. So it is a local geodesic, hence the unique geodesic between its endpoints. Therefore the distance of $\sigma_j$ from the geodesic of $X_j$ with the same endpoints tends to zero. These endpoints are close to points of $\Ct_j$ over $\psi_j(p_j)$ and $\psi_j(q_j)$, and $\Ct_j$ is convex. So the distance of the points of $\psi_j(\sigma)$ from $C(g_j)$ tends to zero, and $\sigma\subset C_\infty$.

Let $u=\sinh d(\cdot,C_\infty)$, let $R'\ge1$ and $K'=\{u\le R'\}$. We claim that $\psi_j(K')$ is convex for $g_j$ if $j$ is large, $j\ge j(R')$. By Lemma~\ref{lem:discs} $C(g_j)$ contains at each point of $\Sigma\cap\partial C(g_j)$ a totally geodesic disc of radius $\rho_0$ that is orthogonal to $\Sigma$ and lies in the boundary; in the flat case the core itself is such a disc near this point. So $C_\infty$ has the same property, and near the singular locus and outside $C_\infty$
\[
u=\cosh r\,\sinh|z-z_0|
\]
in the coordinates~\eqref{eq:fermi}, where $z_0$ is the coordinate of the disc. This function satisfies $\Hess u=u\,\psi_j^*g_j$ also for the metrics~\eqref{eq:normalform}. Away from the singular locus $\Hess u\ge ug_\infty$ in the sense of barriers, and the metrics converge smoothly. So $u$ is strictly convex for $\psi_j^*g_j$ on $\{\frac12\le u\le R'\}$ for large $j$, and the preimage of $\psi_j(K')$ in $X_j$ is locally convex. It is closed, and it is connected, because $\psi_j(K')$ is connected and contains $C(g_j)$, whose preimage is connected. So it is convex, and $\psi_j(K')$ is convex.

By~\eqref{eq:rays} the complements of $K'$ in $M_\infty$ and of $\psi_j(K')$ in $M$ are products in which the singular lines are vertical; for $M_\infty$ we use~\cite[Lemma~A.11]{MS09} again. So $\psi_j|_{K'}$ extends to a homeomorphism from $M_\infty$ to $M$ that maps the singular locus to $\Sigma$. We choose numbers $R_j'\to\infty$ with $j\ge j(R_j')$ for all large $j$, and let $\varphi_j\colon M_\infty\to M$ be such an extension for $R'=R_j'$. On every compact set $\varphi_j=\psi_j$ if $j$ is large. So $\varphi_j^*g_j\to g_\infty$ on compact sets in the sense of Section~\ref{sec:conventions}.

The homeomorphisms $\varphi_j\circ\varphi_{j'}^{-1}$ of the pair $(M,\Sigma)$ induce permutations of the finite set of the ends of $M$ and of the ends of the lines $\Sigma_i$. After passing to a subsequence they preserve the orientation, all ends of $M$ and all ends of the lines. We identify $M_\infty$ with $M$ by one of these homeomorphisms, $\varphi_{j_0}$. The angle of $g_\infty$ on $\Sigma_i$ is then the limit $\theta_i$ of the angles of $g_j$ on $\Sigma_i$, and $g_\infty\in\CC_\theta(N,\Gamma)$.

\emph{Step 2. Markings.} The maps $\chi_j=\varphi_j\circ\varphi_{j_0}^{-1}$ are homeomorphisms of the pair $(N,\Gamma)$, after an isotopy near the ends. By the choice of the subsequence they preserve the orientation, all components of $\partial N$ and all points of $\partial\Gamma$. In particular they do not reverse any arc.

Let $\eps>0$, and consider the set $C_\infty(\eps)$ for the metric $g_\infty$. For large $j$ the set $\varphi_j^{-1}(C(g_j))$ is contained in it. The nearest point retractions onto the sets $\varphi_j^{-1}(C(g_j))$ for the metrics $\varphi_j^*g_j$ define maps from $\partial C_\infty(\eps)$ to the boundary, or to the two-sided boundary, of these sets, which are compatible with the markings and have Lipschitz constants that tend to $1$ for $j\to\infty$. So for every essential simple closed curve $a$ in $\partial N\setminus\Gamma$ the lengths of the geodesics in the class of $a$ for $m(\varphi_j^*g_j)$ are bounded. By~\ref{F1} the Fenchel--Nielsen coordinates of these metrics are bounded. The coordinates of $m(g_j)$ are bounded by assumption. The class of $m(\varphi_j^*g_j)$ is obtained from that of $m(g_j)$ by the action of the restriction of $\chi_j$ to $\partial N$, up to the fixed map $\varphi_{j_0}$. Metrics with bounded coordinates and angles in $\Theta_0$ are uniformly bilipschitz to a fixed metric, by maps that are compatible with the markings. Since the pure mapping class group of $(\partial N,\partial\Gamma)$ acts properly discontinuously on the Teichm\"uller space of $\partial N$ with the marked points $\partial\Gamma$, the restrictions of the $\chi_j$ to $\partial N$ belong to finitely many isotopy classes relative to $\partial\Gamma$. For a subsequence they belong to one class, and by Lemma~\ref{lem:homeo} the $\chi_j$ of this subsequence are isotopic to a fixed homeomorphism $\chi$ of the pair $(N,\Gamma)$. So $g_j$ converges in $\cQ$ to the class of $(\chi^{-1})^*g_\infty$.\qed

\begin{lemma}\label{lem:hausdorff}
The space $\cQ$ is a Hausdorff space.
\end{lemma}
\begin{proof}
Let $g_j\to g$ and $g_j\to g'$ in $\cQ$. The classes $g_j$ have representatives $\mathbf m_j$ that converge to $g$ on compact sets and representatives $\mathbf m_j'$ that converge to $g'$. There are isometries $\psi_j\colon(M,\mathbf m_j)\to(M,\mathbf m_j')$ that are isotopic to the identity by isotopies of the pair. As in Step~1 of the proof of Theorem~\ref{thm:compactness} the sets $\{\sinh d(\cdot,C(g))\le\delta\}$ are convex for $\mathbf m_j$ if $j$ is large. So the convex cores for $\mathbf m_j$ and $\mathbf m_j'$ are contained in small neighbourhoods of $C(g)$ and $C(g')$, and they are mapped to each other by $\psi_j$. For a subsequence the $\psi_j$ converge uniformly on a neighbourhood of $C(g)$ to an isometry onto a neighbourhood of $C(g')$, which extends along the normal rays to an isometry $\psi\colon(M,g)\to(M,g')$ that preserves $\Sigma$, the ends, and the ends of the lines.

The isotopy from $\psi_j$ to the identity moves the points of a surface $S_l\times\{t\}$ in the end at $S_l$ by paths that stay in this end, if $t$ is large. So $\psi_j$ is homotopic to the identity on the regular part of this surface in the regular part of the end, and hence on all parallel surfaces, since $\psi_j$ preserves the end. On the boundary of a neighbourhood of $C(g)$, outside small tubes around $\Sigma$, the maps $\psi$ and $\psi_j$ are close to each other for large $j$ and therefore homotopic in the regular part of the end. So the homeomorphism of $\partial N$ that is induced by $\psi$ is homotopic to the identity on $\partial N\setminus\Gamma$, and it is isotopic to the identity relative to $\partial\Gamma$. By Lemma~\ref{lem:homeo} $\psi$ is isotopic to the identity by homeomorphisms of the pair, and $g=g'$ in $\cQ$.
\end{proof}
\space
\section{The space of metrics}\label{sec:deform}

\subsection{Surfaces of constant curvature}\label{sec:ksurfaces}
In this section $(N,\Gamma)$ satisfies~\ref{T4}. Let $g\in\cQ$ and $\kappa\in(-1,0)$. Then~\ref{T1} to~\ref{T3} hold by Proposition~\ref{prop:necessary}. The components of $M\setminus C(g)$ are hyperbolic ends with particles in the sense of Chen and Schlenker~\cite[Def.~2.7]{CS19}. If $C(g)$ is flat, the completion of such a component is taken for its path metric. Its boundary is then the corresponding component of $\mathcal DC(g)$. We suppose first that $C(g)$ is not a flat surface with non-empty boundary. By~\cite[Thm.~1.3 and Prop.~5.8]{CS19}, whose only condition is
\[
\sum(2\pi-\theta_i)>2\pi\chi(S_l)
\]
for the sum over the cone points of $S_l$, each of these ends contains exactly one closed surface of constant curvature $\kappa$ that is orthogonal to the singular lines and has a non-negative shape operator with respect to the normal vector that points to infinity. For a component without cone points this is a theorem of Labourie~\cite{Lab91}. Let $K_\kappa(g)$ be the compact domain that is bounded by these surfaces. We use the following facts, which are proved in~\cite[Lemmas~5.1 and~5.2]{TomU} for $S\times\R$. For~\ref{K1} see Section~\ref{sec:facts}. In~\ref{K2} the convexity follows from the local convexity as in Section~\ref{sec:coverings}, and the last statement is proved by considering a point of $\partial K_\kappa(g)$ with maximal distance from $C(g)$, separately for each end.
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item\label{K1} Near $\Sigma$ the shape operator of $\partial K_\kappa(g)$ is $B=\sqrt{1+\kappa}\,\id+\Ow(r^{\alpha'})$ with some $\alpha'\in(0,\alpha]$. Since the boundary metric has constant curvature and so belongs to $\Met(S_l)$ for the given exponent $\alpha$, this holds also for $\alpha'=\alpha$, by~\cite[Lemma~3.3 and the paragraph after it]{TomW}. So $K_\kappa(g)$ is a strictly convex regular domain.
\item\label{K2} The domain $K_\kappa(g)$ is convex, contains $C(g)$ and is contained in its closed neighbourhood of radius $\artanh\sqrt{1+\kappa}$.
\end{enumerate}
\emph{Flat cores with boundary.} Suppose now that $C(g)$ is a flat surface $F$ with $\partial F\ne\emptyset$. Then the metric boundary of the end is bent by the angle $\pi$ along the image of $\partial F$. For this case we give a direct argument. We show that there is exactly one strictly convex regular domain $K_\kappa(g)$ in $(M,g)$ whose boundary has the constant curvature $\kappa$, and that~\ref{K2} holds for it.

\emph{Uniqueness.} The argument is that of~\cite[Prop.~5.8]{CS19}. Let $K$ and $K'$ be two such domains, and suppose that $K'\not\subset K$. Let $q\in\partial K'$ be a point of $K'$ with maximal distance $t>0$ from $K$, and let $p\in\partial K$ be the nearest point to $q$. Then $K'\subset K(t)$, and $q\in\partial K(t)$. Let $\tau=\tanh t$. If $q\notin\Sigma$, then $p\notin\Sigma$. Let $\lambda_1,\lambda_2>0$ be the principal curvatures of $\partial K$ at $p$. Then $\lambda_1\lambda_2=1+\kappa<1$, the principal curvatures of $\partial K(t)$ at $q$ are $(\lambda_i+\tau)/(1+\lambda_i\tau)$, and the difference of their product and $1$ is
\[
\frac{(\lambda_1\lambda_2-1)(1-\tau^2)}{(1+\lambda_1\tau)(1+\lambda_2\tau)}>\lambda_1\lambda_2-1=\kappa .
\]
Since $K'$ is contained in $K(t)$ and touches $\partial K(t)$ at $q$, the determinant of the shape operator of $\partial K'$ at $q$ is at least this product. So it is larger than $1+\kappa$, a contradiction. If $q\in\Sigma$, then $p$ and $q$ lie on the same line. Let $s=\sqrt{1+\kappa}<1$. In the coordinates~\eqref{eq:fermi} with the origin $q$ the surface $\partial K'$ is the graph of $-\frac s2r^2+\Ow(r^{2+\alpha})$, and $\partial K(t)$ is that of $-\frac{s'}2r^2+\Ow(r^{2+\alpha})$ with $s'=(s+\tau)/(1+s\tau)>s$. This contradicts $K'\subset K(t)$. So $K'\subset K$, and in the same way $K\subset K'$.

\emph{Approximation.} We show that $g$ is a limit of metrics in $\CC_\theta(N,\Gamma)$ whose core is not flat. Since $\partial F\ne\emptyset$, the surface $\mathcal DF\cong\partial N$ is connected, and $\iota$ exchanges the two points over $F\cap\Sigma_i$. So $\partial N$ is not a sphere with three points of $\Gamma$, and $D>0$. A metric in $\CC_\theta(N,\Gamma)$ with a flat core $F'$ is determined by the hyperbolic metric of $\mathcal DF'$, which is invariant under the involution $\iota'$, and by the identification of the manifold that is formed by the normal rays of $F'$ with $(M,\Sigma)$ up to isotopy. There are only countably many possibilities for the pair of the surface and the involution up to homeomorphism and for the identification. Indeed, by Lemma~\ref{lem:homeo} an identification is determined up to isotopy by its restriction to the boundary up to isotopy, and the mapping class group of $(\partial N,\partial\Gamma)$ is countable. The involution reverses the orientation. So for each possibility the classes of the invariant metrics form the fixed point set of an anti-holomorphic involution of a Teichm\"uller space of real dimension $D$, which is a submanifold of dimension $\frac D2$, and the metric in $\CC_\theta(N,\Gamma)$ depends smoothly on them. Hence the metrics with flat cores form a set of measure zero in the manifold $\CC_\theta(N,\Gamma)$ of dimension $D$.

\emph{Existence.} Let $g_j\to g$ in $\CC_\theta(N,\Gamma)$ be metrics whose cores are not flat, with representatives that converge on compact sets, and let $K_j=K_\kappa(g_j)$. Let $t_0=\artanh\sqrt{1+\kappa}$, and let $W$ be the closed neighbourhood of $C(g)$ of radius $t_0+2$ for $g$. As in Step~1 of the proof of Theorem~\ref{thm:compactness} the closed neighbourhoods of $C(g)$ are convex for $g_j$ if $j$ is large. So $C(g_j)$ is contained in a small neighbourhood of $C(g)$, and $K_j\subset W$ by~\ref{K2}. The nearest point retraction for $g_j$ from $\partial W$ to $\partial K_j$ does not increase lengths and is compatible with the markings. By~\ref{F1} the classes $\I_\kappa(g_j)$ stay in a compact subset of $\T_\theta(\partial N)$, and we may assume that they converge. We apply Theorem~\ref{thm:metriccompact} to a smooth family of metrics $|\kappa|^{-1}h_\tau$, where the hyperbolic metrics $h_\tau$ represent the classes $\tau$ near the limit. Its proof uses Theorem~\ref{thm:compactness}, Lemmas~\ref{lem:corelimit}(a) and~\ref{lem:disjoint}, the definitions in Sections~\ref{sec:onecomponent} and~\ref{sec:solutions} and the estimates in~\ref{F4}, but not the domains $K_\kappa(g)$. So a subsequence of $K_j$ converges to a strictly convex regular domain in $(M,g)$ whose boundary has the constant curvature $\kappa$. This is $K_\kappa(g)$. The statements in~\ref{K2} hold for $K_j$ and are preserved in the limit.

In all cases let $\I_\kappa(g)\in\T_\theta(\partial N)$ be the class of the metric $|\kappa|\,\I$, where $\I$ is the induced metric of $\partial K_\kappa(g)$, with the marking of Section~\ref{sec:ends}.

\begin{lemma}\label{lem:continuity}
The map $(g,\kappa)\mapsto\I_\kappa(g)\in\R^D$ is continuous on $\cQ\times(-1,0)$. For fixed $\kappa$ and $\theta$ it is smooth on $\CC_\theta(N,\Gamma)$, and near a given metric the surfaces $\partial K_\kappa(g)$ depend smoothly on $g$ and $\kappa$.
\end{lemma}
For fixed angles this is~\cite[Lemma~5.3]{TomU}. If the angles vary, the metric is not constant near $\Sigma$, and we explain how the proof has to be changed.
\begin{proof}
Let $g_0\in\cQ$ with the angles $\theta_i$, and let $\mathbf m_g$ be representatives of the metrics $g$ close to $g_0$ that depend smoothly on $g$ and are of the form~\eqref{eq:normalform} near $\Sigma$, with $\lambda_i=\theta_i'/\theta_i$ if $\theta_i'$ are the angles of $g$. Let $V$ be a smooth vector field near $\partial K_\kappa(g_0)$ that is transversal to this surface and equal to $\partial_z$ near $\Sigma$, where $z$ increases towards the exterior of $K_\kappa(g_0)$. For a small function $v$ on $\partial K_\kappa(g_0)$ let $S_v$ be the surface of the points that are reached from $p\in\partial K_\kappa(g_0)$ by the flow of $V$ after the time $v(p)$. We use the Banach spaces in~\cite[proof of Lemma~5.3]{TomU}. For $q\in\{0,2\}$ the space $\mathcal E^q$ consists of the functions on $\partial K_\kappa(g_0)$ that are of class $C^{q,\delta}$ outside $\Sigma$ and that near each point of $\Sigma$ are the sum of a constant if $q=0$, of a linear combination of $1$ and $r^2$ if $q=2$, and of a function that is of the order $r^{q+\alpha}$ in the weighted space $C^{q,\delta}$, that is, the derivatives of order $i\le q$ are at most $Cr^{q+\alpha-i}$, with the corresponding H\"older condition on balls of radius $r/2$.

Let $\mathsf K(v,g)$ be the determinant of the shape operator of $S_v$ for the metric $\mathbf m_g$. Near $\Sigma$ the surface $S_v$ is a graph $z=w(r,\phi)$ with $w=w_0+w_2r^2+w'$, where $w'$ is of the order $r^{2+\alpha}$ in this sense. In the coordinate $\phi'=\lambda_i\phi$ the metric $\mathbf m_g$ is the metric~\eqref{eq:fermi} with the angle $\theta_i'$. The space of the functions $w'$ is mapped to itself by this change of the coordinate, since only the derivatives with respect to $\phi$ are multiplied by powers of $\lambda_i$. The shape operator of the graph of the rotationally symmetric function $w_0+w_2r^2$ is $-2w_2\id+O(r^2)$ for all $\lambda_i$ and $w_0$. The shape operator of $S_v$ is a smooth function of $r$, $\lambda_i$ and of $w$ and its first two derivatives, and its difference to $-2w_2\id$ is of the order $r^\alpha$. So $\mathsf K$ is a smooth map from a neighbourhood of $(0,g_0)$ in $\mathcal E^2\times\cQ$ to $\mathcal E^0$. A normal variation of the surface $\partial K_\kappa(g_0)$ by a function $\mathsf v$ changes the determinant of the shape operator by $\mathsf J\mathsf v$, where $\mathsf J\colon\mathcal E^2\to\mathcal E^0$ is the operator
\[
\mathsf J\mathsf v=-\dvg\bigl((H\id-B)\nabla\mathsf v\bigr)+|\kappa|H\mathsf v,
\]
and it is an isomorphism by~\cite[proof of Lemma~5.3]{TomU}, since $H\id-B$ and $|\kappa|H$ are positive. Since $\det B$ is constant on $\partial K_\kappa(g_0)$, a tangential variation does not contribute, and the derivative of $\mathsf K$ with respect to $v$ at $(0,g_0)$ is $v\mapsto\mathsf J(\langle V,\nn\rangle v)$, where $\nn$ is the unit normal vector. Near $\Sigma$ the function $\langle V,\nn\rangle$ is of the form $1+cr^2+\Ow(r^{2+\alpha})$, and it is positive. So the multiplication by it is an isomorphism of $\mathcal E^2$. By the implicit function theorem there is a unique small solution $v=v_{g,\kappa'}$ of $\mathsf K(v,g)=1+\kappa'$ for $(g,\kappa')$ close to $(g_0,\kappa)$, and it depends smoothly on $(g,\kappa')$. The surface $S_v$ is orthogonal to $\Sigma$ and has a positive shape operator. It lies outside $C(g)$ for $g$ close to $g_0$, because $C(g_0)$ is contained in the interior of $K_\kappa(g_0)$ and $C(g)$ is contained in a small neighbourhood of $C(g_0)$, as we have seen in the proof of Lemma~\ref{lem:hausdorff}. By the uniqueness in Section~\ref{sec:ksurfaces} its components are the surfaces of constant curvature $\kappa'$. The lengths of closed curves for $\I_\kappa(g)$ and hence the Fenchel--Nielsen coordinates depend continuously on $(g,\kappa)$ and smoothly on $g$ for fixed angles.
\end{proof}

\subsection{Infinitesimal rigidity}\label{sec:rigidity}
We use the identity of~\cite[Prop.~4.5]{TomU}, which extends an integration by parts of Dular and Schlenker~\cite{DS26} to manifolds with particles. Let $K\subset M$ be a regular domain, $v\in T_g\CC_\theta(N,\Gamma)$, and let $\dot{\mathbf m}(v)$ be the derivative of the representatives $\mathbf m_{g'}$ in the direction $v$, which vanishes near $\Sigma$. Let $Z$ be a vector field along $\partial K\setminus\Sigma$ that near each point of $\Sigma\cap\partial K$ has the form
\begin{equation}\label{eq:Zform}
Z=\mathsf u\nn+\mathsf X,\qquad\mathsf X=\mathsf cy+\Ow(r^{1+\alpha}),\qquad\mathsf u=\mathsf u_0+\mathsf u_2r^2+\Ow(r^{2+\alpha}),
\end{equation}
where $\mathsf X$ is tangential, $y$ is the position vector on the cone, and $\mathsf c\in\C$, $\mathsf u_0,\mathsf u_2\in\R$ are constants. If the deformation of $K$ that is defined by $v$ and $Z$ preserves the induced metric $\I$ of $\partial K$ to first order, then there is a vector field $V$ on $K\setminus\Sigma$ that is bounded together with $\nabla V$ and satisfies $V-Z=\mathsf f\nn$ on $\partial K$, such that $\dot g=\dot{\mathbf m}(v)+\mathcal L_Vg$ satisfies
\begin{equation}\label{eq:identity}
\int_K\bigl(|d^\nabla\dot g|^2+|\dot g|^2\bigr)dv+\int_{\partial K}\bigl(4H\mathsf f^2+\langle Pw,w\rangle\bigr)da=0
\end{equation}
with $P=H\id-B$ and $w=(\dot g(\nn))^\top-2\nabla\mathsf f$. In~\cite{TomU} the domain is homeomorphic to $S\times[-1,1]$. The proof consists of the solution of a boundary value problem on the compact set $K$, of estimates near $\Sigma$, and of integrations by parts over $K$ and $\partial K$. It uses the compactness of $K$ and the regularity of $\partial K$, but not the topology of $K$ and not the number of the components of $\partial K$.

\begin{lemma}\label{lem:rigid}
If $B\ge0$ and the deformation defined by $v$ and $Z$ preserves $\I$ to first order, then $v=0$. If in addition $H>0$, then $Z=0$.
\end{lemma}
\begin{proof}
All terms in~\eqref{eq:identity} are non-negative. So $\dot g=0$, and $\dot{\mathbf m}(v)=-\mathcal L_Vg$ on $K\setminus\Sigma$. Since $\pi_1(K\setminus\Sigma)=\pi_1(M_r)$, the variation of the holonomy of $\pi_1(M_r)$ is trivial, and $v=0$ by~\cite[Thm.~1.5]{MS09}. Then we may take the constant path of metrics with $\dot{\mathbf m}(v)=0$, and $V$ is a Killing field on $K\setminus\Sigma$. It is invariant under the holonomy, which is irreducible~\cite[Prop.~6.4]{MS09}, and so $V=0$. If $H>0$, then also $\mathsf f=0$ by~\eqref{eq:identity}, and $Z=V-\mathsf f\nn=0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:deformation}}\label{sec:proofdeformation}
\begin{theorem}\label{thm:kappa}
Let $(N,\Gamma)$ satisfy~\ref{T1} to~\ref{T4}. For every $\kappa\in(-1,0)$ the map
\[
\Phi_\kappa\colon\cQ\to\R^D\times\Theta(N,\Gamma),\qquad g\mapsto(\I_\kappa(g),\theta(g)),
\]
where $\theta(g)$ are the cone angles of $g$, is a homeomorphism. For fixed $\theta$ its restriction $\I_\kappa\colon\CC_\theta(N,\Gamma)\to\T_\theta(\partial N)$ is a smooth diffeomorphism.
\end{theorem}
\begin{proof}
\emph{Local homeomorphism.} Let $\theta$ be fixed and let $v\in T_g\CC_\theta(N,\Gamma)$ with $d\I_\kappa(v)=0$. Let $g_t$ be a path with the velocity $v$. The metrics $\I_\kappa(g_t)$ are represented by a path of hyperbolic metrics on $\partial N$ that has the derivative zero at $t=0$ and is constant near the cone points. The isometries from these metrics, multiplied by $|\kappa|^{-1}$, to $\partial K_\kappa(g_t)$ that are compatible with the markings define a deformation of the domain $K_\kappa(g)$ with a vector field $Z$ along the boundary that preserves $\I$ to first order. It has the form~\eqref{eq:Zform} by the proof of~\cite[Lemma~5.5]{TomU}, which consists of Lemma~\ref{lem:continuity} and of the computation of the velocity of the isometries near a cone point. So $v=0$ by Lemma~\ref{lem:rigid}. Since both spaces have the dimension $D$, $\I_\kappa$ is a local diffeomorphism on $\CC_\theta(N,\Gamma)$.

We show that $\Phi_\kappa$ is a local homeomorphism; for other maps this argument is used in~\cite[Prop.~10.3]{TomU}. Let $g_0\in\CC_{\theta_0}(N,\Gamma)$. Near $g_0$ the space $\cQ$ is homeomorphic to an open subset of $\R^D\times\R^n$, where the second component is the angle. We choose a closed ball $\mathcal B\subset\R^D$ around the point that corresponds to $g_0$ and a connected neighbourhood $\Theta_1$ of $\theta_0$ such that $\mathcal B\times\Theta_1$ belongs to this set and $\Phi_\kappa$ is injective on $\mathcal B\times\{\theta_0\}$. Let $\Phi^\theta$ be the first component of $\Phi_\kappa$ on $\mathcal B\times\{\theta\}$. By the continuity of $\Phi_\kappa$ there is a connected neighbourhood $\mathcal U_0$ of $\Phi^{\theta_0}(g_0)$ in $\R^D$ such that, after $\Theta_1$ has been decreased, $\Phi^\theta(\partial\mathcal B)\cap\mathcal U_0=\emptyset$ for $\theta\in\Theta_1$. The degree of $\Phi^\theta$ on $\mathcal B$ over the points of $\mathcal U_0$ does not depend on $\theta$ and is $1$ or $-1$ for $\theta=\theta_0$. Since $\Phi^\theta$ is a local homeomorphism and $\mathcal B$ is connected, every point of $\mathcal U_0$ has exactly one preimage in the interior of $\mathcal B$. So $\Phi_\kappa$ is bijective from an open neighbourhood of $g_0$ to $\mathcal U_0\times\Theta_1$, and it is a homeomorphism there by invariance of domain. If $D=0$, there is nothing to prove.

\emph{Properness.} Let $g_j\in\cQ$ be such that $\Phi_\kappa(g_j)$ stays in a compact set. The nearest point retraction from $\partial K_\kappa(g_j)$ to the boundary of $C(g_j)$, or to its two-sided boundary, does not increase lengths and is compatible with the markings. So for all essential simple closed curves in $\partial N\setminus\Gamma$ the lengths for $m(g_j)$ are at most $|\kappa|^{-1/2}$ times the lengths for $\I_\kappa(g_j)$, and the Fenchel--Nielsen coordinates of $m(g_j)$ are bounded by~\ref{F1}. By Theorem~\ref{thm:compactness} a subsequence of $(g_j)$ converges in $\cQ$. Every component of $\cQ$ is a connected Hausdorff manifold with a local homeomorphism to $\R^{D+n}$, and so its topology has a countable base. The preimage of a compact set meets only finitely many components, because a sequence of points in different components has no convergent subsequence. So the preimages of compact sets are compact.

\emph{Covering.} A proper local homeomorphism between Hausdorff manifolds is a covering with finite fibres over every component of the target that it meets. The set $\R^D\times\Theta(N,\Gamma)$ is convex. So $\Phi_\kappa$ is a covering of a simply connected space, and all fibres have the same number of elements. By Proposition~\ref{prop:orbifold} $\cQ$ is not empty: it contains metrics with the angles $\theta_i=2\pi/k_i$ for all large integers $k_i$, and these angles belong to $\Theta(N,\Gamma)$. It remains to show that a fibre over a point with these angles has only one element.

\emph{Uniqueness for the angles $2\pi/k_i$.} Let $\theta_i=2\pi/k_i$, and let $g,g'\in\CC_\theta(N,\Gamma)$ with $\I_\kappa(g)=\I_\kappa(g')$. Let $\Nb\to N$ be the covering of Lemma~\ref{lem:group} for the numbers $k_i$, and let $G$ be its covering group. The metrics $g$ and $g'$ lift to hyperbolic metrics without singularities on the interior of $\Nb$, and the domains $K_\kappa(g)$ and $K_\kappa(g')$ lift to compact domains $\bar K$ and $\bar K'$. By~\ref{K1} their boundaries are of class $C^{2,\alpha}$ at the points over $\Sigma$, and since $\det B=1+\kappa$ is a positive constant, they are smooth by the regularity theory of elliptic equations and strictly convex. The boundary metrics of $\bar K$ and $\bar K'$ are equal up to isotopy, and their curvature is $\kappa>-1$. By a theorem of Schlenker~\cite[Thm.~0.1]{Sch06} a smooth metric of curvature larger than $-1$ on the boundary of a compact manifold that admits a convex co-compact hyperbolic metric is induced by a hyperbolic metric with strictly convex boundary that is unique up to isotopy. So there is an isometry $e\colon\bar K\to\bar K'$ that is isotopic to the identity of $\Nb$.

Let $e_0\colon\partial K_\kappa(g)\to\partial K_\kappa(g')$ be the isometry that is compatible with the markings, and let $\bar e_0$ be the lift to the coverings of the boundaries that is isotopic to the identity. It commutes with $G$. The components of $\partial\Nb$ have genus at least two, since their Euler characteristics are multiples of the orbifold Euler characteristics $\chi(S_l)-\sum(1-1/k_i)$, which are negative. So an isometry of $\partial\bar K$ that is isotopic to the identity is the identity, and $e|_{\partial\bar K}=\bar e_0$. An isometry of $\bar K$ is determined by its restriction to the boundary. Therefore $e$ commutes with $G$ and induces an isometry $K_\kappa(g)\to K_\kappa(g')$, which extends along the normal rays to an isometry $\psi\colon(M,g)\to(M,g')$ that preserves $\Sigma$. The homeomorphism of $\partial N$ that is induced by $\psi$ is that of $e_0$, and it is isotopic to the identity relative to $\partial\Gamma$. In particular $\psi$ preserves every line and its orientation. By Lemma~\ref{lem:homeo} $\psi$ is isotopic to the identity by homeomorphisms of the pair, and $g=g'$.

So $\Phi_\kappa$ is a bijective covering, hence a homeomorphism, and for fixed $\theta$ the map $\I_\kappa$ is a bijective local diffeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deformation}]
If $\CC_\theta(N,\Gamma)$ is not empty, then~\ref{T1}, \ref{T2}, \ref{T3} and~\eqref{eq:turnover} hold by Propositions~\ref{prop:necessary} and~\ref{prop:turnover}. The converse and the last statement follow from Theorem~\ref{thm:kappa}, because $\CC_\theta(N,\Gamma)$ is the preimage of $\R^D\times\{\theta\}$.
\end{proof}
\space
\section{The metric on the boundary of the convex core}\label{sec:core}

In this section $(N,\Gamma)$ satisfies~\ref{T1} to~\ref{T4}.

\subsection{Continuity}\label{sec:corecontinuity}
\begin{lemma}\label{lem:corelimit}
Let $g_j\to g$ in $\cQ$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $C(g_j)\to C(g)$ in the Hausdorff topology, for representatives that converge on compact sets.
\item Let $K_j$ be compact convex sets in $(M,g_j)$ that are orthogonal to $\Sigma$ and contain $C(g_j)$, with $K_j\to C(g)$, whose boundary metrics, or metrics of the two-sided boundary, are of the form $|\kappa_j|^{-1}h_j$ with $\kappa_j\in[-1,0)$, $\kappa_j\to-1$ and hyperbolic metrics $h_j$. Then the classes of $h_j$ converge to $m(g)$ in $\R^D$.
\end{enumerate}
In particular $m\colon\cQ\to\R^D$ is continuous, and $\I_\kappa\to m$ for $\kappa\to-1$, uniformly on compact subsets of $\cQ$.
\end{lemma}
For $S\times\R$ this is contained in~\cite[Lemma~3.3, Prop.~3.4 and Lemma~5.7]{TomU}.
\begin{proof}
(a) Let $u=\sinh d(\cdot,C(g))$. As in Step~1 of the proof of Theorem~\ref{thm:compactness} the set $\{u\le\delta\}$ is convex for $g_j$ if $j$ is large, for every $\delta\in(0,1)$. So $C(g_j)\subset\{u\le\delta\}$. If $C'$ is the limit of a subsequence of $C(g_j)$, then $C'\subset C(g)$, and $C'$ is convex, because geodesic segments of $g$ with endpoints in $C'$ are limits of geodesic segments of $g_j$ with endpoints in $C(g_j)$, as in the same proof. So $C'=C(g)$.

(b) For $\eps>0$ let $C_\eps$ be the closed $\eps$-neighbourhood of $C(g)$ for $g$. For large $j$ it contains $K_j$, and the nearest point retraction for $g_j$ defines maps $f_{j,\eps}$ from $\partial C_\eps$ to the boundary of $K_j$, or to its two-sided boundary, with the metric $h_j$. They are compatible with the markings, map the points of $\Sigma$ to cone points, and their Lipschitz constants tend to $1$ for $j\to\infty$ and fixed $\eps$. So the lengths of the geodesics in the classes of essential simple closed curves are bounded for $h_j$, and the Fenchel--Nielsen coordinates of $h_j$ are bounded. Consider a subsequence for which $h_j$ converges to a hyperbolic metric $h$ on $\partial N$, uniformly in the bilipschitz sense for suitable representatives.

Let $\mathcal D$ be the surface $\partial C(g)$, or $\mathcal DC(g)$ if $C(g)$ is flat, and let $r_\eps\colon\partial C_\eps\to\mathcal D$ be the retraction for $g$. It does not increase lengths. Conversely, if $C(g)$ has interior points, a shortest path on $\mathcal D$ that is transversal to the bending lamination is the image of a path in $\partial C_\eps$ whose length exceeds that of the path by at most $C\eps$ times the sum of its length and of its transverse measure, and shortest paths have bounded length and transverse measure. If $C(g)$ is flat, then we use a shortest path that crosses the image of $\partial C(g)$ at most once, which exists by Lemma~\ref{lem:folding}. On $\hat F$ the normal map to $\partial C_\eps$ multiplies lengths by $\cosh\eps$, and at the crossing point we add an arc of length at most $C\eps$. The fibres of $r_\eps$ are points, arcs or half-circles of length at most $C\eps$. So $r_\eps$ changes the distances for the path metrics at most by $C\eps$.

We choose $\eps_j\to0$ so slowly that the maps $f_j=f_{j,\eps_j}$ are defined and have Lipschitz constants that tend to $1$. By the theorem of Arzel\`a and Ascoli, applied to the compositions of $f_j$ with right inverses of $r_{\eps_j}$, there are a subsequence and a map $f\colon\mathcal D\to(\partial N,h)$ that does not increase distances such that the distance of $f_j$ and $f\circ r_{\eps_j}$ tends to zero uniformly. The map $f$ maps each component to the corresponding component and the points of $\Sigma$ to the corresponding cone points. For large $j$ the maps $f_j$ and $f\circ r_{\eps_j}$ are homotopic. Since $f_j$ and $r_{\eps_j}$ have degree one on each component, so does $f$. By the formula of Gauss and Bonnet the two hyperbolic metrics have the same area on each component. So by~\ref{F2} $f$ is an isometry on each component. Outside small discs around the cone points $f$ has a positive distance from the cone points, and there $f_j$ and $f\circ r_{\eps_j}$ are joined by short segments that do not meet cone points. As $f_j$ and $r_{\eps_j}$ are compatible with the markings, $f$ is compatible with the markings, and $h$ represents $m(g)$. Since this holds for every subsequence, (b) is proved.

The continuity of $m$ is~(b) for $K_j=C(g_j)$ and $\kappa_j=-1$. For the last statement let $g_j\to g$ and $\kappa_j\to-1$. By~\ref{K2} and~(a) the domains $K_{\kappa_j}(g_j)$ converge to $C(g)$, and we apply~(b).
\end{proof}

\subsection{The second variation of the dual volume}\label{sec:dualvolume}
The dual volume of a regular domain $K$ is $V^*(K)=\mathrm{Vol}(K)-\frac12\int_{\partial K}H\,da$. For $\kappa\in(-1,0)$ and fixed $\theta$ let $J_\kappa\colon\T_\theta(\partial N)\to\CC_\theta(N,\Gamma)$ be the inverse of $\I_\kappa$, which is smooth by Theorem~\ref{thm:kappa}, and let $V_\kappa^*(h)=V^*(K_\kappa(J_\kappa(h)))$. A line in $\T_\theta(\partial N)$ is an affine path in the Fenchel--Nielsen coordinates. We fix Riemannian metrics on $\CC_\theta(N,\Gamma)$ and on $\T_\theta(\partial N)$, the second one Euclidean in the coordinates.

\begin{lemma}\label{lem:secondvariation}
Let $\mathcal K$ be a compact subset of $\CC_\theta(N,\Gamma)$ that contains no metric with a flat core. There are constants $a_1,a_2,a_3>0$ such that for all $g\in\mathcal K$, $\kappa\in(-1,-\frac12]$ and every line $\varsigma$ in $\T_\theta(\partial N)$ with $\varsigma(0)=\I_\kappa(g)$ and $\dot\varsigma(0)=q$
\[
\bigl|(V_\kappa^*\circ\varsigma)'(0)\bigr|\le a_3|q|,\qquad(V_\kappa^*\circ\varsigma)''(0)\ge a_1|dJ_\kappa(q)|^2-a_2|q|^2 .
\]
\end{lemma}
\begin{proof}
For $S\times\R$ this is~\cite[Lemma~6.2]{TomU}. We list the ingredients and say how they are obtained here.

\emph{The path of metrics.} Let $\varsigma$ be a line. By~\ref{F3}, applied to each component of $\partial N$, there are hyperbolic metrics $h_t$ on $\partial N$ in the classes $\varsigma(t)$ with $\partial_th_t=h_t(\sigma_t\cdot,\cdot)$ and with $\sigma_t$ and $\dot\sigma_t$ as in~\ref{F3}. For $\varsigma(0)$ in a compact set the bounds are $|\sigma_0|\le C|q|$ and $|\dot\sigma_0|\le C|q|^2$. The domains $K_\kappa(J_\kappa(\varsigma(t)))$ with the boundary metrics $|\kappa|^{-1}h_t$ form a family to which the variation formulas~\cite[Prop.~4.7]{TomU} apply; as in the proof of Theorem~\ref{thm:kappa} the condition on the vector fields along the boundary is satisfied by the proof of~\cite[Lemma~5.5]{TomU}, and the formulas are obtained by integration over the compact domain and its boundary. They are
\begin{align*}
(V_\kappa^*\circ\varsigma)'(0)&=\frac14\int_{\partial K}\tr(\sigma_0B)\,da,\\
8(V_\kappa^*\circ\varsigma)''(0)&\ge\int_K|\dot g|^2dv-\frac12\int_{\partial K}H|\sigma_0|^2da+2\int_{\partial K}\tr(\dot\sigma_0B)\,da
\end{align*}
with $K=K_\kappa(g)$ and a tensor $\dot g=\dot{\mathbf m}(v)+\mathcal L_Vg$ on $K$, where $v=dJ_\kappa(q)$ and $V$ is a vector field that is bounded with its first derivatives.

\emph{Compactness of the classes.} The set of all $\I_\kappa(g)$ with $g\in\mathcal K$ and $\kappa\in(-1,-\frac12]$ is contained in a compact set: near $\kappa=-1$ this follows from Lemma~\ref{lem:corelimit} and on $[-1+\eps,-\frac12]$ from Lemma~\ref{lem:continuity}.

\emph{The mean curvature.} Since $0\le B\le H$, it remains to bound $\int_{\partial K}H\,da$ and to estimate the integral of $|\dot g|^2$ from below. For the closed neighbourhoods $K(t)$ we have
\[
\area(\partial K(1))=\int_{\partial K}\det(\cosh1\,\id+\sinh1\,B)\,da\ge\sinh1\cosh1\int_{\partial K}H\,da .
\]
By~\ref{K2} $K(1)$ is contained in the neighbourhood of $C(g)$ of radius $2$, since $\artanh\sqrt{1/2}<1$. The nearest point retraction shows that the area of $\partial K(1)$ is at most the area of the boundary of this neighbourhood. For $g\in\mathcal K$ the latter is bounded, because $C(g)$ depends continuously on $g$ and the area of the boundary of a convex set is monotone.

\emph{The lower bound.} We claim that there is $c_0>0$ with $\int_K|\dot g|^2dv\ge c_0|v|^2$ for all $g\in\mathcal K$, $\kappa\in(-1,-\frac12]$ and $v\in T_g\CC_\theta(N,\Gamma)$ and all tensors of the form above. It is sufficient to prove this near a given $g_0\in\mathcal K$. The interior of $C(g_0)$ is not empty. By~\eqref{eq:rays} and the convexity the inclusion of $\operatorname{int}C(g_0)\setminus\Sigma$ in $M_r$ is a homotopy equivalence. So there is a compact connected domain $\Omega$ with smooth boundary in $\operatorname{int}C(g_0)\setminus\Sigma$ such that $\pi_1(\Omega)\to\pi_1(M_r)$ is onto. By Lemma~\ref{lem:corelimit} and by convexity $\Omega\subset C(g)\subset K_\kappa(g)$ for $g$ close to $g_0$. Suppose that the integrals over $\Omega$ are not bounded from below in this way. Then there are $g_j\to g_0$, $v_j\to v$ with $|v_j|=|v|=1$ and vector fields $V_j$ with $\dot{\mathbf m}(v_j)+\mathcal L_{V_j}g_j\to0$ in $L^2(\Omega)$. By Korn's inequality
\[
\int_\Omega|\nabla V|^2\le C\int_\Omega\bigl(|\mathcal L_Vg_0|^2+|V|^2\bigr)
\]
the norms of the $V_j$ in $H^1(\Omega)$ are bounded: otherwise the fields, divided by their norms, converge weakly to a Killing field on $\Omega$ that is invariant under the holonomy of $\pi_1(M_r)$, and strongly by the inequality; but the holonomy is irreducible, and there is no such field except zero. So for a subsequence $V_j$ converges weakly to a field $V$ with $\dot{\mathbf m}(v)+\mathcal L_Vg_0=0$ on $\Omega$. Then the variation of the holonomy of $\pi_1(M_r)$ in the direction $v$ is trivial, and $v=0$, a contradiction. The lemma follows.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:core}}\label{sec:proofcore}
We fix $\theta\in\Theta(N,\Gamma)$. Let $\CC^{\mathrm{fl}}\subset\CC_\theta(N,\Gamma)$ be the set of metrics with a flat core. It is closed: if $C(g_0)$ contains a non-degenerate tetrahedron in a small ball outside $\Sigma$, then by Lemma~\ref{lem:corelimit}(a) $C(g)$ contains points close to its vertices for $g$ close to $g_0$, and by convexity it contains a slightly smaller tetrahedron.

\emph{Step 1. If $g_0\notin\CC^{\mathrm{fl}}$ and $m(g_1)=m(g_0)$, then $g_1=g_0$.} Let $\eta>0$ be so small that the closed ball $\mathcal K$ of radius $\eta$ around $g_0$ is compact and does not meet $\CC^{\mathrm{fl}}$, and let $a_1,a_2,a_3$ be the constants of Lemma~\ref{lem:secondvariation} for $\mathcal K$. For $\kappa\in(-1,-\frac12]$ let $\varsigma\colon[0,1]\to\T_\theta(\partial N)$ be the line from $\I_\kappa(g_0)$ to $\I_\kappa(g_1)$, and let $\ell_\kappa$ be its length. By Lemma~\ref{lem:corelimit} $\ell_\kappa\to0$ for $\kappa\to-1$. The path $J_\kappa\circ\varsigma$ joins $g_0$ and $g_1$. If it stays in $\mathcal K$ on $[0,t]$, we integrate the second inequality of the lemma over $[0,t]$ and use the first one at the endpoints. This gives
\[
a_1\int_0^t|(J_\kappa\circ\varsigma)'|^2dt'\le2a_3\ell_\kappa+a_2\ell_\kappa^2 .
\]
So the length of $J_\kappa\circ\varsigma$ on $[0,t]$ is at most $C\ell_\kappa^{1/2}$, where $C$ depends only on $\mathcal K$. For $\kappa$ close to $-1$ this is smaller than $\eta$, the path does not reach the boundary of $\mathcal K$, and the distance of $g_0$ and $g_1$ is at most $C\ell_\kappa^{1/2}$. Hence $g_1=g_0$. This is the argument in~\cite{DS26}, see also~\cite[Sec.~6.2]{TomU}.

\emph{Step 2. The fibres of $m$ are connected.} The map $m$ is continuous, and it is proper by Theorem~\ref{thm:compactness}. Suppose that $m^{-1}(y)=\mathcal A_1\cup\mathcal A_2$ with disjoint non-empty compact sets $\mathcal A_1,\mathcal A_2$. Let $\mathcal U_1,\mathcal U_2$ be disjoint neighbourhoods of these sets with compact closures. There is a closed ball $\mathcal B$ around $y$ with $m^{-1}(\mathcal B)\subset\mathcal U_1\cup\mathcal U_2$. Let $\mathcal B'$ be the closed ball of half the radius. We claim that $\I_\kappa^{-1}(\mathcal B')\subset\mathcal U_1\cup\mathcal U_2$ for $\kappa$ close to $-1$. Otherwise there are $\kappa_j\to-1$ and $g_j\notin\mathcal U_1\cup\mathcal U_2$ with $\I_{\kappa_j}(g_j)\in\mathcal B'$. As in the proof of Theorem~\ref{thm:kappa} the coordinates of $m(g_j)$ are bounded, and for a subsequence $g_j\to g$. By Lemma~\ref{lem:corelimit} $m(g)=\lim\I_{\kappa_j}(g_j)\in\mathcal B'$, and so $g\in\mathcal U_1\cup\mathcal U_2$, a contradiction. By Theorem~\ref{thm:kappa} $\I_\kappa^{-1}(\mathcal B')$ is connected. But for $g_1\in\mathcal A_1$ and $g_2\in\mathcal A_2$ the points $\I_\kappa(g_1)$ and $\I_\kappa(g_2)$ converge to $y$ for $\kappa\to-1$, so that $\I_\kappa^{-1}(\mathcal B')$ meets both $\mathcal U_1$ and $\mathcal U_2$. This is a contradiction. For manifolds without singularities the convergence of the maps $\I_\kappa$ is used in the same way in~\cite{DS26}.

\emph{Step 3. The restriction of $m$ to $\CC^{\mathrm{fl}}$ is locally injective.} Let $g\in\CC^{\mathrm{fl}}$ and let $g'\in\CC^{\mathrm{fl}}$ be close to $g$ with $m(g')=m(g)$. Let $F=C(g)$ and $F'=C(g')$. By Lemma~\ref{lem:corelimit}(a) $F'$ is close to $F$ in the Hausdorff topology, for representatives of $g'$ close to $g$. By convexity $F'$ contains a disc close to a given disc in the interior of $F$, and conversely. So the totally geodesic surfaces $F'$ and $F$ are close to each other in $C^1$, together with their boundary curves, which are closed geodesics. For a small fixed $\eps>0$ consider the surfaces $\partial F(\eps)$ and $\partial F'(\eps)$ for the two metrics. The involutions $\iota$ and $\iota'$ of the normal vectors define involutions $\iota_\eps$ and $\iota'_\eps$ of these surfaces, which over a point of $\partial F$ are the reflections of the half-circle of normal directions. The surfaces and the involutions are close to each other everywhere. So the involutions of $\partial N\setminus\Gamma$ that they define by the markings are homotopic and hence isotopic, and the curves in $\partial N$ that correspond to $\partial F$ and to $\partial F'$ are isotopic.

Since $m(g)=m(g')$, there is an isometry $e\colon\mathcal DF\to\mathcal DF'$ that is compatible with the markings. The maps $e\iota e^{-1}$ and $\iota'$ are isometries of $\mathcal DF'$ that are isotopic relative to the cone points, after the identifications. So they are equal, because every component of $\mathcal DF'$ without the cone points has negative Euler characteristic. Hence $e$ maps the fixed points of $\iota$ to those of $\iota'$, and it induces an isometry from $F=\mathcal DF/\iota$ to $F'=\mathcal DF'/\iota'$. This isometry and the map $e$ of the normal vectors extend along the normal rays to an isometry $\psi\colon(M,g)\to(M,g')$ that preserves $\Sigma$. On $\partial N$ it induces the class of $e$, which is that of the identity. By Lemma~\ref{lem:homeo} $\psi$ is isotopic to the identity by homeomorphisms of the pair, and $g'=g$.

\emph{Step 4. Conclusion.} Let $y$ be in the image of $m$. If the fibre $m^{-1}(y)$ contains a metric whose core is not flat, it consists of one point by Step~1. Otherwise it is a compact connected subset of $\CC^{\mathrm{fl}}$, and by Step~3 its points are isolated in it. So it has one point. Hence $m$ is injective. It is continuous and proper, and $\CC_\theta(N,\Gamma)$ and $\T_\theta(\partial N)$ are manifolds of the same dimension $D$. By invariance of domain $m$ is open, and its image is closed. Since $\T_\theta(\partial N)$ is connected and $\CC_\theta(N,\Gamma)$ is not empty, $m$ is a homeomorphism.\qed
\space
\section{Domains with smooth boundary}\label{sec:weyl}

In this section $(N,\Gamma)$ satisfies~\ref{T1} to~\ref{T4} and $\theta\in\Theta(N,\Gamma)$ is fixed. We prove Theorems~\ref{thm:weyl} and~\ref{thm:third}. The proofs follow~\cite{TomW}, where $N=S\times[-1,1]$. We quote results of~\cite{TomW} on one surface or on a neighbourhood of a point, see Section~\ref{sec:facts}, and give the arguments that are different.

\subsection{Regular domains}\label{sec:regular}
Let $K$ be a strictly convex regular domain in $(M,g)$, as defined in the introduction. Its preimage in $X$ is connected, since $M\setminus K$ is a product, and it is locally convex, so that $K$ is convex. Hence $C(g)\subset K$.

\begin{lemma}\label{lem:disjoint}
The boundary of a strictly convex regular domain $K$ does not meet $C(g)$.
\end{lemma}
\begin{proof}
Let $p\in C(g)\setminus\Sigma$. Since $C(g)$ is the smallest compact convex set, it has no extreme points outside $\Sigma$~\cite[after Def.~1.6]{MS09}, and $p$ is an interior point of a geodesic segment in $C(g)\subset K$. If $p\in\partial K$, this segment would be tangential to $\partial K$ at $p$, which is impossible, because $B>0$. Let $p\in\Sigma_i\cap C(g)$, and suppose that $p\in\partial K$. As $\partial K$ is orthogonal to $\Sigma_i$, the point $p$ is an end of $\Sigma_i\cap K$ and hence of $\Sigma_i\cap C(g)$. So $C(g)$ contains a totally geodesic disc orthogonal to $\Sigma$ with the centre $p$, by Lemma~\ref{lem:discs}. But near $p$ the set $K$ is given by $z\le-\frac s2r^2+\Ow(r^{2+\alpha})$ with $s>0$ in the coordinates~\eqref{eq:fermi}, and it does not contain such a disc.
\end{proof}

So the regular part of the component $\partial_lK$ of $\partial K$ at the end $S_l$ is contained in the regular part $\mathcal E_l^\circ(C(g))$ of the end at $S_l$ of the complement of the core, and by Lemma~\ref{lem:nested} its inclusion is a homotopy equivalence. We abbreviate $\mathcal E_l=\mathcal E_l^\circ(C(g))$.

\subsection{One boundary component}\label{sec:onecomponent}
Let $h$ be a metric in $\Met(S_l)$ with curvature $K_h>-1$. We consider endomorphism fields $B$ on $S_l^\circ$ that are self-adjoint and positive for $h$ and satisfy
\begin{equation}\label{eq:gc}
d^\nabla B=0,\qquad\det B=1+K_h,\qquad B=s\id+\Ow(r^\alpha)\ \text{ near the points of }S_l\cap\Gamma
\end{equation}
with a constant $s>0$ for each point. By~\cite[Lemma~3.1]{TomW} such a field is the shape operator of an immersion of the universal covering of $S_l^\circ$ in $\HH^3$ with the induced metric $h$, which is equivariant with respect to a representation $\rho$ of $\pi_1(S_l^\circ)$ that maps loops around the points of $\gamma_i$ to rotations by $\theta_i$. A \emph{smooth family} of metrics $h_t$ in $\Met(S_l)$ is defined in~\cite[Sec.~2.3]{TomW}; all metrics of the form $e^{2u_t}h_0$ belong to such families, where $h_0$ is hyperbolic with the angles $\theta_i$ and $u_t$ depends smoothly on $t$ in the space of functions with the expansion $u_0+u_2r^2+\Ow(r^{2+\alpha})$ at the cone points. Every element of $\Met(S_l)$ is of this form for some $h_0$ and $u$~\cite[Lemma~2.2]{TomW}. Let $D_l=6g_l-6+2n_l$, and let $\cR_l$ be the space of conjugacy classes of representations of $\pi_1(S_l^\circ)$ in $\PSL_2(\C)$ with the condition on the rotations, near the holonomies of the ends considered. It is a complex manifold of complex dimension $D_l$, since these holonomies are irreducible~\cite[Prop.~6.4]{MS09} and only the identity commutes with them; the second statement is proved in the first step of the proof of Proposition~\ref{prop:solutions}, which does not use $\cR_l$. The following statement is~\cite[Prop.~3.5]{TomW}.

\begin{enumerate}[label=\textup{(W\arabic*)}]
\item\label{W1} Let $h_t$, $t\in Q$, be a smooth family in $\Met(S_l)$ with curvature larger than $-1$. The set $\mathcal G_l$ of the pairs $(t,B)$, where $B$ is a solution of~\eqref{eq:gc} for $h_t$, is a smooth manifold with the topology of a weighted H\"older space, and $\mathcal G_l\to Q$ is a submersion with fibres of dimension $D_l$. The tangent space of a fibre at $(t,B)$ is the space of the self-adjoint fields $A$ with $d^\nabla A=0$, $\tr(B^{-1}A)=0$ and $A=\Ow(r^\alpha)$. The holonomy defines a smooth map $\rho_l$ to $\cR_l$ on a neighbourhood in $\mathcal G_l$ of every pair $(t,B)$ whose holonomy is that of an end of a manifold $(M,g)$ with $g\in\CC_\theta(N,\Gamma)$.
\end{enumerate}
In~\cite{TomW} it is supposed that a sphere has at least four cone points and that there is at least one cone point. This is used in the proof only for the statement that a vector field on $S_l$ with isolated zeros of positive index that vanishes at the cone points is identically zero, because $n_l\le\chi(S_l)$ is false, and for the dimension $D_l$ of the space of quadratic differentials with at most simple poles at the cone points. Both hold for a sphere with three cone points, where $3>2$ and $D_l=0$, and for a surface of genus at least two without cone points. In the second case~\ref{W1} is due to Labourie~\cite{Lab92}, see~\cite[Thm.~5.1]{Sch26}.

If $h^*\in\Met(S_l)$ is a metric of curvature smaller than $1$, then the surfaces with the third fundamental form $h^*$ are described in the same way by the fields $C=B^{-1}$, which satisfy
\begin{equation}\label{eq:dual}
d^{\nabla^*}C=0,\qquad\det C=1-K_{h^*},\qquad C=s^{-1}\id+\Ow(r^\alpha)
\end{equation}
for the Levi-Civita connection $\nabla^*$ of $h^*$, and~\ref{W1} holds for them, with the condition $\tr(BA^*)=0$ for the tangent vectors $A^*$~\cite[Remark~3.2]{TomW}.

\subsection{The space of solutions}\label{sec:solutions}
Let $h_t=(h_{l,t})_{1\le l\le b}$, $t\in Q$, be smooth families of metrics on the components $S_l$ with curvature larger than $-1$. Let $\mathcal Z$ be the set of the triples $(t,g,K)$, up to isotopies of the pair $(N,\Gamma)$, such that $g\in\CC_\theta(N,\Gamma)$ and $K$ is a strictly convex regular domain in $(M,g)$ whose boundary is isometric to $(\partial N,h_t)$, compatibly with the markings. Every such triple defines fields $B_l$ with $(t,B_l)\in\mathcal G_l$, and we give $\mathcal Z$ the topology that is induced by the map
\begin{equation}\label{eq:topology}
\mathcal Z\to Q\times\CC_\theta(N,\Gamma)\times\prod_l\mathcal G_l,\qquad(t,g,K)\mapsto\bigl(t,g,(t,B_l)_l\bigr).
\end{equation}
For $g\in\CC_\theta(N,\Gamma)$ let $\res_l(g)\in\cR_l$ be the class of the restriction of the holonomy to $\pi_1(S_l^\circ)$. For the third fundamental form we define $\mathcal Z$ in the same way with families of curvature smaller than $1$ and with the fields $C_l$.

\begin{proposition}\label{prop:solutions}
The map~\eqref{eq:topology} is injective, and $\mathcal Z$ is a Hausdorff space. A neighbourhood of a point of $\mathcal Z$ is mapped homeomorphically onto a neighbourhood of its image in the set of all $(t,g,(t,B_l)_l)$ close to this image with $\rho_l(t,B_l)=\res_l(g)$ for all $l$.
\end{proposition}
\begin{proof}
Let $K$ and $K'$ be domains in $(M,g)$ that define the same $t$ and the same fields $B_l$. We fix $l$. In~\cite[Prop.~3.6]{TomW} the universal covering of $M_r$ is used. In general the group of a boundary component does not inject in $\pi_1(M_r)$, and we use the universal covering $\tilde{\mathcal E}_l$ of the regular part $\mathcal E_l$ of the end, whose fundamental group is $\pi_1(S_l^\circ)$, and a developing map $\mathrm{dev}\colon\tilde{\mathcal E}_l\to\HH^3$ of the metric $g$ on it. It is equivariant with respect to a representation $\rho$ in the class $\res_l(g)$.

\emph{The commutant.} Only the identity is an isometry of $\HH^3$ that preserves the orientation and commutes with $\rho$. Let $\psi\ne\id$ commute with $\rho$. Then $\rho$ preserves the set of fixed points of $\psi$ at infinity, which has one or two points. As $\rho$ is irreducible, there are two, and $\rho$ preserves a geodesic, but does not fix both of its ends. The images of loops around the points of $S_l\cap\Gamma$ are rotations by angles in $(0,\pi)$, and so they fix both ends, because an isometry that preserves the orientation and exchanges the ends of a geodesic is a rotation by $\pi$. The subgroup of index two of the elements that fix both ends therefore corresponds to a connected covering of $S_l$ of degree two that is not branched. If $S_l$ is a sphere, it does not exist. Otherwise the lift of the end to this covering has a reducible holonomy. But the holonomy of an end with cone points of angles $\theta_i$ is irreducible if $\sum(2\pi-\theta_i)>2\pi\chi$ for the sum over its cone points, by the argument in~\cite[Sec.~2.2]{TomU} on the projective structure at infinity, and this inequality is preserved by the covering. This is a contradiction.

\emph{The boundary components.} Let $f,f'\colon S_l^\circ\to\mathcal E_l$ be the isometries from $(S_l^\circ,h_{l,t})$ to the regular parts of $\partial_lK$ and $\partial_lK'$ that are compatible with the markings. They have lifts $\tilde f,\tilde f'$ to maps from the universal covering of $S_l^\circ$ to $\tilde{\mathcal E}_l$ that are equivariant with respect to the same isomorphism $\pi_1(S_l^\circ)\to\pi_1(\mathcal E_l)$. The immersions $\mathrm{dev}\circ\tilde f$ and $\mathrm{dev}\circ\tilde f'$ have the same fundamental forms and are equivariant with respect to $\rho$. So they differ by an isometry that commutes with $\rho$, and they are equal. Let $\mathcal E_l'=\mathcal E_l\setminus K$ and $\mathcal E_l''=\mathcal E_l\setminus K'$. The exterior normal rays define diffeomorphisms $G$ and $G'$ from $S_l^\circ\times(0,\infty)$ to $\mathcal E_l'$ and $\mathcal E_l''$. The inclusions in $\mathcal E_l$ are homotopy equivalences by Lemma~\ref{lem:nested}, and so the preimages $\tilde{\mathcal E}_l'$ and $\tilde{\mathcal E}_l''$ in $\tilde{\mathcal E}_l$ are connected. The lifts of $G$ and $G'$ that start at $\tilde f$ and $\tilde f'$ satisfy $\mathrm{dev}\circ\tilde G=\mathrm{dev}\circ\tilde G'$. The map
\[
\tilde\varphi=\tilde G'\circ\tilde G^{-1}\colon\tilde{\mathcal E}_l'\to\tilde{\mathcal E}_l''
\]
commutes with $\pi_1(\mathcal E_l)$ and satisfies $\mathrm{dev}\circ\tilde\varphi=\mathrm{dev}$.

Let $\partial_\infty$ be the regular part of the boundary at infinity of the end. It is a surface homeomorphic to $S_l^\circ$ with a complex structure of finite type, and $\mathrm{dev}$ extends to a local homeomorphism from $\tilde{\mathcal E}_l\cup\tilde\partial_\infty$ to the closed ball, where $\tilde\partial_\infty$ is the universal covering of $\partial_\infty$. Every point $\xi\in\tilde\partial_\infty$ is the end of exactly one of the lifted normal rays of $K$ that start outside $\Sigma$. Indeed, in the space $X$ of Section~\ref{sec:coverings} a point at infinity outside the limit set of the preimage of $K$ has a Busemann function that attains its minimum on this closed convex set at exactly one point, because horoballs are strictly convex, and the exterior normal rays that end at this point at infinity are those that start at a minimum. If the point at infinity is an end of a singular line, then this ray is contained in the line, since $K$ is orthogonal to $\Sigma$. Conversely, every lifted normal ray that starts outside $\Sigma$ ends in $\tilde\partial_\infty$. It stays in the regular part, it does not end at an end of a singular line, and it does not end in the limit set, since the closed convex set contains the rays from its points to the points of its limit set. The points of $\partial_\infty$ have neighbourhoods that do not meet $K$. The same holds for $K'$. Let $\xi'$ be the end of the image under $\tilde\varphi$ of the ray that ends at $\xi$. Then $\mathrm{dev}(\xi')=\mathrm{dev}(\xi)$, and there are neighbourhoods of $\xi$ and $\xi'$ in $\tilde{\mathcal E}_l\cup\tilde\partial_\infty$ that do not meet the preimages of $K$ and $K'$ and that $\mathrm{dev}$ maps homeomorphically to the same half-ball. On the first one $\tilde\varphi$ is the composition of $\mathrm{dev}$ and of the inverse of $\mathrm{dev}$ on the second one, because this is true near the end of the ray and the half-ball is connected. So $\tilde\varphi$ extends to a locally conformal map of $\tilde\partial_\infty$ that commutes with $\pi_1(S_l^\circ)$, and so does its inverse. The induced conformal automorphism of $\partial_\infty$ is homotopic to the identity. It is the identity, because $\partial_\infty$ is of finite type with negative Euler characteristic. Hence the extension of $\tilde\varphi$ is a covering transformation that commutes with $\pi_1(S_l^\circ)$, whose centre is trivial, and it is the identity. So $\xi'=\xi$, $\tilde\varphi$ is the identity near $\xi$, and since $\tilde{\mathcal E}_l'$ is connected and $\mathrm{dev}$ is a local homeomorphism, $\tilde\varphi$ is the identity. Therefore $\tilde G=\tilde G'$, and $\partial_lK=\partial_lK'$. This holds for all $l$, and so $K=K'$. This proves that~\eqref{eq:topology} is injective, and $\mathcal Z$ is a Hausdorff space because $\CC_\theta(N,\Gamma)$ is one.

\emph{Neighbourhoods.} Let $(t,g,(t,B_l)_l)$ be a point of the set in the proposition that is close to the image of $(t_0,g_0,K_0)\in\mathcal Z$. In a representation of $g$ close to $g_0$ on compact sets the developing maps of the ends are close to those of $g_0$. So the equivariant immersions that belong to the $B_l$ have unique lifts to $\tilde{\mathcal E}_l$ close to those of $\partial_lK_0$, and they define surfaces that are close to $\partial_lK_0$, in $C^1$ outside $\Sigma$ and as graphs over the discs orthogonal to $\Sigma$ near $\Sigma$, by~\cite[Lemma~3.1]{TomW}. They are embedded and disjoint, and they bound a strictly convex regular domain with the required metric. By the injectivity every point of $\mathcal Z$ close to $(t_0,g_0,K_0)$ is obtained in this way.
\end{proof}

\begin{proposition}\label{prop:local}
The projection $\mathcal Z\to Q$ is a local homeomorphism, for the induced metric and for the third fundamental form.
\end{proposition}
\begin{proof}
\emph{The induced metric.} The fibre of $\prod_l\mathcal G_l$ over $t$ has the dimension $\sum D_l=D$, and so has $\CC_\theta(N,\Gamma)$. The real dimension of $\prod_l\cR_l$ is $2D$. We show that at a point of $\mathcal Z$ the linear map
\begin{equation}\label{eq:difference}
\bigl((A_l)_l,v\bigr)\mapsto\bigl(d\rho_l(A_l)-d\res_l(v)\bigr)_l
\end{equation}
from the sum of the tangent spaces of the fibre and of $\CC_\theta(N,\Gamma)$ to that of $\prod_l\cR_l$ is injective. Then it is an isomorphism, and by the implicit function theorem and Proposition~\ref{prop:solutions} $\mathcal Z$ is near this point the graph of a map on a neighbourhood of $t$ in $Q$.

We regard $\HH^3$ as a subset of $\R^{3,1}$ and $\so(3,1)$ as $\Lambda^2\R^{3,1}$, where $a\wedge b$ is the map $v\mapsto\langle a,v\rangle b-\langle b,v\rangle a$. Let $f$ be the immersion of the universal covering of $S_l^\circ$ that belongs to $B_l$ and $\nn$ its normal vector. By~\cite[Lemma~4.1(a)]{TomW} the form $\omega_{A_l}(X)=\nn\wedge A_lX$ with values in $\so(3,1)$ is closed, and $d\rho_l(A_l)$ is its class in $H^1(\pi_1(S_l^\circ),\Ad\rho)$. Suppose that~\eqref{eq:difference} vanishes for $((A_l)_l,v)$. Then the class of $\omega_{A_l}$ is the restriction of the class of $v$ in $H^1(\pi_1(M_r),\Ad\rho)$ for all $l$. We represent the metrics near $g$ by metrics $\mathbf m_{g'}$ with developing maps that depend smoothly on $g'$, and let $c$ be the cocycle of $\pi_1(M_r)$ that belongs to their derivative in the direction $v$. For each $l$ there is a map $\eta_l$ from the universal covering of $S_l^\circ$ to $\so(3,1)$ with $d\eta_l=\omega_{A_l}$ whose cocycle is the restriction of $c$ to $\pi_1(S_l^\circ)$. The difference of the vector field $\eta_l(p)f(p)$ and of the derivative of the developing maps along the immersion is invariant under $\pi_1(S_l^\circ)$, and it defines a vector field $Z$ along $\partial_lK\setminus\Sigma$.

We show that $Z$ has the form~\eqref{eq:Zform} near a point of $\Sigma_i\cap\partial_lK$. Since $A_l=\Ow(r^\alpha)$, we have $\eta_l=\eta^0+\Ow(r^{1+\alpha})$ near a lift of this point with a constant $\eta^0$. The derivative of the developing maps is there a Killing field $\eta'$ with the same value of the cocycle on the loop around the point, because $\mathbf m_{g'}$ does not depend on $g'$ near $\Sigma$. So $\eta^0-\eta'$ commutes with the rotation by $\theta_i$ about the axis, and it is the sum of an infinitesimal rotation about the axis and an infinitesimal translation along it. Along a graph $z=-\frac s2r^2+\Ow(r^{2+\alpha})$ such a field has the form~\eqref{eq:Zform}. The remaining part $(\eta_l(p)-\eta^0)f(p)$ is $\Ow(r^{2+\alpha})$, because $\omega_{A_l}$ at a point $q$ vanishes on $f(q)$.

The derivative of the metric defined by $v$ and $Z$ on $\partial_lK$ is zero, since $\omega_{A_l}(X)f=0$. So $v=0$ and $Z=0$ by Lemma~\ref{lem:rigid}. We may take $c=0$. Then $\eta_l(p)f(p)=0$ for all $p$. By differentiation $\eta_l(p)X=0$ for all tangential vectors $X$, so that $\eta_l=0$ and $A_l=0$ for all $l$.

\emph{The third fundamental form.} Let $((A^*_l)_l,v)$ be in the kernel of the map that corresponds to~\eqref{eq:difference}. By~\cite[Lemma~4.1]{TomW} the derivative of the holonomy in the direction $A_l^*$ is the class of the form $\omega^*_l(X)=B_lA_l^*X\wedge f$, and the fields $A_l$ that are defined by $B_lA^*_l=\pm JA_l$, where $J$ is the rotation by $\pi/2$ for the orientation of $\partial K$ as the boundary of $K$ and the sign is the same for all $l$, belong to the tangent space in~\ref{W1} for the induced metric. The class of $\omega_{A_l}$ is obtained from that of $\omega_l^*$ by the multiplication by $i$ or $-i$ in $\so(3,1)\cong\mathfrak{sl}_2(\C)$, with one sign for all $l$. The class of $\omega_l^*$ is the restriction of the class of $v$. So the class of $\omega_{A_l}$ is the restriction of the class $\pm iv\in H^1(\pi_1(M_r),\Ad\rho)$.

We show that $T_g\CC_\theta(N,\Gamma)$ is a complex subspace of $H^1(\pi_1(M_r),\Ad\rho)$. Let $Z_0$ be the common kernel of the differentials of the traces of the meridians, which is a complex subspace. It contains $T_g\CC_\theta(N,\Gamma)$. An element of $Z_0$ is an infinitesimal deformation of the metric that does not change the angles. If it does not change the conformal structure at infinity, it is trivial by~\cite[Thm.~1.4]{MS09}. So the real dimension of $Z_0$ is at most $D=\dim\CC_\theta(N,\Gamma)$, and the two spaces are equal. Hence $\pm iv\in T_g\CC_\theta(N,\Gamma)$, and by the first part $A_l=0$ for all $l$ and $v=0$. So $A_l^*=0$.
\end{proof}

\subsection{Compactness for the induced metric}\label{sec:metriccompact}
\begin{theorem}\label{thm:metriccompact}
Let $h_t$, $t\in Q$, be a smooth family of metrics on $\partial N$ whose restrictions to the components $S_l$ belong to $\Met(S_l)$ and have curvature larger than $-1$, and let $(t_j,g_j,K_j)\in\mathcal Z$ with $t_j\to t_\infty\in Q$. Then a subsequence converges in $\mathcal Z$.
\end{theorem}
\begin{proof}
We write $h_j=h_{t_j}$. The functions $1+K_{h_j}$ lie between two positive constants, and the diameters of the components for $h_j$ are at most a constant $C_1$.

\emph{Step 1.} By Section~\ref{sec:convex} the retraction from $\partial K_j$ to the boundary of $C(g_j)$, or to its two-sided boundary, does not increase lengths, and it is compatible with the markings. So the lengths of the geodesics for $m(g_j)$ in the classes of essential simple closed curves in $\partial N\setminus\Gamma$ are bounded, and by~\ref{F1} and Theorem~\ref{thm:compactness} a subsequence of $(g_j)$ converges to some $g_\infty\in\CC_\theta(N,\Gamma)$.

\emph{Step 2.} Let $d_j$ be the maximal distance of a point of $\partial_lK_j$ from $C(g_j)$, and suppose that $d_j\to\infty$. All points of $\partial_lK_j$ have at least the distance $t=d_j-C_1$ from $C(g_j)$, and the retraction shortens curves at this distance at least by the factor $\cosh t$, because the normal rays diverge. So $\cosh^2t$ times the area of the component of the boundary of $C(g_j)$ at $S_l$, or of the two-sided boundary, is at most the area of $(S_l,h_j)$. The first area is a positive constant by the formula of Gauss and Bonnet, and the second one is bounded. This is a contradiction. So the domains $K_j$ stay in a compact set, for representatives of $g_j$ that converge on compact sets, and for a subsequence they converge to a compact convex set $K_\infty$, which contains $C(g_\infty)$ by Lemma~\ref{lem:corelimit}.

\emph{Step 3.} We apply~\ref{F4} to the domains $K_j$ and points $o_j\in\partial K_j$. The functions $\det B_j=1+K_{h_j}$ lie between two positive constants and satisfy a H\"older condition with the exponent $\alpha$ and uniform constants, because the metrics belong to a smooth family. The set $K_\infty$ has interior points: otherwise $C(g_\infty)$, which is contained in $K_\infty$, is flat, and near a point of the interior of the surface $C(g_\infty)$ outside $\Sigma$ the set $K_\infty$ is a disc in a totally geodesic surface. This is excluded by the first statement of~\ref{F4}. So the other statements of~\ref{F4} apply. As in~\cite[proof of Thm.~6.5, Steps~3 and~4]{TomW} it follows that the shape operators $B_j$ and $B_j^{-1}$ are bounded, that $B_j-s_j\id=\Ow(r^{\beta'})$ near $\Sigma$ for every $\beta'<\alpha$ with uniform constants, and that all derivatives are bounded on compact subsets of $\partial N\setminus\Gamma$. These steps use only the boundary surfaces, the equation for the determinant of the shape operator and the isometries to $(\partial N,h_j)$.

\emph{Step 4.} For a subsequence the fields $B_j$, regarded as tensors on $\partial N$, converge in the topology of $\prod\mathcal G_l$. The surfaces $\partial K_j$ converge smoothly outside $\Sigma$ and as graphs near $\Sigma$. Near each point of $\partial K_\infty$ the surface $\partial K_j$ is a single graph for large $j$. So the limits of different components are disjoint, and $K_\infty$ is a compact convex set whose boundary is regular and strictly convex; its complement is a product by~\eqref{eq:rays}, so that it is a strictly convex regular domain. The isometries $f_j\colon(\partial N,h_j)\to\partial K_j$ converge uniformly to an isometry $f_\infty$ from $(\partial N,h_{t_\infty})$ to $\partial K_\infty$. By Lemma~\ref{lem:disjoint} $\partial K_\infty$ does not meet $C(g_\infty)$, and $C(g_j)\to C(g_\infty)$. So for large $j$ and points $p$ of $S_l$ outside small discs around the points of $\Gamma$ the points $f_j(p)$ and $f_\infty(p)$ are joined by short segments in the regular part of the end at $S_l$. Hence $f_\infty$ is compatible with the markings, and $(t_\infty,g_\infty,K_\infty)\in\mathcal Z$ is the limit of the subsequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weyl}]
For each $l$ let $h|_{S_l}=e^{2u_l}h_{0,l}$ with a hyperbolic metric $h_{0,l}$ with the angles $\theta_i$ and a function $u_l$ as in Section~\ref{sec:onecomponent}. Let $T>0$. We consider the two families
\begin{equation}\label{eq:path}
e^{2t}h,\quad0\le t\le T,\qquad\text{and}\qquad e^{2T}e^{2su_l}h_{0,l}\ \text{ on }S_l,\quad0\le s\le1 .
\end{equation}
The curvature in the first family is $e^{-2t}K_h>-1$, and in the second one it is $e^{-2T}e^{-2su_l}(-1-s\Delta u_l)$, which is larger than $-1$ for all $s$ if $T$ is large, also at the cone points, because $\Delta u_l$ is bounded. Both families are defined for parameters in slightly larger open intervals. For $s=0$ the metrics have the constant curvature $\kappa=-e^{-2T}\in(-1,0)$ on all components.

By Proposition~\ref{prop:local} and Theorem~\ref{thm:metriccompact} the projection $\mathcal Z\to Q$ is a proper local homeomorphism for both families, where $Q$ is $[0,T]$ or $[0,1]$. So it is a covering with finite fibres, and the number of the pairs $(g,K)$ for $h$ is equal to the number of pairs for the metrics with $s=0$. A strictly convex regular domain in $(M,g)$ whose boundary has constant curvature $\kappa$ is $K_\kappa(g)$ by the uniqueness of the surfaces of constant curvature, since the boundary of such a domain lies in $M\setminus C(g)$ by Lemma~\ref{lem:disjoint}. So the number of pairs for $s=0$ is the number of $g\in\CC_\theta(N,\Gamma)$ for which $\I_\kappa(g)$ is the class of $h_0$. This number is one by Theorem~\ref{thm:kappa}.
\end{proof}

\subsection{The conditions on closed geodesics}\label{sec:geodesicconditions}
\begin{lemma}\label{lem:geodesics}
The third fundamental form of the boundary of a strictly convex regular domain satisfies~\ref{G0} and~\ref{G1}.
\end{lemma}
\begin{proof}
Let $c$ be a closed geodesic of $\III$ in $\partial K\setminus\Sigma$ of length $\ell$, and let $f(s)$ and $\nn(s)$ be the position and the normal vector along a lift to $\HH^3$ by a developing map. In~\cite[proof of Prop.~5.1]{TomW} the following is shown. If the holonomy along $c$ is trivial, then $\ell>2\pi$, and if it is a rotation by the angle $\theta_i\in(0,\pi)$, then $\ell>\theta_i$. The argument uses only the curves $f$ and $\nn$: they define a complete hyperbolic annulus that is immersed in $\HH^3$, or in the quotient by the rotation, and the closed geodesic of this annulus has a total curvature of at most $\ell$. If $c$ is contractible in $N\setminus\Gamma$, then its holonomy is trivial, and if it is freely homotopic in $N\setminus\Gamma$ to a meridian of $\gamma_i$, then its holonomy is a rotation by $\theta_i$.
\end{proof}

\subsection{Compactness for the third fundamental form}\label{sec:thirdcompact}
\begin{theorem}\label{thm:thirdcompact}
Let $h^*_t$, $t\in Q$, be a smooth family of metrics on $\partial N$ whose restrictions to the components $S_l$ belong to $\Met(S_l)$ and have curvature smaller than $1$. Let $(t_j,g_j,K_j)$ be a sequence in the space $\mathcal Z$ for the third fundamental form with $t_j\to t_\infty\in Q$, and suppose that $h^*_{t_\infty}$ satisfies~\ref{G0} and~\ref{G1}. Then a subsequence converges in $\mathcal Z$.
\end{theorem}
\begin{proof}
Let $h^*_j=h^*_{t_j}$, let $B_j$ be the shape operators and $C_j=B_j^{-1}$. The functions $\det B_j=(1-K_{h^*_j})^{-1}$ lie between two positive constants.

\emph{Step 1. It is sufficient to bound $C_j$.} Suppose that the tensors $C_j$ are uniformly bounded on $(\partial N,h_j^*)$. Then $\I_j=\III_j(C_j\cdot,C_j\cdot)\le C\,\III_j$, so that the diameters and areas of the components for $\I_j$ and the lengths for $\I_j$ of the shortest curves in the classes of essential simple closed curves are bounded. So Steps~1 and~2 of the proof of Theorem~\ref{thm:metriccompact} apply. The estimates in Step~3 are obtained from~\ref{F4} as in~\cite[proof of Thm.~7.1]{TomW}, since the functions $\det B_j$ satisfy a H\"older condition with the exponent $\alpha$ and uniform constants for $\III_j$, and the last step is the same with $C_j$ in place of $B_j$.

\emph{Step 2. Limits.} Suppose that the $C_j$ are not bounded. After passing to a subsequence there are points $q_j\in S_l$ for a fixed $l$ with $|C_j(q_j)|\to\infty$. We fix integers $k_i\ge7$ with $k_i\theta_i\ge2\pi$ and use the spaces $X_j$ and the group $\Gamma_k$ of Section~\ref{sec:coverings} for $g_j$ and the covering $\Nb$ with the group $\Pi$. Let $\tilde K_j\subset X_j$ be the preimage of $K_j$ and $o_j\in\partial\tilde K_j$ a point over the point that corresponds to $q_j$. In~\cite[Sec.~7.1]{TomW} the limit of the pointed spaces $(X_j,o_j)$ and of the sets $\tilde K_j$ is studied. The following properties are used, which hold here: the singular lines of $X_j$ have mutual distances of at least $2\eps_1$, by Lemma~\ref{lem:tubes}; for every singular line over $\Sigma_i$ the group $\Gamma_k$ contains the rotation about it by $\theta_i$, whose order is at least three; the set $\tilde K_j$ is convex, connected, not bounded and invariant under $\Gamma_k$; and the end points of the intersection of a singular line with $\tilde K_j$ lie on $\partial\tilde K_j$, which is orthogonal to the line. The result is the following. After passing to a subsequence $(X_j,o_j)$ converges to a space $X_\infty$ and $\tilde K_j$ to a complete geodesic $\zeta$ through the limit $o$ of $o_j$~\cite[Lemmas~7.3 and~7.4]{TomW}, and either $X_\infty=\HH^3$ has no singular line, or $\zeta$ is its only singular line. We call these case~I and case~II. Moreover there is a disc around every point of $\partial\tilde K_j$ on a singular line, whose radius for $\I_j$ does not depend on $j$ and on the point, in which $B_j$ and $B_j^{-1}$ are uniformly bounded~\cite[Lemma~7.4]{TomW}.

\emph{Step 3. Closed curves.} Near a segment of $\zeta$ the set $\tilde K_j$ is a thin tube for large $j$. Let $\varpi=2\pi$ in case~I and $\varpi=k_i\theta_i$ in case~II, if $\zeta$ lies over $\Sigma_i$. By~\cite[Lemma~7.5]{TomW}, which is a computation in this tube, there are slices $\mathsf D_j$ of $\tilde K_j$, discs in totally geodesic planes that are orthogonal to $\zeta$, or to a line close to $\zeta$, at a bounded distance from $o_j$, with the following property. Let $c_j\colon\R/\varpi\Z\to\partial\tilde K_j$ be the boundary curves of the discs $\mathsf D_j$, parametrized by the direction of the normal vector in the slice. The second derivatives of the support function of the slices, as a function of this direction and of the position on $\zeta$, tend to zero in $L^2$ along $c_j$. Therefore the geodesic curvature of $c_j$ for $\III_j$ tends to zero in $L^2$, and limits of the $c_j$ are geodesics. Let $\hat S$ be the component of $\partial\tilde K_j$ that contains $c_j$; topologically it is a covering of a component of $\partial\Nb$ that does not depend on $j$, after passing to a subsequence, and $\Pi$ contains a group that acts cocompactly on it. By~\cite[Lemma~7.6]{TomW}, whose proof uses the cocompact action and not that $\hat S$ is a plane, the curves $c_j$ converge after composition with elements of this group uniformly to a closed geodesic $c_\infty\colon\R/\varpi\Z\to\hat S$ of unit speed for the lift of $h^*_{t_\infty}$, and the distance of $c_j$ and $c_\infty$ from the points on singular lines is bounded from below by a positive constant.

\emph{Step 4. The contradiction.} This step is different from~\cite{TomW}, where $\hat S$ is a plane. In case~I the disc $\mathsf D_j$ does not meet singular lines for large $j$. So the image of $c_j$ in $\partial K_j\setminus\Sigma$ bounds the image of $\mathsf D_j$, a singular disc in $K_j\setminus\Sigma$, and it is contractible in $M_r$. The curves $c_j$ and $c_\infty$ are homotopic in the complement of the points on singular lines for large $j$, because they are close to each other and stay away from these points. So the image of $c_\infty$ in $\partial N\setminus\Gamma$ is a closed geodesic of $h^*_{t_\infty}$ of length $2\pi$ that is contractible in $N\setminus\Gamma$. This contradicts~\ref{G0}. In case~II the only singular line that meets $\mathsf D_j$ is that close to $\zeta$, and it meets $\mathsf D_j$ in one point. Let $R$ be the rotation about it by $\theta_i$. The set $\tilde K_j$ is invariant under $R$, and so $c_j(\phi+\theta_i)=Rc_j(\phi)$. The quotient of $\mathsf D_j$ by the group generated by $R$ is mapped to a singular disc in $K_j$ that meets $\Sigma$ in one point, on $\Sigma_i$. So the image of $c_j|_{[0,\theta_i]}$ in $\partial K_j\setminus\Sigma$ is a closed curve that is freely homotopic in $M_r$ to a meridian of $\gamma_i$. As before the same holds for the image of $c_\infty|_{[0,\theta_i]}$, which is a closed geodesic of $h^*_{t_\infty}$ of length $\theta_i$. This contradicts~\ref{G1}.
\end{proof}

\subsection{Constant negative curvature}\label{sec:thirdconstant}
If a component of $\partial N\setminus\Gamma$ is compressible in $N\setminus\Gamma$, there are metrics of constant negative curvature that do not satisfy~\ref{G0} or~\ref{G1}. So the solutions for these metrics cannot be counted as in~\cite{TomW}. For $\tau\in\T_\theta(\partial N)$ let $h_\tau$ be a hyperbolic metric that represents $\tau$. Let
\[
\mathcal A=\{(\tau,T)\in\T_\theta(\partial N)\times\R:\ e^{2T}h_\tau\text{ satisfies~\ref{G0} and~\ref{G1}}\}.
\]

\begin{lemma}\label{lem:contractible}
The set $\mathcal A$ is open in $\T_\theta(\partial N)\times\R$ and homeomorphic to $\T_\theta(\partial N)\times\R$.
\end{lemma}
\begin{proof}
Every free homotopy class $a$ of closed curves in a component $S_l^\circ$ that is not trivial and not a multiple of a loop around a point of $\Gamma$ contains exactly one closed geodesic of $h_\tau$, and we denote its length by $L_a(\tau)$. The other classes contain no closed geodesic. Let $\mathsf A_0$ be the set of the classes $a$ that are contractible in $N\setminus\Gamma$, and $\mathsf A_i$ the set of those that are freely homotopic in $N\setminus\Gamma$ to a meridian of $\gamma_i$. Then $(\tau,T)\in\mathcal A$ if and only if $T>\mathsf f(\tau)$, where $\mathsf f(\tau)$ is the supremum of the numbers $\log(2\pi/L_a(\tau))$ for $a\in\mathsf A_0$ and $\log(\theta_i/L_a(\tau))$ for $a\in\mathsf A_i$, $1\le i\le n$. For $\tau$ in a compact set there are only finitely many classes $a$ for which $L_a(\tau)$ is smaller than a given number, and the functions $L_a$ are continuous. So the supremum is locally the maximum of finitely many continuous functions, or $\mathsf f=-\infty$ identically, if the sets $\mathsf A_i$ are empty. In the first case $(\tau,T)\mapsto(\tau,\log(T-\mathsf f(\tau)))$ is a homeomorphism from $\mathcal A$ to $\T_\theta(\partial N)\times\R$.
\end{proof}

\begin{lemma}\label{lem:thirdconstant}
For every $(\tau,T)\in\mathcal A$ there is exactly one pair $(g,K)$ of $g\in\CC_\theta(N,\Gamma)$ and a strictly convex regular domain $K$ in $(M,g)$ whose boundary has the third fundamental form $e^{2T}h_\tau$, compatibly with the markings.
\end{lemma}
\begin{proof}
Let $\mathcal Z$ be the set of all $(\tau,T,g,K)$ with this property for all $(\tau,T)\in\T_\theta(\partial N)\times\R$. By Lemma~\ref{lem:geodesics} $(\tau,T)\in\mathcal A$ for all points of $\mathcal Z$. The set of pairs $(g,K)$ for given $(\tau,T)$ does not depend on the choice of $h_\tau$, because two choices are related by a unique isometry that is isotopic to the identity relative to $\partial\Gamma$. Locally in $\tau$ there are families of hyperbolic metrics $h_\tau$ that are smooth families in the sense of Section~\ref{sec:onecomponent}, and they define a topology on the corresponding part of $\mathcal Z$. By~\cite[proof of Lemma~8.1]{TomW} the topologies agree for different families over the same set, since these families are related by isometries that depend continuously on $\tau$ and are rotations near the cone points. So $\mathcal Z$ is a Hausdorff space, and by Proposition~\ref{prop:local} the projection $\mathcal Z\to\mathcal A$ is a local homeomorphism. In particular $\mathcal Z$ is a manifold of dimension $D+1$.

The third fundamental form of a strictly convex regular domain has the constant curvature $\kappa^*=-e^{-2T}$ if and only if the induced metric has the constant curvature $\kappa=\kappa^*/(1-\kappa^*)\in(-1,0)$, and then the domain is $K_\kappa(g)$, as in the proof of Theorem~\ref{thm:weyl}. So the map
\[
\mathcal Z\to\CC_\theta(N,\Gamma)\times\R,\qquad(\tau,T,g,K)\mapsto(g,T),
\]
is continuous and bijective: for given $g$ and $T$ the domain $K_\kappa(g)$ is determined, and $\tau$ is the class of $e^{-2T}\III$. By invariance of domain it is a homeomorphism. Since $\CC_\theta(N,\Gamma)$ is connected and not empty by Theorem~\ref{thm:deformation}, $\mathcal Z$ is connected and not empty.

By Theorem~\ref{thm:thirdcompact} the projection $\mathcal Z\to\mathcal A$ is proper, because the points of $\mathcal A$ satisfy~\ref{G0} and~\ref{G1}. So it is a covering. By Lemma~\ref{lem:contractible} $\mathcal A$ is simply connected and connected, and $\mathcal Z$ is connected. Hence the projection is a homeomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:third}]
The last statement is Lemma~\ref{lem:geodesics} together with~\cite[Lemma~2.3]{TomW}. Let $h^*$ satisfy the conditions of the theorem. We consider the families~\eqref{eq:path} for $h^*$ in place of $h$. In the first one the curvature is $e^{-2t}K_{h^*}<1$, and the lengths are multiplied by $e^t\ge1$, so that~\ref{G0} and~\ref{G1} hold for all $t$. In the second one the curvature is smaller than $1$ if $T$ is large. There is $\ell_0>0$ such that every closed geodesic in $S_l^\circ$ of the metrics $e^{2su_l}h_{0,l}$, $0\le s\le1$, has at least the length $\ell_0$: a shorter one is contained in a small disc on which the square of the distance from the centre is strictly convex, or in a small disc around a cone point on which $r^2$ is strictly convex outside the cone point; see~\cite[Sec.~8]{TomW}. So in the second family all closed geodesics have at least the length $e^T\ell_0$, and~\ref{G0} and~\ref{G1} hold if $T$ is large. By Proposition~\ref{prop:local} and Theorem~\ref{thm:thirdcompact} the number of pairs $(g,K)$ is constant along the two families. The last metric is $e^{2T}h_0$, and $(\tau,T)\in\mathcal A$ for the class $\tau$ of $h_0$. By Lemma~\ref{lem:thirdconstant} the number is one.
\end{proof}
\space
\section{General convex sets}\label{sec:general}

We prove Theorem~\ref{thm:general}. In this section $(N,\Gamma)$ satisfies~\ref{T1} to~\ref{T4} and $\theta\in\Theta(N,\Gamma)$.

\subsection{Approximation}\label{sec:approximation}
Let $d$ be a metric on $S_l$ that induces the topology of $S_l$, has curvature at least $-1$ in the sense of Alexandrov, and has total angle at most $\theta_i$ at the endpoints of $\gamma_i$ in $S_l$. In~\cite[Sec.~9.2]{TomW} the following is proved, see also Section~\ref{sec:facts}. After $d$ has been replaced by $\psi^*d$ for a homeomorphism $\psi$ of $S_l$ that is isotopic to the identity relative to $S_l\cap\Gamma$, there are metrics $h_j\in\Met(S_l)$ of curvature larger than $-1$, also at the cone points, whose path metrics $d_j$ converge to $d$ uniformly on $S_l\times S_l$. The metrics are of the form $e^{2u_j}h_0$ with a hyperbolic metric $h_0$ with the angles $\theta_i$, and $\int e^{2u_j}dA_0$ is bounded, where $dA_0$ is the area measure of $h_0$. The replacement of $d$ by $\psi^*d$ does not change the statement of Theorem~\ref{thm:general}.

\subsection{Convergence of domains}\label{sec:convergence}
Let $d$ be a metric on $\partial N$ as in Theorem~\ref{thm:general}. For each $l$ we choose metrics on $S_l$ as above. They define metrics $h_j$ on $\partial N$ with path metrics $d_j$. By Theorem~\ref{thm:weyl} there are $g_j\in\CC_\theta(N,\Gamma)$ and strictly convex regular domains $K_j$ in $(M,g_j)$ with isometries $f_j\colon(\partial N,h_j)\to\partial K_j$ that are compatible with the markings.

\begin{lemma}\label{lem:generallimit}
For a subsequence $g_j\to g$ in $\CC_\theta(N,\Gamma)$, and $K_j$ converges in the Hausdorff topology, for representatives that converge on compact sets, to a compact convex set $K$ in $(M,g)$ that contains $C(g)$.
\end{lemma}
\begin{proof}
Since $d_j\to d$ uniformly, the diameters of the components are bounded. Let $a$ be an essential simple closed curve in $S_l^\circ$. We divide $a$ into short arcs, such that for the endpoints $p,p'$ of each arc the arc and the ball of radius $3d(p,p')$ for $d$ around $p$ are contained in a simply connected open subset of $S_l^\circ$. For large $j$ shortest paths for $d_j$ between the endpoints of the arcs stay in these balls. They form a closed curve that is homotopic to $a$ in $S_l^\circ$ and has bounded length. The areas of the components for $h_j$ are $\int e^{2u_j}dA_0$ and bounded. In the first two steps of the proof of Theorem~\ref{thm:metriccompact} only these bounds are used, and no positive lower bound for $1+K_{h_j}$. They give the assertion.
\end{proof}

We have to show that the boundary of $K$, or its two-sided boundary, is isometric to $(\partial N,d)$. If $K$ has no interior points, then $C(g)$ is flat, and $K$ is a compact convex subset of the totally geodesic surface that contains $C(g)$: the convex hull of a point outside this surface and of a disc in $C(g)$ has interior points. In this case $K$ may be larger than $C(g)$, and then its boundary curves are locally convex and in general not geodesic.

For $\lambda>0$ let $K(\lambda)$ be the closed $\lambda$-neighbourhood of $K$ for $g$. We denote by $\mathcal D$ the surface $\partial K$ if $K$ has interior points, and the surface $\mathcal DK$ of~\eqref{eq:twosided} otherwise. In both cases $\mathcal D$ is homeomorphic to $\partial N$: this follows from~\eqref{eq:rays} and Section~\ref{sec:flat} if $K$ has no interior points, and it is shown in Section~\ref{sec:converse} if $K$ has interior points. Let $d_{\mathcal D}$ be the path metric on the components of $\mathcal D$.

\begin{proposition}\label{prop:limitmetric}
For a subsequence the maps $f_j$ converge uniformly, as maps to $M$, to the composition of an isometry $f\colon(\partial N,d)\to(\mathcal D,d_{\mathcal D})$ and the map $\mathcal D\to K$. The isometry $f$ is compatible with the markings.
\end{proposition}
\begin{proof}
\emph{Case~1: $K$ has interior points.} For $N=S\times[-1,1]$ the convergence of $f_j$ to an isometry onto a component of $\partial K$ on each side is proved in~\cite[Sec.~9.3, Step~3]{TomW}. The proof treats one component $S_l$ at a time and is as follows. By~\cite[Lemma~9.5]{TomW}, whose proof uses only the facts on convex sets in Section~\ref{sec:setting}, $\partial K$ is a compact surface that is locally the graph of a Lipschitz function, also at the points of $\Sigma$, and there is a Lipschitz vector field $V$ near $\partial K$ that is tangential to $\Sigma$ on $\Sigma$ such that $-V$ points into the interior of the tangent cones of $K$ at all points of $\partial K$. Let $\Psi_\lambda$ be its flow at the time $\lambda$. It is bilipschitz with the constant $e^{C\lambda}$ and maps $\partial K$ to a surface outside $K$. For a subsequence the maps $f_j|_{S_l}$ converge uniformly to a map $f_l\colon S_l\to\partial K$, and $f_l(S_l)$ is contained in one component of $\partial K$, with the path metric $d_{\mathcal D}$. For fixed small $\lambda$ and large $j$ the surface $\Psi_\lambda(\partial K)$ lies outside $K_j$. The nearest point retraction to $K_j$ for $g_j$ maps the component that corresponds to that of $f_l(S_l)$ to $\partial K_j$ and does not increase lengths. The normal ray of $K_j$ at $f_j(p)$ meets this surface in a point $z_j(p)$ at a distance of at most $C\lambda+o(1)$ from $f_j(p)$, which is mapped to $f_j(p)$ by the retraction. So
\[
d_j(p,p')\le(1+o(1))e^{C\lambda}\bigl(d_{\mathcal D}(f_l(p),f_l(p'))+\eta(\lambda)+o(1)\bigr),
\]
where $\eta(\lambda)\to0$ for $\lambda\to0$, since on a compact Lipschitz surface points that are close to each other in $M$ are close to each other for the path metric. We let $j\to\infty$ and then $\lambda\to0$ and obtain $d(p,p')\le d_{\mathcal D}(f_l(p),f_l(p'))$. Conversely, shortest paths in $\partial K_j$ converge for a subsequence to paths in $\partial K$, and lengths are lower semicontinuous. So $f_l$ preserves the path metrics. It is injective, and by invariance of domain it is a homeomorphism onto a component of $\partial K$.

\emph{Case~2: $K$ has no interior points.} Let $q$ be the map from $M\setminus K$ to $\mathcal D=\mathcal DK$ that maps a point to its nearest point in $K$ together with the direction of the normal ray. By the definition of $\mathcal DK$ it is well defined and continuous, and it does not increase the lengths of paths. Let $q_\lambda$ be its restriction to $\partial K(\lambda)$, and let $d_\lambda$ be the path metric of $\partial K(\lambda)$. We claim that for small $\lambda$ and for points $z,z'$ on the same component of $\partial K(\lambda)$
\begin{equation}\label{eq:thickening}
d_\lambda(z,z')\le(1+C\lambda)\,d_{\mathcal D}(q_\lambda(z),q_\lambda(z'))+C\lambda .
\end{equation}
By Lemma~\ref{lem:folding} there is a shortest path from $q_\lambda(z)$ to $q_\lambda(z')$ in $\mathcal D$ that crosses the image of $\partial K$ at most once. On each of its parts we apply the normal map to $\partial K(\lambda)$, which multiplies lengths by $\cosh\lambda$, and at the endpoints and at the crossing point we add arcs of length at most $C\lambda$ in the part of $\partial K(\lambda)$ over a point of $\partial K$. This proves~\eqref{eq:thickening}.

Let $p\in\partial N$. For $\lambda>0$ and large $j$ the set $K_j$ is contained in the interior of $K(\lambda)$, and we denote by $z_j^\lambda(p)$ the first point of $\partial K(\lambda)$ on the exterior normal ray of $K_j$ at $f_j(p)$. The nearest point retraction to $K_j$ maps it to $f_j(p)$. As in Case~1 and by~\eqref{eq:thickening}
\begin{equation}\label{eq:upper}
d_j(p,p')\le(1+o(1))\bigl((1+C\lambda)\,d_{\mathcal D}(qz_j^\lambda(p),qz_j^\lambda(p'))+C\lambda\bigr)
\end{equation}
for $p,p'$ in the same component. Let $0<\lambda'<\lambda$. The ray leaves the convex set $K(\lambda')$ once. So its part between $z_j^{\lambda'}(p)$ and $z_j^\lambda(p)$ lies outside $K(\lambda')$, and its length is at most $C\lambda+o(1)$. Since $q$ does not increase lengths, the points $qz_j^{\lambda'}(p)$ and $qz_j^\lambda(p)$ have a distance of at most $C\lambda+o(1)$ in $\mathcal D$. By a diagonal argument there are a subsequence and points $f(p)\in\mathcal D$ for all $p$ in a countable dense subset of $\partial N$ with
\[
\limsup_{j\to\infty}d_{\mathcal D}\bigl(qz_j^\lambda(p),f(p)\bigr)\le C\lambda
\]
for all $\lambda$ in a sequence that tends to zero. By~\eqref{eq:upper} $d(p,p')\le d_{\mathcal D}(f(p),f(p'))$ for points of this subset in the same component.

Conversely let $c_j$ be shortest paths in $\partial K_j$ from $f_j(p)$ to $f_j(p')$. Their lengths are $d_j(p,p')$, and for a subsequence they converge to a path $c$ in $K$ whose length is at most $d(p,p')$. Outside a small neighbourhood of $\partial K$ the set $K_j$ is a thin layer that meets every short segment orthogonal to $K$, so that it separates the two sides of $K$ there, and $c_j$ can pass from one side to the other only near $\partial K$. Hence $c$ has a lift to a path of the same length in $\mathcal D$ that starts at $f(p)$ and ends at $f(p')$: the side of $c_j$ at its initial point is that of the normal ray at $f_j(p)$, if this point is not close to $\partial K$, and over $\partial K$ the two sides are identified in $\mathcal D$. So $d_{\mathcal D}(f(p),f(p'))\le d(p,p')$. The map $f$ extends to a map $\partial N\to\mathcal D$ that preserves the path metrics on every component, and by invariance of domain it maps every component of $\partial N$ homeomorphically onto a component of $\mathcal D$.

\emph{The components.} In both cases the normal rays of $K_j$ at the points $f_j(p)$ with $p\in S_l$ go to the end of $M$ at $S_l$. Their limits are exterior normal rays of $K$ at $f(p)$, in Case~2 with the side that is given by $f(p)$, and they go to the same end. For almost every point of $\mathcal D$ there is only one exterior normal ray. So the images of different components of $\partial N$ are different, and since both surfaces have the same number of components, $f$ is a homeomorphism from $\partial N$ to $\mathcal D$.

\emph{The markings.} The surface $\mathcal D$ has two points on each line $\Sigma_i$, one for each end of $\gamma_i$, and $f$ maps the two points of $\partial\gamma_i$ to them, since the normal ray of $K_j$ at $f_j(p)$ for $p\in\partial\gamma_i$ is contained in $\Sigma_i$. So $f$ maps $\partial N\setminus\Gamma$ to the regular part of $\mathcal D$. For small $\lambda$ let $z_j^\lambda(p)$ be as above, in Case~1 also with $\partial K(\lambda)$. The map $p\mapsto z_j^\lambda(p)$ is homotopic to $f_j$ along the normal rays in the regular part of the ends of the complement of $K_j$, and so it is compatible with the markings. Let $S^\circ\subset\partial N\setminus\Gamma$ be the complement of small discs around $\partial\Gamma$. For small $\lambda$ and large $j$ the map $q_\lambda\circ z_j^\lambda$, where $q_\lambda\colon\partial K(\lambda)\to\mathcal D$ is the nearest point retraction, is close to $f$ on $S^\circ$, and both maps have a positive distance from the points on $\Sigma$. So they are homotopic in the regular part of $\mathcal D$. The fibres of $q_\lambda$ are points, arcs or discs, and $q_\lambda$ is by definition compatible with the markings. Hence $f$ is compatible with the markings.
\end{proof}

This proves the first statement of Theorem~\ref{thm:general}, up to the statement on the topology of $\partial K$.

\subsection{Boundaries of convex sets}\label{sec:converse}
Let $g\in\CC_\theta(N,\Gamma)$, and let $K$ be a non-empty compact convex set in $(M,g)$. We show that $\partial K$, or the two-sided boundary, is homeomorphic to $\partial N$ and that its path metric has the properties in Theorem~\ref{thm:general}.

If $K$ has no interior points, then its two-sided boundary $\mathcal DK$ is homeomorphic to $\partial N$ by Section~\ref{sec:flat}. By~\eqref{eq:thickening} and since $q_\lambda$ does not increase lengths, its path metric is the uniform limit of the path metrics of the surfaces $\partial K(\lambda)$ for $\lambda\to0$, and these surfaces belong to the case that is treated next. So its curvature is at least $-1$, since this property is preserved by limits. The total angle at the points on $\Sigma_i$ is $\theta_i$, because $K$ is orthogonal to $\Sigma_i$ and the points of $\Sigma_i$ do not lie on $\partial K$.

Let $K$ have interior points. For small $\eps>0$ the surface $\partial K(\eps)$ is homeomorphic to $\partial N$ by~\eqref{eq:rays} and orthogonal to $\Sigma$. The integral curves of the vector field $V$ of Case~1 in the proof of Proposition~\ref{prop:limitmetric}, which exists by~\cite[Lemma~9.5]{TomW}, meet $\partial K$ and $\partial K(\eps)$ once each. They define a homeomorphism from $\partial K$ to $\partial K(\eps)$ that preserves $\Sigma$. So $\partial K$ is homeomorphic to $\partial N$ and has two points on each line $\Sigma_i$, one for each end. The other statements are local on one component of $\partial K$ and are proved in~\cite[Lemmas~9.6 and~9.7 and Prop.~9.8]{TomW}: outside $\Sigma$ the surface $\partial K$ is locally the boundary of a convex set in $\HH^3$; the total angle at a point of $\Sigma_i$ is at most $\theta_i$, with equality if and only if $\partial K$ is orthogonal to $\Sigma_i$ there; shortest paths between points outside $\Sigma$ do not meet $\Sigma$; and by a theorem of Petrunin~\cite{Pet16} the path metric of every component of $\partial K$ has curvature at least $-1$. This completes the proof of Theorem~\ref{thm:general}.\qed

\begin{corollary}\label{cor:hyperbolic}
Let $d$ in Theorem~\ref{thm:general} be a hyperbolic metric with the cone angles $\theta_i$ at the endpoints of $\gamma_i$, for all $i$. Then $K=C(g)$, and $m(g)$ is the class of $d$.
\end{corollary}
\begin{proof}
The nearest point retraction defines a map from the boundary of $K$, or its two-sided boundary, to that of $C(g)$ that does not increase distances, has degree one on each component, maps cone points to the corresponding cone points and is compatible with the markings. Both metrics are hyperbolic with the same angles. By~\ref{F2}, applied to each component, it is an isometry, and $m(g)$ is the class of $d$. If a point of the boundary of $K$ had a distance $t>0$ from $C(g)$, then the retraction would shorten curves near this point at least by the factor $\cosh(t/2)$. This is a contradiction, and so $K=C(g)$.
\end{proof}
So the existence part of Theorem~\ref{thm:core} is also a consequence of Theorem~\ref{thm:general}.
\space
\section{The conformal structure at infinity}\label{sec:infinity}

We prove Theorem~\ref{thm:infinity}. In this section $(N,\Gamma)$ satisfies~\ref{T1} to~\ref{T4}. We write $\T=\T(\partial N,\partial\Gamma)$. This space is a product of Teichm\"uller spaces of the components $S_l$ with the marked points $S_l\cap\Gamma$. By~\ref{T4} it is homeomorphic to $\R^D$, and it is a point if $D=0$.

\subsection{Definition, continuity and local parameters}\label{sec:cdefinition}
Let $g\in\cQ$, and let $\partial_\infty M$ be the boundary at infinity of $(M,g)$, that is, the set of the endpoints of the normal rays of a compact convex set. For every compact convex set $K$ in $(M,g)$ the rays in~\eqref{eq:rays} define a homeomorphism $N^1K\to\partial_\infty M$~\cite[Sec.~3.2]{MS09}. The endpoints of the lines $\Sigma_i$ are called the \emph{marked points} of $\partial_\infty M$. The complement of the marked points carries a complex projective structure, whose developing map is the extension of the developing map of $M_r$ to the endpoints of the rays. Its complex structure extends over the marked points~\cite[Sec.~3.2 and Remark~4.9]{MS09}; this is also seen in Lemma~\ref{lem:visual}(d) below.

Let $K$ be a compact convex set with interior points that is orthogonal to $\Sigma$ and whose boundary is of class $C^1$ outside $\Sigma$, for example $K=K_\kappa(g)$ or $K=C(g)(t)$ with $t>0$. Then every point of $\partial K$ has exactly one exterior normal vector, and $N^1K=\partial K$. As in the definition of $m(g)$ we use a homeomorphism $\partial N\to\partial K$ that maps the endpoints of the arcs to those of the lines and is compatible with the markings in the sense of Section~\ref{sec:ends}. Homotopic homeomorphisms of $S_l^\circ$ are isotopic. So the homeomorphism $\partial N\to\partial K$ is unique up to isotopies that fix the points of $\partial\Gamma$. We compose it with the map $\partial K\to\partial_\infty M$ and denote by $c(g)\in\T$ the class of the complex structure on $\partial N$ that is obtained in this way. The class $c(g)$ does not depend on $K$. Indeed, let $\partial_\infty^\circ M$ be the complement of the marked points. By the developing map $M_r\cup\partial_\infty^\circ M$ is a manifold with boundary, and its topology does not depend on $K$. Let $\mathcal E'$ be the union of $\mathcal E_l^\circ(K)$ and the part of $\partial_\infty^\circ M$ at the end $S_l$. By the rays of $K$ the inclusions of these two sets into $\mathcal E'$ are homotopy equivalences, and the map $\partial K\to\partial_\infty M$ is compatible with them. For two sets $K$ and $K'$ we compare both with a set $C(g)(t)$ that contains them and use Lemma~\ref{lem:nested}. An isometry $(M,g)\to(M,g')$ that is isotopic to the identity by isotopies of the pair is compatible with the markings, as shown in the proof of Lemma~\ref{lem:hausdorff}. So $c(g)$ depends only on the class of $g$.

\begin{lemma}\label{lem:cregular}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map $c\colon\cQ\to\T$ is continuous.
\item For fixed $\theta\in\Theta(N,\Gamma)$ the restriction $c\colon\CC_\theta(N,\Gamma)\to\T$ is a local homeomorphism.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $g_0\in\cQ$ with the angles $\theta_i$, and let $\mathbf m_g$ be representatives of the metrics $g$ close to $g_0$ as in Section~\ref{sec:conventions}. They depend smoothly on $g$ and are of the form~\eqref{eq:normalform} near $\Sigma$. Let $K=K_{-1/2}(g_0)$, and let $\I_g$ and $B_g$ be the induced metric and the shape operator of $\partial K$ for $\mathbf m_g$. Near a point of $\Sigma$ the surface $\partial K$ is a graph as in the proof of Lemma~\ref{lem:continuity}, and the computation there shows that $B_g\to B_{g_0}$ for $g\to g_0$, uniformly on $\partial K\setminus\Sigma$. So $B_g>0$ for $g$ close to $g_0$, the domain $K$ is locally convex for $\mathbf m_g$, and as in Section~\ref{sec:coverings} it is convex. Its normal rays for $\mathbf m_g$ identify $\partial K$ with the boundary at infinity of $(M,\mathbf m_g)$. The induced metrics of the parallel surfaces are $\I_g((\cosh t\,\id+\sinh t\,B_g)\cdot,(\cosh t\,\id+\sinh t\,B_g)\cdot)$. We multiply them by $4e^{-2t}$ and let $t\to\infty$. So $c(g)$ is represented by the metric
\[
G_g=\I_g\bigl((\id+B_g)\cdot,(\id+B_g)\cdot\bigr)
\]
on $\partial K$, with the marking that does not depend on $g$.

(a) For $g\to g_0$ the quotients of $G_g$ and $G_{g_0}$ tend to $1$ uniformly on $\partial K\setminus\Sigma$, because this holds for the metrics~\eqref{eq:normalform} with $\lambda_i\to1$. So the Beltrami coefficients of $G_g$ with respect to the complex structure of $G_{g_0}$ tend to zero uniformly, and $c(g)\to c(g_0)$.

(b) Let $\theta$ be fixed. Then $\mathbf m_g=\mathbf m_{g_0}$ near $\Sigma$, and the Beltrami coefficient $\mu_g$ of $G_g$ with respect to $G_{g_0}$ vanishes near $\Sigma$. Outside $\Sigma$ it is a smooth function of the coefficients of $\mathbf m_g$ and all their first derivatives at the points of $\partial K$. So $g\mapsto\mu_g$ is a smooth map to the space of bounded Beltrami coefficients. By the theorem of Ahlfors and Bers the point of $\T$ that is defined by $\mu_g$ depends smoothly on $\mu_g$, and so $c$ is smooth on $\CC_\theta(N,\Gamma)$.

Moroianu and Schlenker prove the following~\cite[Thms.~1.4 and~1.5]{MS09}. Let $\rho$ be the holonomy representation of $\pi_1(M_r)$ for a convex co-compact metric $g$ with particles, and consider the space of all representations near $\rho$ that map the meridians to rotations, up to conjugation. An infinitesimal deformation of $g$ that changes neither the conformal structure at infinity with its marked points nor the angles is trivial, and near $\rho$ this space is parametrized by the conformal structure at infinity and the angles. We use this for fixed angles. The map from $\CC_\theta(N,\Gamma)$ to the space of representations that map the meridian of $\gamma_i$ to a rotation by $\theta_i$, up to conjugation, is a local diffeomorphism by the theorem of Ehresmann and Thurston, see Section~\ref{sec:conventions}; in general it is not injective, because a twist along a disc in $N\setminus\Gamma$ acts trivially on $\pi_1(N\setminus\Gamma)$. So the differential of $c$ is injective on $T_g\CC_\theta(N,\Gamma)$, and since both spaces have the dimension $D$, $c$ is a local diffeomorphism.
\end{proof}

\subsection{The metric at infinity}\label{sec:metricinfinity}
Let $g\in\cQ$ and $C=C(g)$. The normal rays of $C$ identify $N^1C$ with $\partial_\infty M$. For $x\in\partial_\infty M$ and $s>0$ let $p_s(x)$ be the point at the distance $s$ from $C$ on the normal ray that ends at $x$, and let $p_0(x)\in C$ be its initial point. If $x$ is not a marked point, then the ray does not meet $\Sigma$, and $p_0(x)\notin\Sigma$: by Lemma~\ref{lem:discs} the points of $\Sigma\cap\partial C$, or of $\Sigma\cap C$ if $C$ is flat, have a neighbourhood in the boundary, or in the core, that is a totally geodesic disc orthogonal to $\Sigma$, and the only exterior normal vectors at these points are tangential to $\Sigma$.

The \emph{visual metric} of a point $q\in\HH^3$ is the metric on $\C P^1=\partial_\infty\HH^3$ that is obtained from the unit sphere of $T_q\HH^3$ by the rays that start at $q$. Let $U\subset\partial_\infty M$ be a simply connected open set without marked points. The set of the points $p_s(x)$ with $x\in U$ and $s>0$ is homeomorphic to $U\times(0,\infty)$ and does not meet $\Sigma$. We develop it in $\HH^3$ and obtain points $F_s(x)\in\HH^3$ and the directions $n_s(x)$ of the developed rays at these points, also for $s=0$ by continuity. The endpoints of the rays define a map $f\colon U\to\C P^1$, which is a holomorphic local homeomorphism by the definition of the complex structure of $\partial_\infty M$. Let $\tau=\tau_g$ be the conformal metric on the complement of the marked points that is given at $x$ by the pull-back under $f$ of the visual metric of $F_0(x)$. It does not depend on the choices. We abbreviate $F=F_1$, $n=n_1$ and
\[
a=\tanh1 .
\]
If the visual metric of $F(x)$ is used instead of that of $F_0(x)$, the result is $e^2\tau$ at $x$.

Without cone points $\tau$ is the metric of Thurston and of Kulkarni and Pinkall~\cite{KP94} on the domain of discontinuity, divided by the group. Its relation to the convex core is studied in~\cite{BC10,BC17,BBB19}. For quasi-Fuchsian manifolds with particles it is used, under the name of grafted metric, by Lecuire and Schlenker~\cite[Sec.~5.2]{LS14}. They show that it is conformal to the structure at infinity, that its cone angles are the angles $\theta_i$ and its curvature lies in $[-1,0]$, and that it is at least as large as the hyperbolic metric with the same angles in its conformal class. We collect the properties that we need, with proofs, since we also need them for limits. Let $B_s$ be the shape operator and $da_s$ the area form of $F_s(U)$, and let $\I_s$ be its induced metric.

\begin{lemma}\label{lem:segments}
Every point $p\in\partial C\setminus\Sigma$, or $p\in C\setminus\Sigma$ if $C$ is flat, is an interior point of a geodesic segment that is contained in $C$.
\end{lemma}
\begin{proof}
Let $\mathcal B$ be a closed ball around $p$ that is isometric to a ball in $\HH^3$. Then $C\cap\mathcal B$ is convex. If the assertion is false, then $p$ is an extreme point of $C\cap\mathcal B$. In the projective model we can apply the theorem of Straszewicz: the exposed points are dense in the set of extreme points. So there is an exposed point $p'$ of $C\cap\mathcal B$ in the interior of $\mathcal B$, and there is a plane that cuts off from $C\cap\mathcal B$ a set $\mathcal V$ that contains $p'$ and whose closure lies in the interior of $\mathcal B$. Let $\mathcal V$ be open in $C$, and let $C'=C\setminus\mathcal V$. If $\mathcal V$ is small, then $C'$ is not empty. The set $C'$ is compact. It is locally convex, since near the closure of $\mathcal V$ it is the intersection of $C$ with a half-space. The preimage of $\mathcal V$ in $X$ consists of disjoint sets of the same kind. A path in $\Ct$ with endpoints outside these sets enters and leaves each of them through the plane that bounds it, and the intersection of this plane with $\Ct$ in the ball is convex. So the preimage of $C'$ is connected. It is closed and locally convex, and hence convex, and $C'$ is a compact convex set that is smaller than $C$. This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:visual}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The maps $F_s$ and $n_s$ are locally Lipschitz for $s>0$, the surface $F_s(U)$ is of class $C^{1,1}$, and almost everywhere
\begin{equation}\label{eq:shapebounds}
\tanh s\le B_s\le\coth s,\qquad\tau=e^{-2s}\,\I_s\bigl((\id+B_s)\cdot,(\id+B_s)\cdot\bigr).
\end{equation}
In particular $\I_1\le\cosh^2(1)\,\tau$, and $da_\tau=e^{-2}(1+\tr B_1+\det B_1)\,da_1$ for the area form of $\tau$.
\item The map $p_0$ from $\partial_\infty M$ with the metric $\tau$ to $\partial C$, or to $\mathcal DC$ if $C$ is flat, with the metric $m(g)$ does not increase lengths.
\item Almost everywhere $a$ is an eigenvalue of $B_1$, that is, $a^2-a\tr B_1+\det B_1=0$. If $z$ is a holomorphic coordinate on $U$ and $\tau=e^{2v}|dz|^2$, then $v$ is continuous and
\begin{equation}\label{eq:subharmonic}
\Delta v\,dx\,dy=(1-\det B_1)\,da_1\ge0
\end{equation}
in the sense of distributions.
\item Let $\theta(g)$ belong to a compact set $\Theta_0\subset\Theta(N,\Gamma)$, and let $\rho_0$ be the number in Lemma~\ref{lem:discs}. The $\tau$-disc of radius $\rho_0$ around the endpoint $x_0$ of a line $\Sigma_i$ is a hyperbolic disc with a cone point of angle $\theta_i$. In a holomorphic coordinate $\zeta$ with $\zeta(x_0)=0$ we have $\tau=|\zeta|^{\theta_i/\pi-2}e^{2v}|d\zeta|^2$ with a function $v$ that is continuous at $0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $x\in U$ and $s>0$. The part of the ray between $p_0(x)$ and $p_s(x)$ does not meet $\Sigma$. So near $p_s(x)$ the closed $s$-neighbourhood of $C$ contains a part of the ball of radius $s$ around $p_0(x)$ whose boundary contains $p_s(x)$. It is convex, and $u=\sinh d(\cdot,C)$ satisfies $\Hess u\ge ug$. This gives the regularity of $F_s(U)$ and the bounds for $B_s$. A tangent vector $X$ of $F_s(U)$ changes the direction of the ray by $B_sX$, and the endpoint of the ray moves in the visual metric of the point $F_s(x)$ by $|X+B_sX|$. The visual metric of $F_s(x)$ at $f(x)$ is $e^{2s}$ times that of $F_0(x)$. This is the second formula in~\eqref{eq:shapebounds}. Since $\id+B_s$ is bounded from below, the map from $F_s(U)$ to $\C P^1$ that is defined by the rays is locally bilipschitz; see the argument for the maps $f^\eps$ in the proof of~(c). So $F_s$ and $n_s$ are locally Lipschitz on $U$. The other statements follow for $s=1$, since $e^{-1}(1+a)=1/\cosh1$.

(b) The differential of the map $p_1(x)\mapsto p_0(x)$ is $\cosh1\,\id-\sinh1\,B_1$ in the directions of $\partial C(1)$. For an eigenvalue $b\ge a$ of $B_1$ we have $\cosh1-b\sinh1\le e^{-1}(1+b)$, with equality for $b=a$. So by~\eqref{eq:shapebounds} the differential of $p_0$ does not increase lengths at almost every point. As $\tau$ is continuous and $p_0$ is locally Lipschitz, the assertion follows for all curves by averaging over parallel curves.

(c) Let $x\in U$. By Lemma~\ref{lem:segments} $p_0(x)$ is an interior point of a segment $\sigma$ in $C$. The plane through $p_0(x)$ orthogonal to the ray supports $C$ near $p_0(x)$ and so contains $\sigma$ near this point. Hence the parallel vector field along $\sigma$ whose value at $p_0(x)$ is the direction of the ray consists of exterior normal vectors of $C$. So $\partial C(1)$ contains near $p_1(x)$ a curve at the distance $1$ from $\sigma$, and the covariant derivative of the normal vector of $\partial C(1)$ along this curve is $a$ times its tangent vector. If $B_1$ exists at $x$, then $a$ is an eigenvalue. The other one is at most $1/a$ by~\eqref{eq:shapebounds}, and so $\det B_1\le1$.

The function $v$ is continuous, because $e^{1+v}$ is the norm of $f'$ for the visual metric of $F$. Suppose first that $F(U)$ is smooth. The Codazzi equation for $\id+B_1$ implies that $\I_1$ and $\tau$ have the same connection form with respect to an orthonormal frame of $\tau$ and its image under $e^{-1}(\id+B_1)$. So their curvatures satisfy $K_\tau\,da_\tau=K_{\I_1}da_1=(-1+\det B_1)\,da_1$, and since $\Delta v\,dx\,dy=-K_\tau\,da_\tau$ this is~\eqref{eq:subharmonic}.

In general we consider a small part of $F(U)$ and write it as the graph of a function $w$ of class $C^{1,1}$ over a disc $\mathcal D_1$ in its tangent plane at a point. Let $w_\eps$ be mollifications of $w$, let $F^\eps$ and $n^\eps$ be the points of their graphs and the normal vectors, and let $B^\eps$ be the shape operators and $f^\eps\colon\mathcal D_1\to\C P^1$ the endpoints of the normal rays. The first derivatives of $w_\eps$ converge uniformly, and the second derivatives are averages of those of $w$. Since $B^\eps$ is an affine function of the second derivatives with coefficients that depend continuously on $w_\eps$ and its first derivatives, it is up to $o(1)$ an average of shape operators of $F(U)$, and $a-o(1)\le B^\eps\le1/a+o(1)$. If the disc is small enough, then in a chart of $\C P^1$ and in suitable linear coordinates the differential of $f^\eps$ is close to a positive multiple of $\id+B^\eps$, whose symmetric part is bounded from below. So $|f^\eps(y)-f^\eps(y')|\ge c_1|y-y'|$ on $\mathcal D_1$ with $c_1>0$ that does not depend on $\eps$. Hence the $f^\eps$ are diffeomorphisms onto their images, which contain a fixed neighbourhood $\mathcal D_2$ of the image of the centre, and their inverses are uniformly Lipschitz there. We use $\zeta=f$ as a coordinate; a change of the holomorphic coordinate adds a harmonic function to $v$. For the surfaces $F^\eps$ let $v^\eps$ be the corresponding function of $\zeta\in\mathcal D_2$. It is determined by the visual metric of the point $F^\eps$ at the endpoint of its normal ray, and so $v^\eps\to v$ uniformly. The maps $(F^\eps,n^\eps)\circ(f^\eps)^{-1}$ from $\mathcal D_2$ to the unit tangent bundle $T^1\HH^3$ are uniformly Lipschitz and converge uniformly to that of $F(U)$. The forms
\begin{equation}\label{eq:threeforms}
da_1,\qquad\tr B_1\,da_1,\qquad\det B_1\,da_1
\end{equation}
are the pull-backs of three smooth $2$-forms on $T^1\HH^3$. Pull-backs of smooth forms under uniformly Lipschitz maps that converge uniformly converge as distributions. So~\eqref{eq:subharmonic} follows from the case of smooth surfaces.

(d) On the disc of radius $\rho_0$ around the point of $\Sigma_i$ in $\partial C$, or in $\mathcal DC$, there is only one exterior normal vector at each point, and the disc lies in the plane orthogonal to it. There $p_0$ is an isometry. By~(b) the points whose $\tau$-distance from $x_0$ is smaller than $\rho_0$ are mapped to this disc. So the $\tau$-disc is isometric to it. The last statement holds for the hyperbolic metric with a cone point of angle $\theta_i$.
\end{proof}

\subsection{Comparison with a metric in the conformal class}\label{sec:comparison}
Let $\mathcal K\subset\T$ and $\Theta_0\subset\Theta(N,\Gamma)$ be compact. Near a point of $\T$ the classes $c$ can be represented by complex structures $J_c$ on $\partial N$ that depend smoothly on $c$ and do not depend on $c$ near $\partial\Gamma$, because the Beltrami differentials with support in a given non-empty open subset of each component span the tangent space of $\T$: a holomorphic quadratic differential that is orthogonal to all of them vanishes on an open set. We cover $\mathcal K$ by finitely many compact sets on which such representatives exist. For $c\in\mathcal K$ and $\theta\in\Theta_0$ let $h_{c,\theta}$ be a metric in the conformal class of $J_c$ that is smooth outside $\partial\Gamma$, depends continuously on $c$ and $\theta$ in $C^\infty$ on compact subsets of $\partial N\setminus\Gamma$, and is of the form
\begin{equation}\label{eq:flatcone}
h_{c,\theta}=|\zeta|^{\theta_i/\pi-2}|d\zeta|^2\qquad\text{for }|\zeta|\le\zeta_0
\end{equation}
in a fixed coordinate $\zeta$ at each endpoint of $\gamma_i$, with a fixed number $\zeta_0>0$. This is a flat metric with a cone point of angle $\theta_i$. For $g\in\cQ$ with $c(g)\in\mathcal K$ and $\theta(g)\in\Theta_0$ we regard $\tau_g$ as a metric on $\partial N$ in the class of $J_{c(g)}$, by the identification in the definition of $c(g)$.

\begin{proposition}\label{prop:comparison}
There is a constant $\Lambda$ that depends only on $(N,\Gamma)$, $\mathcal K$, $\Theta_0$ and the choice of the metrics $h_{c,\theta}$ such that $\tau_g\le\Lambda\,h_{c(g),\theta(g)}$ for all $g\in\cQ$ with $c(g)\in\mathcal K$ and $\theta(g)\in\Theta_0$.
\end{proposition}
Without cone points such estimates are known. Bridgeman and Canary bound the quotient of $\tau$ and the hyperbolic metric on a domain in $\C P^1$ by the injectivity radius of the hyperbolic metric~\cite[Thm.~3.1]{BC17}; this applies also if $\partial N$ is compressible. By a theorem of Anderson, for which Bridgeman, Brock and Bromberg give a new proof~\cite[Thm.~2.1]{BBB19}, the quotient can be estimated for every projective structure by the Schwarzian derivative of the developing map. Bridgeman, Brock and Bromberg obtain a Lipschitz constant for the retraction from the hyperbolic metric at infinity to the boundary of the convex core that is $2$ for an incompressible component and otherwise depends only on a lower bound for the lengths of compressible curves~\cite[Thm.~2.15]{BBB19}. That $\tau$-lengths are not increased by the retraction is shown in~\cite[Thm.~1.1 and Lemma~5.2]{BC10}. For convex co-compact manifolds without cone points the developing map is injective on embedded discs in the surface, and this gives a bound for its Schwarzian derivative. For cone points of arbitrary angles the injectivity is not clear, and we use instead that the core is convex in the space $X$ of Section~\ref{sec:coverings}.
\begin{proof}
By Lemma~\ref{lem:visual}(d) the quotient $\tau_g/h_{c(g),\theta(g)}$ extends to a continuous function on $\partial N$. Suppose that the assertion is false. Then there are $g_j\in\cQ$ with $c(g_j)\in\mathcal K$ and angles $\theta_j\to\theta$ in $\Theta_0$, with all $c(g_j)$ in the same one of the finitely many compact sets above, such that the maxima $\lambda_j^2$ of these functions, attained at points $x_j$, tend to infinity. Let $h_j=\lambda_j^2h_{c(g_j),\theta_j}$ and $\tau_{g_j}=e^{2u_j}h_j$. Then
\[
u_j\le0,\qquad u_j(x_j)=0 .
\]
After passing to a subsequence the distance of $x_j$ from $\partial\Gamma$ for $h_j$ is bounded, or it tends to infinity. Here the distance is infinite if the component of $\partial N$ that contains $x_j$ does not meet $\Gamma$.

\emph{Step 1. The distance from $\partial\Gamma$ is not bounded.} Suppose that it is bounded. For a subsequence $x_j$ has a bounded distance from a fixed endpoint of an arc $\gamma_i$. Let $\zeta$ be the coordinate in~\eqref{eq:flatcone} at this point, let $\beta_j=\theta_{i,j}/2\pi$ and $\beta=\lim\beta_j\in(0,\frac12)$, and let $\zeta=\mu_jw$ with $\mu_j>0$ and $\lambda_j\mu_j^{\beta_j}=1$. Then $h_j=|w|^{2\beta_j-2}|dw|^2$ for $|w|\le\zeta_0/\mu_j$, and $\zeta_0/\mu_j\to\infty$. The coordinates $w_j$ of $x_j$ are bounded, and we may assume that $w_j\to w_\infty$. Since $\log|w|$ is harmonic outside $0$, the functions $u_j$ are subharmonic there by~\eqref{eq:subharmonic}. They are bounded near $0$. So they are subharmonic for $|w|<\zeta_0/\mu_j$, and the measure $\Delta u_j$ has no atom at $0$. As $u_j\le0$ and $u_j(w_j)=0$, a subsequence of the $u_j$ converges in $L^1_{\mathrm{loc}}(\C)$ to a subharmonic function $u\le0$, and by the lemma of Hartogs $u(w_\infty)\ge\limsup u_j(w_j)=0$. By the maximum principle $u=0$. Hence $\Delta u_j\to0$ as distributions.

On the other hand $\tau_{g_j}\le h_j$. So the disc of radius $\rho_0$ around $w=0$ for $h_j$ is contained in the disc of Lemma~\ref{lem:visual}(d), on which $\tau_{g_j}$ has the curvature $-1$. On this disc
\[
\Delta u_j=e^{2u_j}|w|^{2\beta_j-2}
\]
outside $0$ and hence as measures. For a subsequence $u_j\to0$ almost everywhere, and $e^{2u_j}\le1$. Since $\beta>0$, the right side converges to $|w|^{2\beta-2}$ in $L^1$ near $0$. This is a contradiction.

\emph{Step 2. A limit of the developing maps.} So the distance of $x_j$ from $\partial\Gamma$ for $h_j$ tends to infinity. There are constants $c_0,d_0>0$ that do not depend on $j$ with the following property. If $d_j$ is the distance of $x_j$ from $\partial\Gamma$ for the metric $h_{c(g_j),\theta_j}$, there is a holomorphic coordinate $z$ on a disc in $\partial N\setminus\Gamma$ around $x_j$ whose image is the disc of radius $c_0\min(d_j,d_0)$ around $0$, such that $h_{c(g_j),\theta_j}=e^{2\omega}|dz|^2$ with $\omega(0)=0$ and $|\omega|\le|z|/c_0$. If $d_0$ is small and $d_j\le d_0$, we take the flat disc with this radius, $c_0\le\sin(\theta_{i,j}/2)$, which is embedded in the flat cone; then $\omega=0$. The points with $d_j\ge d_0$ lie in a compact family of smooth surfaces, and there we use isothermal coordinates. We multiply $z$ by $\lambda_j$. Since $\lambda_j\to\infty$ and $\lambda_jd_j\to\infty$, we obtain embedded discs $\mathcal D_j\subset\partial N\setminus\Gamma$ around $x_j$ with coordinates $z=x+iy$, $|z|<R_j\to\infty$, $z(x_j)=0$, in which $h_j=e^{2\omega_j}|dz|^2$ with $\omega_j\to0$ uniformly on compact subsets of $\C$. Let $v_j=u_j+\omega_j$. Then
\[
\tau_{g_j}=e^{2v_j}|dz|^2,\qquad v_j\le\omega_j,\qquad v_j(0)=0 .
\]

For the discs $\mathcal D_j$ let $F_{s,j}$, $n_{s,j}$ and $f_j$ be the maps in Section~\ref{sec:metricinfinity}, with $F_j=F_{1,j}$ and $n_j=n_{1,j}$. We compose the developing maps with isometries of $\HH^3$ such that $F_j(0)$ and $n_j(0)$ do not depend on $j$. By Lemma~\ref{lem:visual}(a) the maps $F_j$ and $n_j$ are Lipschitz on compact subsets of $\C$ with constants that do not depend on $j$. For a subsequence they converge locally uniformly to maps $F$ and $n$ on $\C$, and $f_j\to f$ locally uniformly, where $f(z)$ is the endpoint of the ray with the direction $n(z)$. In particular $F_{s,j}\to F_s$ uniformly on compact subsets of $\C\times[0,1]$, where $F_s(z)$ is the point of this ray, extended backwards, at the distance $s-1$ from $F(z)$.

The norm of $f_j'(z)$ for the visual metric of $F_j(z)$ is $e^{1+v_j(z)}$. For $z=0$ it is equal to $e$. So the holomorphic map $f$ is not constant, and since the $f_j$ are local homeomorphisms, $f$ is one by the theorem of Hurwitz. Hence $v_j$ converges locally uniformly to the function $v$ for which $e^{1+v}$ is the norm of $f'$ for the visual metric of $F$. By~\eqref{eq:subharmonic} $v$ is subharmonic, and $v\le0=v(0)$. So $v=0$.

\emph{Step 3. $F$ is determined by $f$.} We use the upper half-space and $\xi=f(z)$ as a local coordinate. The density of the visual metric of the point $q=(y_0,t_0)\in\C\times(0,\infty)$ at $\xi\in\C$ is $2t_0/(|y_0-\xi|^2+t_0^2)$. Let $\eta(\xi)=1-\log|f'(z)|$. Since $v=0$, for $q=F(z)$
\begin{equation}\label{eq:envelope}
\log\frac{2t_0}{|y_0-\xi|^2+t_0^2}=\eta(\xi),\qquad\frac{2(y_0-\xi)}{|y_0-\xi|^2+t_0^2}=\nabla\eta(\xi)
\end{equation}
for almost all $z$. The first equation is the condition on the norm of $f'$. The second one is obtained by differentiation with respect to $z$: the differential of the left side of the first equation with respect to $q$ is the scalar product with $n(z)$, and $\langle n,dF\rangle=0$ almost everywhere, because $\langle n_j,dF_j\rangle=0$, $n_j\to n$ uniformly and $dF_j\to dF$ weakly. With $\rho_1=|y_0-\xi|^2+t_0^2$ we get $y_0-\xi=\frac12\rho_1\nabla\eta$, $t_0=\frac12\rho_1e^\eta$ and $4=\rho_1(|\nabla\eta|^2+e^{2\eta})$. So $F(z)$ is determined by the derivatives of $f$ of order at most two at $z$, by continuity for all $z$, and $F$ is smooth. In particular, if $f(z+w)=Af(z)$ for all $z$ and a M\"obius transformation $A$, then $F(z+w)=AF(z)$ and $n(z+w)=An(z)$ for all $z$.

\emph{Step 4. $F(\C)$ is an equidistant surface of a geodesic.} Consider all triples $(F,n,f)$ of maps on $\C$ such that $F$ and $n$ are Lipschitz with the constants found in Step~2 for $v=0$, $f(z)$ is the endpoint of the ray with the direction $n(z)$, $f$ is holomorphic, and $f'$ has the norm $e$ for the visual metric of $F$ everywhere. This set is invariant under translations of $\C$ and under isometries of $\HH^3$, and as in Step~2 it is compact for the locally uniform convergence if $F(0)$ and $n(0)$ are fixed. So the Schwarzian derivative of $f$ at $0$ is bounded on this set, and by the invariance under translations the Schwarzian derivative of our map $f$ is a bounded holomorphic function on $\C$. It is constant by the theorem of Liouville. So after an isometry of $\HH^3$ we have $f(z)=z$ or $f(z)=e^{\lambda z}$ with $\lambda\ne0$. By Step~3 $F(\C)$ is an orbit of the group of the parabolic isometries that act on $\C$ by translations, that is, a horosphere, or an orbit of the group of the orientation preserving isometries that preserve a geodesic $L$ and its ends, that is, $L$ or the surface of the points at a constant distance from $L$.

The forms~\eqref{eq:threeforms} for $F_j$ converge as distributions to the corresponding pull-backs for $F$, as in the proof of Lemma~\ref{lem:visual}(c). We have $(1-\det B_1)\,da_1=\Delta v_j\,dx\,dy\to0$, $(a^2-a\tr B_1+\det B_1)\,da_1=0$ for all $j$, and $da_1\ge c_1\,dx\,dy$ on compact sets for large $j$ with a constant $c_1>0$, by~\eqref{eq:shapebounds} and since $da_\tau=e^{2v_j}dx\,dy$. So $F$ is an immersion, and its shape operator $B$ with respect to $n$ satisfies $\det B=1$ and $a^2-a\tr B+\det B=0$. The principal curvatures are $a$ and $1/a$. Those of a horosphere are $1$ and $1$ or $-1$ and $-1$, and those of the surface at the distance $s'$ from $L$ are $\tanh s'$ and $\coth s'$ or the negatives of these numbers. So $F(\C)$ is the surface of the points at the distance $1$ from $L$, and $n$ is its exterior normal vector. Since the norm of $f'$ is $e$, we have $|\lambda|=1$, and by a rotation of the coordinate $z$ we get $\lambda=1$. So we have the following for a parametrization of $L$ by arc length: for $s\in[0,1]$ and $z=x+iy$
\begin{equation}\label{eq:winding}
\begin{minipage}{.78\textwidth}
$F_s(z)$ is the point at the distance $s$ from $L(x)$ in the direction orthogonal to $L$ with the angle $y$.
\end{minipage}
\end{equation}
The remaining steps show that the convexity of the core is not compatible with the convergence $F_{s,j}\to F_s$. In these steps we consider only large $j$, so that $\mathcal D_j$ contains the bounded subsets of $\C$ that are used.

\emph{Step 5. The lift to $X$.} We fix integers $k_i\ge7$ with $k_i\theta'_i\ge2\pi$ for all $\theta'\in\Theta_0$. Let $X_j$ be the $\mathrm{CAT}(-1)$ space for $g_j$ in Section~\ref{sec:coverings}, and let $\Ct_j\subset X_j$ be the preimage of $C(g_j)$, which is convex. The points $p_s(z)$ with $z\in\mathcal D_j$ and $s>0$ form a simply connected set in $M_r$. We lift it to $X_j$ and obtain points $\tilde p_{s,j}(z)$ at the distance $s$ from $\Ct_j$, and for $s\to0$ points $\tilde p_{0,j}(z)\in\Ct_j$. We claim:
\begin{equation}\label{eq:oneray}
\begin{minipage}{.78\textwidth}
if $q\in\Ct_j$, $s>0$ and $\tilde p_{s,j}(z)$ and $\tilde p_{s,j}(z')$ lie on the same geodesic ray that starts at $q$, then $z=z'$.
\end{minipage}
\end{equation}
The function $d(\cdot,\Ct_j)$ is convex on $X_j$. It is $0$ at $q$ and $s>0$ at both points. If they were different, the value at the point closer to $q$ would be smaller than $s$. So the points are equal, and their images $p_s(z)$ and $p_s(z')$ in $M$ are equal. As $\mathcal D_j$ is embedded in $\partial N$, it follows that $z=z'$.

By Lemma~\ref{lem:tubes} there is $\eps_1\in(0,1)$ that does not depend on $j$ such that different singular lines of $X_j$ have at least the distance $2\eps_1$. We use the following balls in $X_j$. A ball that does not meet the singular lines is isometric to a ball in $\HH^3$. The ball of radius $\eps_1$ around a point of a singular line of angle $\vartheta$ is isometric to the corresponding ball in the space with the metric~\eqref{eq:fermi}. Indeed, the geodesics that start at the centre are unique, and those shorter than the radius meet the singular lines only at the centre or are contained in the line through the centre. So the exponential map from the model ball is a bijective local isometry.

Let $k=\max_ik_i$ and $Q'=[-1,1]\times[-1,k\pi+1]\subset\C$, and let $\delta_j(z)$ be the distance of $\tilde p_{0,j}(z)$ from the singular lines of $X_j$. After passing to a subsequence one of the following two cases occurs: there are $z_0\in Q'$ and $\delta\in(0,\frac14)$ with $\delta_j(z_0)\ge4\delta$ for all $j$, or $\delta_j(z)\to0$ for all $z\in Q'$.

\emph{Step 6. The first case.} Let $z_0=x_0+iy_0$, $q_j=\tilde p_{0,j}(z_0)$ and $Q=z_0+[-\delta,\delta]\times[-1,2\pi+1]$. The ball of radius $4\delta$ around $q_j$ is isometric to a ball in $\HH^3$, and we choose the isometry such that it agrees with the developing map near the points $\tilde p_{s,j}(z_0)$ with small $s$. By~\eqref{eq:winding} the distance of $F_{s,j}(z)$ and $F_{0,j}(z_0)$ is at most $2\delta+o(1)$, uniformly for $z\in Q$ and $s\in(0,\delta]$. Since $Q\times(0,\delta]$ is connected, all points $\tilde p_{s,j}(z)$ with $(z,s)$ in this set lie in the ball of radius $3\delta$ around $q_j$ if $j$ is large, and they correspond to $F_{s,j}(z)$. The map that associates with $z$ the direction of $F_\delta(z)$ at $L(x_0)$ is a homeomorphism from a neighbourhood of $z_0$, and also from a neighbourhood of $z_0+2\pi i$, to a neighbourhood of the same direction $\nu$. The directions of $F_{\delta,j}(z)$ at $F_{0,j}(z_0)$ converge to it uniformly. By the invariance of the degree there are for large $j$ points $z_j$ close to $z_0$ and $z_j'$ close to $z_0+2\pi i$ for which this direction is $\nu$. So $\tilde p_{\delta,j}(z_j)$ and $\tilde p_{\delta,j}(z_j')$ lie on the same ray that starts at $q_j\in\Ct_j$, in contradiction to~\eqref{eq:oneray}.

\emph{Step 7. The second case.} By Lemma~\ref{lem:visual} the maps $\tilde p_{0,j}$ are uniformly Lipschitz on $Q'$. So $\delta_j\to0$ uniformly on $Q'$. As $Q'$ is connected, for large $j$ there is one singular line $l_j$ of $X_j$ whose distance from $\tilde p_{0,j}(z)$ is $\delta_j(z)$ for all $z\in Q'$. For a subsequence $l_j$ lies over the same line $\Sigma_i$ for all $j$, and its angle $\vartheta_j=k_i\theta_{i,j}$ converges to $\vartheta\in[2\pi,k\pi]$. The nearest point retraction to $\Ct_j$ maps $l_j$ to itself. Let $q_j$ be the image of the point of $l_j$ that is nearest to $\tilde p_{0,j}(0)$. Then $q_j\in l_j\cap\Ct_j$, and $d(q_j,\tilde p_{0,j}(0))\le\delta_j(0)\to0$.

Let $\eta_1=\eps_1/8$ and $Q=[-\eta_1,\eta_1]\times[-1,k\pi+1]$. In the ball of radius $\eps_1$ around $q_j$ let $(r,\phi,\mathsf z)$ be the coordinates in~\eqref{eq:fermi} with the origin $q_j$, so that $r$ is the distance from $l_j$ and $\phi\in\R/\vartheta_j\Z$. The universal covering of this ball without $l_j$, on which $\phi$ is a real number, is developed to the complement of a line $L_j$ in $\HH^3$, with a point $q_j'\in L_j$ that corresponds to $q_j$. The numbers $r$ and $\mathsf z$ and the distance from the centre are preserved. For $0<s\le\eta_1$ the distance of $\tilde p_{s,j}(0)$ and $q_j$ is at most $s+\delta_j(0)$. We choose the developing map such that it agrees with the previous one at these points. Then the distance of $F_{s,j}(0)$ and $q_j'$ is at most $s+\delta_j(0)$. For a subsequence $q_j'\to q'$ and $L_j\to L'$, and the distance of $F_s(0)$ and $q'$ is at most $s$ for all $s\in(0,\eta_1]$. For $s\to0$ we obtain $q'=L(0)$. So by~\eqref{eq:winding} the distance of $F_{s,j}(z)$ and $q_j'$ is smaller than $\frac12\eps_1$ for all $(z,s)\in Q\times(0,\eta_1]$ if $j$ is large. This set is connected, and the points $\tilde p_{s,j}(z)$ do not lie on singular lines. So they stay in the ball of radius $\frac12\eps_1$ around $q_j$ without $l_j$, and they have lifts to its universal covering that are developed to $F_{s,j}(z)$. Since the distance of $\tilde p_{s,j}(z)$ from $l_j$ is at most $s+\delta_j(z)$, the distance of $F_s(z)$ from $L'$ is at most $s$ for all $z\in Q$ and $s\in(0,\eta_1]$. For $s\to0$ we get $L(x)\in L'$ for $|x|\le\eta_1$. So $L'=L$.

By~\eqref{eq:winding} the coordinates $(r,\phi,\mathsf z)$ of the lifts of $\tilde p_{\eta_1,j}(x+iy)$ converge to $(\eta_1,y,x)$ uniformly on $Q$, if the origin of $\phi$ and the orientations are chosen suitably. A ray that starts at $q_j$ is determined in the ball of radius $\eps_1$ by its angle with $l_j$ and by $\phi$ modulo $\vartheta_j$. By the invariance of the degree there are for large $j$ points $z_j$ close to $0$ and $z_j'$ close to $i\vartheta$ such that the points $\tilde p_{\eta_1,j}(z_j)$ and $\tilde p_{\eta_1,j}(z_j')$ lie on rays from $q_j$ that are orthogonal to $l_j$ and have the coordinates $\phi=0$ and $\phi=\vartheta_j$. This is the same ray, and $q_j\in\Ct_j$. As $z_j\ne z_j'$, this contradicts~\eqref{eq:oneray}.
\end{proof}

\begin{corollary}\label{cor:boundedcore}
Let $\mathcal K\subset\T$ and $\Theta_0\subset\Theta(N,\Gamma)$ be compact. The Fenchel--Nielsen coordinates of the metrics $m(g)$ with $g\in\cQ$, $c(g)\in\mathcal K$ and $\theta(g)\in\Theta_0$ are bounded.
\end{corollary}
\begin{proof}
Let $b$ be an essential simple closed curve in $S_l^\circ$. Its lengths for the metrics $h_{c,\theta}$ with $c\in\mathcal K$ and $\theta\in\Theta_0$ are bounded if representatives in the finitely many sets in Section~\ref{sec:comparison} are chosen. By Proposition~\ref{prop:comparison} its lengths for $\tau_g$ are bounded, and by Lemma~\ref{lem:visual}(b) those of its image under $p_0$ for $m(g)$ are bounded. This image does not meet $\Sigma$. The map $p_0$ is the composition of the identification of $\partial_\infty M$ with $\partial C(g)(t)$ and the retraction to $C(g)$, and so it is compatible with the markings. Hence the lengths of the geodesics in the class of $b$ for $m(g)$ are bounded, and the assertion follows from~\ref{F1}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:infinity}}\label{sec:proofinfinity}
Let $\theta\in\Theta(N,\Gamma)$ be fixed. By Theorem~\ref{thm:deformation} $\CC_\theta(N,\Gamma)$ is homeomorphic to $\R^D$. Let $g_j\in\CC_\theta(N,\Gamma)$ be such that $c(g_j)$ stays in a compact subset of $\T$. By Corollary~\ref{cor:boundedcore} the Fenchel--Nielsen coordinates of $m(g_j)$ are bounded, and by Theorem~\ref{thm:compactness} a subsequence of $(g_j)$ converges in $\CC_\theta(N,\Gamma)$. So the map $c\colon\CC_\theta(N,\Gamma)\to\T$ is proper. By Lemma~\ref{lem:cregular}(b) it is a local homeomorphism. So it is a covering of the connected and simply connected space $\T$, and since $\CC_\theta(N,\Gamma)$ is connected and not empty, it is a homeomorphism.

The map $\cQ\to\T\times\Theta(N,\Gamma)$, $g\mapsto(c(g),\theta(g))$, is therefore bijective, and it is continuous by Lemma~\ref{lem:cregular}(a). By Theorem~\ref{thm:kappa} $\cQ$ is homeomorphic to $\R^D\times\Theta(N,\Gamma)$. So both spaces are manifolds of the dimension $D+n$, and the map is a homeomorphism by invariance of domain.\qed
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{Ahl66}
L.~V. Ahlfors, \emph{Fundamental polyhedrons and limit point sets of {K}leinian
  groups}, Proc. Nat. Acad. Sci. U.S.A. \textbf{55} (1966), 251--254.

\bibitem{Sur26}
P.~Bader, R.~Boyd, G.~Carfora, G.~Corrigan, D.~Galvin, C.~Nagy, J.~Nicholson,
  W.~Niu, I.~Nonino, M.~Pencovitch, and M.~Powell, \emph{A survey on mapping
  class groups of 3-manifolds}, 2026, arXiv:2609.00233v1 (statement numbers
  refer to this version).

\bibitem{BLP05}
M.~Boileau, B.~Leeb, and J.~Porti, \emph{Geometrization of 3-dimensional
  orbifolds}, Ann. of Math. (2) \textbf{162} (2005), 195--290,
  arXiv:math/0010184v3 (statement numbers refer to this version).

\bibitem{BMP03}
M.~Boileau, S.~Maillot, and J.~Porti, \emph{Three-dimensional orbifolds and
  their geometric structures}, Panoramas et Synth\`eses, vol.~15, Soci\'et\'e
  Math\'ematique de France, Paris, 2003.

\bibitem{BBB19}
M.~Bridgeman, J.~Brock, and K.~Bromberg, \emph{Schwarzian derivatives,
  projective structures, and the {W}eil--{P}etersson gradient flow for
  renormalized volume}, Duke Math. J. \textbf{168} (2019), no.~5, 867--896,
  \nolinkurl{doi:10.1215/00127094-2018-0061}; arXiv:1704.06021v3 (statement
  numbers refer to this version).

\bibitem{BC10}
M.~Bridgeman and R.~D. Canary, \emph{The {T}hurston metric on hyperbolic
  domains and boundaries of convex hulls}, Geom. Funct. Anal. \textbf{20}
  (2010), no.~6, 1317--1353, \nolinkurl{doi:10.1007/s00039-010-0102-7};
  arXiv:1002.1929v2 (statement numbers refer to this version).

\bibitem{BC17}
\bysame, \emph{Renormalized volume and the volume of the convex core}, Ann.
  Inst. Fourier (Grenoble) \textbf{67} (2017), no.~5, 2083--2098,
  \nolinkurl{doi:10.5802/aif.3130}; arXiv:1502.05018v3 (statement numbers refer
  to this version).

\bibitem{BH99}
M.~R. Bridson and A.~Haefliger, \emph{Metric spaces of non-positive curvature},
  Grundlehren der mathematischen Wissenschaften, vol. 319, Springer, Berlin,
  1999.

\bibitem{Bro04}
K.~Bromberg, \emph{Rigidity of geometrically finite hyperbolic cone-manifolds},
  Geom. Dedicata \textbf{105} (2004), 143--170, arXiv:math/0009149v2.

\bibitem{Can10}
R.~D. Canary, \emph{Marden's tameness conjecture: history and applications},
  Geometry, analysis and topology of discrete groups, Int. Press, Somerville,
  MA; Higher Education Press, Beijing, 2008, arXiv:1008.0118v1 (statement
  numbers refer to this version), pp.~137--162.

\bibitem{CS19}
Q.~Chen and J.-M. Schlenker, \emph{Hyperbolic ends with particles and grafting
  on singular surfaces}, Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire
  \textbf{36} (2019), 181--216, arXiv:1704.07167v1 (statement numbers refer to
  this version).

\bibitem{CS83}
M.~Culler and P.~B. Shalen, \emph{Varieties of group representations and
  splittings of 3-manifolds}, Ann. of Math. (2) \textbf{117} (1983), no.~1,
  109--146, \nolinkurl{doi:10.2307/2006973}.

\bibitem{DL09}
J.~Dinkelbach and B.~Leeb, \emph{Equivariant {R}icci flow with surgery and
  applications to finite group actions on geometric 3-manifolds}, Geom. Topol.
  \textbf{13} (2009), 1129--1173, arXiv:0801.0803v3 (statement numbers refer to
  this version).

\bibitem{DP07}
E.~B. Dryden and H.~Parlier, \emph{Collars and partitions of hyperbolic
  cone-surfaces}, Geom. Dedicata \textbf{127} (2007), 139--149,
  arXiv:math/0405129 (statement numbers refer to this version).

\bibitem{DS26}
B.~Dular and J.-M. Schlenker, \emph{Convex co-compact hyperbolic manifolds are
  determined by the induced metric on the boundary of their convex core}, 2026,
  arXiv:2612.00396v1 (statement numbers refer to this version).

\bibitem{Elz24}
A.~Elzenaar, \emph{Changing topological type of compression bodies through cone
  manifolds}, 2024, arXiv:2411.17940v4 (statement numbers refer to this
  version).

\bibitem{Gui08}
V.~Guirardel, \emph{Actions of finitely generated groups on {$\mathbb
  R$}-trees}, Ann. Inst. Fourier (Grenoble) \textbf{58} (2008), 159--211,
  arXiv:math/0607295v3 (statement numbers refer to this version).

\bibitem{Hat76}
A.~Hatcher, \emph{Homeomorphisms of sufficiently large {$P^2$}-irreducible
  3-manifolds}, Topology \textbf{15} (1976), no.~4, 343--347,
  \nolinkurl{doi:10.1016/0040-9383(76)90027-6}.

\bibitem{Hem87}
J.~Hempel, \emph{Residual finiteness for 3-manifolds}, Combinatorial Group
  Theory and Topology, Ann. of Math. Stud., vol. 111, Princeton Univ. Press,
  Princeton, NJ, 1987, pp.~379--396.

\bibitem{Koj98}
S.~Kojima, \emph{Deformations of hyperbolic 3-cone-manifolds}, J. Differential
  Geom. \textbf{49} (1998), 469--516, arXiv:math/9809034v1.

\bibitem{KS12}
K.~Krasnov and J.-M. Schlenker, \emph{The {W}eil--{P}etersson metric and the
  renormalized volume of hyperbolic 3-manifolds}, Handbook of {T}eichm\"uller
  Theory, Volume {III}, IRMA Lectures in Mathematics and Theoretical Physics,
  Eur. Math. Soc., 2012, \nolinkurl{doi:10.4171/103-1/15}; arXiv:0907.2590v2
  (section numbers refer to this version), pp.~779--819.

\bibitem{KP94}
R.~S. Kulkarni and U.~Pinkall, \emph{A canonical metric for {M}\"obius
  structures and its applications}, Math. Z. \textbf{216} (1994), no.~1,
  89--129, \nolinkurl{doi:10.1007/BF02572311}.

\bibitem{Lab91}
F.~Labourie, \emph{Probl\`eme de {M}inkowski et surfaces \`a courbure constante
  dans les vari\'et\'es hyperboliques}, Bull. Soc. Math. France \textbf{119}
  (1991), 307--325.

\bibitem{Lab92}
\bysame, \emph{M\'etriques prescrites sur le bord des vari\'et\'es
  hyperboliques de dimension 3}, J. Differential Geom. \textbf{35} (1992),
  no.~3, 609--626.

\bibitem{LS14}
C.~Lecuire and J.-M. Schlenker, \emph{The convex core of quasifuchsian
  manifolds with particles}, Geom. Topol. \textbf{18} (2014), 2309--2373,
  arXiv:0909.4182v2 (statement numbers refer to this version).

\bibitem{McO88}
R.~C. McOwen, \emph{Point singularities and conformal metrics on {R}iemann
  surfaces}, Proc. Amer. Math. Soc. \textbf{103} (1988), 222--224.

\bibitem{MSc86}
W.~H. Meeks, III and P.~Scott, \emph{Finite group actions on 3-manifolds},
  Invent. Math. \textbf{86} (1986), 287--346.

\bibitem{MY80}
W.~H. Meeks, III and S.-T. Yau, \emph{Topology of three-dimensional manifolds
  and the embedding problems in minimal surface theory}, Ann. of Math. (2)
  \textbf{112} (1980), 441--484.

\bibitem{MY81}
\bysame, \emph{The equivariant {D}ehn's lemma and loop theorem}, Comment. Math.
  Helv. \textbf{56} (1981), no.~1, 225--239,
  \nolinkurl{doi:10.1007/BF02566211}.

\bibitem{MS09}
S.~Moroianu and J.-M. Schlenker, \emph{Quasi-{F}uchsian manifolds with
  particles}, J. Differential Geom. \textbf{83} (2009), 75--129,
  arXiv:math/0603441v3 (statement numbers refer to this version).

\bibitem{Per03}
G.~Perelman, \emph{Ricci flow with surgery on three-manifolds}, 2003,
  arXiv:math/0303109.

\bibitem{Pet16}
A.~Petrunin, \emph{A globalization for non-complete but geodesic spaces}, Math.
  Ann. \textbf{366} (2016), 387--393, arXiv:1208.3155.

\bibitem{Pro22}
R.~Prosanov, \emph{Hyperbolic 3-manifolds with boundary of polyhedral type},
  2022, Preprint, arXiv:2210.17271; version 2, 2024.

\bibitem{Pro23}
\bysame, \emph{Rigidity of compact {F}uchsian manifolds with convex boundary},
  Int. Math. Res. Not. IMRN (2023), no.~3, 1959--2094,
  \nolinkurl{doi:10.1093/imrn/rnab270}; arXiv:2007.14334v2 (statement numbers
  refer to this version).

\bibitem{RS38}
J.~H. Roberts and N.~E. Steenrod, \emph{Monotone transformations of
  two-dimensional manifolds}, Ann. of Math. (2) \textbf{39} (1938), no.~4,
  851--862, \nolinkurl{doi:10.2307/1968468}.

\bibitem{Sch06}
J.-M. Schlenker, \emph{Hyperbolic manifolds with convex boundary}, Invent.
  Math. \textbf{163} (2006), no.~1, 109--169,
  \nolinkurl{doi:10.1007/s00222-005-0456-x}; arXiv:math/0205305v5 (statement
  numbers refer to this version).

\bibitem{Sch26}
\bysame, \emph{Equivariant isometric immersions of surfaces in hyperbolic
  space}, 2026, arXiv:2609.32300v1 (statement numbers refer to this version).

\bibitem{Slutskiy18}
D.~Slutskiy, \emph{Compact domains with prescribed convex boundary metrics in
  quasi-{F}uchsian manifolds}, Bull. Soc. Math. France \textbf{146} (2018),
  no.~2, 309--353, \nolinkurl{doi:10.24033/bsmf.2759}; arXiv:1405.1650v1
  (statement numbers refer to this version).

\bibitem{TomZ}
T.~S. Tomar, \emph{Hyperbolic 3-manifolds with convex boundary are determined
  by the metric on their boundary}, 2026, Version 1, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25650859}.

\bibitem{TomU}
\bysame, \emph{Quasi-{F}uchsian manifolds with particles are determined by the
  metric or by the bending of their convex core}, 2026, Version 2, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25593406} (statement numbers refer to this
  version).

\bibitem{TomW}
\bysame, \emph{The {W}eyl problem for convex domains in quasi-{F}uchsian
  manifolds with particles}, 2026, Version 1, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25603300} (statement numbers refer to this
  version).

\bibitem{TomQ}
\bysame, \emph{The {W}eyl problems for convex co-compact and geometrically
  finite hyperbolic 3-manifolds, and regularity of convex surfaces in de
  {S}itter space}, 2026, Version 4, Zenodo,
  \nolinkurl{doi:10.5281/zenodo.25390158}.

\bibitem{Tro91}
M.~Troyanov, \emph{Prescribing curvature on compact surfaces with conical
  singularities}, Trans. Amer. Math. Soc. \textbf{324} (1991), no.~2, 793--821,
  \nolinkurl{doi:10.1090/S0002-9947-1991-1005085-9}.

\bibitem{Wal68}
F.~Waldhausen, \emph{On irreducible 3-manifolds which are sufficiently large},
  Ann. of Math. (2) \textbf{87} (1968), 56--88.

\bibitem{Wei07}
H.~Weiss, \emph{Global rigidity of 3-dimensional cone-manifolds}, J.
  Differential Geom. \textbf{76} (2007), 495--523, arXiv:math/0504117v3.

\bibitem{Zho99}
Q.~Zhou, \emph{The moduli space of hyperbolic cone structures}, J. Differential
  Geom. \textbf{51} (1999), 517--550, arXiv:math/9805129v1 (statement numbers
  refer to this version).

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}